\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Bombieri--Masser--Zannier (1999) Bounded Height Theorem Extends to Arbitrary Products of Drinfeld Modules of Generic Characteristic},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}
\theoremstyle{definition}
\newtheorem*{rmkplain}{\stmtname}
\newenvironment{rmk}[1]{\renewcommand{\stmtname}{#1}\begin{rmkplain}}{\end{rmkplain}}

\title[Bounded height for products of Drinfeld modules]{The Bombieri--Masser--Zannier (1999) Bounded Height Theorem Extends to Arbitrary Products of Drinfeld Modules of Generic Characteristic}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\enlargethispage{2\baselineskip}\thispagestyle{empty}
\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25367994}{December 18, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/FBOEQ.ZKDFY}{mathpreprints.org/FBOEQ.ZKDFY}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Bombieri, Masser, and Zannier proved that if a curve in a power of the multiplicative group over $\overline{\mathbb{Q}}$ is not contained in any translate of a proper subtorus, then its points lying in proper algebraic subgroups have bounded height. In positive characteristic, Brownawell and Masser proved the analogue for curves in powers of the Carlitz module. We prove it for curves in arbitrary finite products $\Phi = (\phi_1, \dots, \phi_g)$ of Drinfeld $A$-modules of generic characteristic over $\overline{K}$, for a global function field $K$, with the base ring $A$, the ranks, the endomorphism rings (including complex multiplication), and the isogeny classes of the factors all arbitrary. If an irreducible curve $C \subset \mathbb{G}_a^g$ is not contained in any translate of a proper connected $\Phi$-algebraic submodule, then the points of $C$ lying in proper $\Phi$-algebraic subgroups (algebraic subgroups stable under $\Phi(A)$) have effectively bounded canonical and Weil heights. We prove the stronger $\varepsilon$-tube form: there are effective $\varepsilon_0 > 0$ and $B_0$ such that every $P = P_H + Q$ on $C$ with $P_H$ in such a subgroup and $\hat{h}_\Phi(Q) \le \varepsilon_0 \max(1, \hat{h}_\Phi(P))$ has $\hat{h}_\Phi(P) \le B_0$. The proof replaces the archimedean geometry of numbers by a non-archimedean Auerbach-type basis for the canonical-height norm $\hat{h}_\phi^{1/r}$ of each rank-$r$ factor $\phi$ over its completed endomorphism field, combined with simultaneous Dirichlet approximation and an effective Riemann--Roch height lower bound on $C$. Because the boundedness argument does not rely on Northcott finiteness, the bounded height and $\varepsilon$-tube statements extend, with constants not claimed to be effective, to function fields of generic $A$-characteristic of normal projective varieties over arbitrary constant fields, with divisorial Weil heights. The method also covers, for curves not contained in any translate of a proper connected subgroup stable under an equal-degree polarization $S$ of an unequal-rank product, all proper $S$-stable subgroups, which may be Frobenius-twisted and need not be $\Phi(A)$-submodules. For $A = \mathbb{F}_q[t]$, the same $\varepsilon$-tube bound holds for points in proper factor-linear subgroups of products of polarizable abelian $t$-modules, including all products of Carlitz tensor powers, on curves not contained in any translate of a proper connected factor-linear subgroup; here a subgroup is factor-linear if a nontrivial $\mathbb{F}_q[a]$-linear relation among the copies of one factor holds on it modulo torsion, where $\Phi(a)$ is the chosen polarization of that factor. Finally, extending an example of Demangos, we show that for every prime $p$, every power $q$ of $p$, and every $1 \le k \le p - 1$, the $p$-th Carlitz tensor power $C^{\otimes p}$ over $\mathbb{F}_q(t)$ is simple (it has no proper positive-dimensional connected $\Phi(A)$-submodule), yet its subspace $\{x_1 = \dots = x_k = 0\}$ is stable under $\Phi(t^p)$ (though not under $\Phi(t)$) and contains a set of torsion points of $C^{\otimes p}$ that is Zariski-dense in the subspace.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.4}{6.2}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_bounded-height-products-drinfeld-modules/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 05:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25367994}{doi:10.5281/zenodo.25367994} (latest \href{https://doi.org/10.5281/zenodo.25367993}{25367993}) $\cdot$ \href{https://github.com/david44hello/paper_bounded-height-products-drinfeld-modules/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04567}{Hexagon 2612.04567}
\item \textbf{2026-12-18, 05:25 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25368710}{doi:10.5281/zenodo.25368710} $\cdot$ \href{https://github.com/david44hello/paper_bounded-height-products-drinfeld-modules/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 16:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25572667}{doi:10.5281/zenodo.25572667} $\cdot$ \href{https://github.com/david44hello/paper_bounded-height-products-drinfeld-modules/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_bounded-height-products-drinfeld-modules/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 12 of 27 checked statements are proved unconditionally (the local elimination bound of~Proposition~2.5, parts~1 to~3 of~Theorem~3.1 and~Theorem~3.2 in coordinates and for abstract finite coefficient boxes, Proposition~5.2 covering the iterate matrix formula and lower-unitriangularity of the transition matrix, and the five action-on-points steps of part~2 of~Theorem~1.6 covering the Frobenius power identity, the prime-power action formula, non-stability under the base action, stability under the prime-power action, and Zariski-dense torsion in coordinate subspaces), and 15 (the five parts of~Lemma~2.1, Proposition~2.2(4), the height lower bound of~Proposition~2.5, display~4.2, the four forms of~Proposition~4.1 including the single-factor case, the product-reduction and existence forms of~Theorem~1.2, and the deduction of~Theorem~1.1 from~Theorem~1.2) are proved from the unformalized height-machine, Northcott-finiteness, Riemann--Roch, endomorphism-degree scaling, rank-deficiency, and subgroup-splitting hypotheses of~Sections~2 and~4 of this paper, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~1.1, 1.2, 1.4, 1.5, and~1.6(1), Corollary~1.3, Proposition~2.2(1)--(3), Remark~2.3, Proposition~2.4, Corollary~4.2, Lemma~5.1(1), Lemma~5.3, explicit constant computations, and the algebraic-geometry constructions of Drinfeld modules, abelian t-modules, and heights are not formalized as stated.}
}
\setcounter{footnote}{2}

\setcounter{tocdepth}{1}
\clearpage
\tableofcontents

\section{Introduction}

\subsection{Background and Motivation}

In their landmark paper \cite{BombieriMasserZannier1999}, Bombieri, Masser, and Zannier proved that if \(C \subset \mathbb{G}_{m, \overline{\mathbb{Q}}}^g\) is an irreducible algebraic curve not contained in any proper translate of a subtorus, then the intersection of \(C(\overline{\mathbb{Q}})\) with the union of all proper algebraic subgroups of \(\mathbb{G}_m^g\) has uniformly bounded Weil height. This bounded height theorem inaugurated the modern theory of unlikely intersections (Zilber--Pink conjectures) in Diophantine geometry, with higher-dimensional multiplicative-group advances through the anomalous-subvariety structure theorem of \cite{BombieriMasserZannier2007}, the effective bounded height theorem under a dimension restriction in \cite{Habegger2008}, and the general toric bounded height theorem in \cite{Habegger2009b}, alongside the abelian-variety theorem over number fields in \cite{Habegger2009a}. In a group-free function-field direction, \cite[Theorem 1.4]{GhiocaMasserZannier2015} proved the characteristic-zero plane-curve case of \cite[Conjecture 1.6]{ChatzidakisGhiocaMasserMaurin2013}, establishing bounded height for intersections with constant curves when \(k \subset K\) are algebraically closed fields of characteristic zero with \(2 \le \operatorname{trdeg}_k K < \infty\) and the absolutely irreducible plane curve does not descend to a subfield of transcendence degree at most \(1\) over \(k\); in positive characteristic, \cite{Masser2014} proved unlikely-intersection finiteness results for curves in multiplicative groups (particularly in dimension three).

In positive-characteristic function field arithmetic, Drinfeld \(A\)-modules \cite{Drinfeld1974}; \cite{Goss1996} and their higher-dimensional generalizations, Anderson's abelian \(t\)-modules \cite{Anderson1986}, play the role of multiplicative groups, elliptic curves, and abelian varieties. Over a global function field \(K\) of generic \(A\)-characteristic, Laurent Denis \cite{Denis1992a} constructed canonical height functions \(\hat{h}_\phi\) on Drinfeld modules (over polynomial rings) and regular abelian \(t\)-modules---with the general-\(A\) formulation and local height decompositions developed in \cite[Propositions 5--6]{Poonen1995}---establishing the exact analogues of Northcott's finiteness theorem, torsion vanishing (\(\hat{h}_\phi(P) = 0 \iff P \in \phi[\mathrm{tors}]\)), and bounded difference from the Weil height, and formulated function-field analogues of the Manin--Mumford and Mordell--Lang conjectures for \(t\)-modules in \cite{Denis1992b} (further studied in \cite{Denis1995}). Subsequent foundational work by \cite{Thiery1995} and \cite[Theorems 1.1 and 2.1]{Brownawell1996} (classification of submodules of powers and products of Drinfeld and quasi-periodic modules), \cite{Scanlon2002} (Manin--Mumford for Drinfeld modules), \cite{Bosser2002} (normalized heights of subvarieties of products of Drinfeld modules), \cite{Ghioca2005}; \cite{Ghioca2010} (Mordell--Lang for Drinfeld modules), and \cite{Demangos2016} (structural obstructions, sub-\(a(T)\)-modules, and refined Manin--Mumford formulations for abelian uniformizable \(t\)-modules) advanced the Diophantine geometry of Drinfeld modules and \(t\)-modules while revealing genuinely positive-characteristic phenomena arising from unequal ranks, Frobenius twists, and nilpotent Lie actions. On the unlikely-intersections side in positive characteristic, \cite{BrownawellMasser2017} initiated the study of curves intersecting additive subgroups, and in \cite{BrownawellMasser2022} Brownawell and Masser proved unlikely-intersection results for curves in powers of the Carlitz module---in particular establishing in \cite[Proposition 1]{BrownawellMasser2022} the bounded height theorem for curves in arbitrary powers of the prime-field Carlitz module (via simultaneous approximation in \cite[Lemma 1]{BrownawellMasser2022}, alongside a relative function-field height result in \cite[Lemma 18]{BrownawellMasser2022}, and noting in their introduction that their Carlitz-power results extend to arbitrary finite fields \(\mathbb{F}_q\) and are effective).

Beyond the Carlitz-power setting of \cite[Proposition 1]{BrownawellMasser2022}, establishing a general bounded height theorem (and quantitative \(\varepsilon\)-tube theorem) for curves in arbitrary products of Drinfeld \(A\)-modules of arbitrary ranks, arbitrary endomorphism rings (including complex multiplication), and arbitrary isogeny classes---as well as for unequal-rank \(S\)-stable polarizations, higher-dimensional function fields, and factor-linear subgroups of regular abelian \(t\)-modules---requires confronting two structural features of the general Drinfeld setting:

\begin{enumerate}
\item
  The Denis canonical height \(\hat{h}_\phi\) is \textbf{not} a quadratic form on \(\mathbb{G}_a(\overline{K})\): while it scales linearly in the polynomial degree \(\deg_x(\alpha)\) of an endomorphism \(\alpha \in \operatorname{End}_{\overline{K}}(\phi)\) (Lemma 2.1(4)), that polynomial degree equals the \(r\)-th power of the normalized infinite-place absolute value on the endomorphism field \(E = \operatorname{Frac}(\operatorname{End}_{\overline{K}}(\phi))\) (Proposition 2.2(3)).
\item
  Our method accommodates arbitrary geometric endomorphism orders \(R = \operatorname{End}_{\overline{K}}(\phi)\) occurring in this setting (including nonmaximal \(A\)-orders and inseparable endomorphism fields \(E / F\) of degree \(e \mid r\) with a unique place above \(\infty\)), while in unequal-rank products and pure abelian \(t\)-modules, Frobenius-twisted \(S\)-stable algebraic subgroups may arise that are not \(\Phi(A)\)-submodules.
\end{enumerate}

The purpose of this paper is to establish the bounded height theorem in full generality for curves in arbitrary finite products of Drinfeld \(A\)-modules over arbitrary Drinfeld coefficient rings \(A\) as specified below (allowing arbitrary ranks, arbitrary CM endomorphism rings, and arbitrary non-isogenous factors, extending \cite[Proposition 1]{BrownawellMasser2022}), to prove the stronger quantitative \(\varepsilon\)-tube theorem (Theorem 1.2), to obtain the corresponding variant for all proper \(S\)-stable subgroups of unequal-rank polarizations (Corollary 1.3), to extend the theorem to arbitrary finitely generated fields of generic characteristic equipped with divisorial Weil heights (Theorem 1.4), and to prove bounded height for curves intersecting all proper factor-linear subgroups in arbitrary products of regular (polarizable) abelian \(t\)-modules (Theorem 1.5, including all Anderson Carlitz tensor powers \(C^{\otimes d}\)). In Section 5, we also give a self-contained combinatorial reproof of Laurent Denis's known lower-unitriangular matrix formula for \(\Phi(t^d)\) on \(C^{\otimes d}\) (\cite[p. 101]{Denis1995}, citing \cite{Denis1992a}; also recovering the \(d = 2, q = 2\) computation in \cite[proof of Proposition 2.5 and Proposition 2.14]{Demangos2016}), and apply it together with a geometric torsion-density lemma to generalize the \(C^{\otimes 2}, q = 2\) example of \cite[Proposition 2.5]{Demangos2016} to every prime \(p\), every finite field \(\mathbb{F}_q\) of characteristic \(p\), and every codimension \(1 \le k \le p - 1\) inside \(C^{\otimes p}\) (Theorem 1.6).

\subsection{Setup and Main Theorems}

Let \(\mathbb{F}_q\) be a finite field of characteristic \(p > 0\) and cardinality \(q = p^{f_0}\). Let \(C_0\) be a smooth, projective, geometrically integral curve over \(\mathbb{F}_q\), let \(\infty \in C_0\) be a closed point of residue degree \(d_\infty := [\kappa(\infty) : \mathbb{F}_q] \ge 1\), let \(F := \mathbb{F}_q(C_0)\) be its function field, and let \(A := H^0(C_0 \setminus \{\infty\}, \mathcal{O}_{C_0})\) be the Dedekind domain of functions regular away from \(\infty\). We normalize the \(\infty\)-adic absolute value on \(F\) by
\[|a|_\infty := \#(A / aA) = q^{d_\infty (-\operatorname{ord}_\infty(a))} \qquad (a \in A \setminus \{0\}),\]
and denote by \(F_\infty\) the completion of \(F\) at \(\infty\).

Let \(K\) be a global function field of generic \(A\)-characteristic, meaning a finite field extension of \(F\) via an injective structure homomorphism \(\iota : A \hookrightarrow K\), and fix an algebraic closure \(\overline{K}\) of \(K\). Let \(\mathbb{F}_K \subset K\) denote the exact finite constant field of \(K\), of cardinality \(q_K := \#\mathbb{F}_K\), and let \(h : \overline{K} \to \mathbb{R}_{\ge 0}\) denote the logarithmic Weil height on \(\mathbb{P}^1(\overline{K})\) normalized relative to \(K\) with base \(q_K\) (Section 2.1).

Let \(\Phi = (\phi_1, \dots, \phi_g)\) be a finite product of Drinfeld \(A\)-modules over \(\overline{K}\) of arbitrary ranks \(r_1, \dots, r_g \ge 1\), all sharing the same generic-characteristic structure map \(\iota : A \hookrightarrow \overline{K}\), acting coordinatewise on \(G := \mathbb{G}_{a, \overline{K}}^g\). For each \(i \in \{1, \dots, g\}\), let \(\hat{h}_{\phi_i} : \mathbb{G}_a(\overline{K}) \to \mathbb{R}_{\ge 0}\) be the Denis canonical height attached to \(\phi_i\), and define the product canonical height
\[\hat{h}_\Phi(P) := \sum_{i=1}^g \hat{h}_{\phi_i}(x_i) \qquad \text{for } P = (x_1, \dots, x_g) \in G(\overline{K}).\]
Adapting \cite[Definition 1.8]{Demangos2016} from \(\Phi(T)\)-stability to full \(A\)-stability, a \textbf{connected \(\Phi\)-algebraic submodule} (or \textbf{reduced connected \(\Phi\)-algebraic subgroup}) of \(G = \mathbb{G}_{a, \overline{K}}^g\) is a \emph{reduced}, connected closed algebraic subgroup \(H_0 \subset G\) satisfying \(\Phi(a)(H_0) \subset H_0\) for all \(a \in A\). More generally, in the intersection unions below we call a closed algebraic subgroup scheme \(H \subset G\) (possibly disconnected or nonreduced) a \textbf{\(\Phi\)-algebraic subgroup} if \(\Phi(a)(H_{\mathrm{red}}) \subset H_{\mathrm{red}}\) for all \(a \in A\) (equivalently \(\Phi(a)(H(\overline{K})) \subset H(\overline{K})\), since \(H(\overline{K}) = H_{\mathrm{red}}(\overline{K})\)). Notice that every \(\Phi\)-algebraic subgroup \(H\) has reduced identity component \(H_{\mathrm{red}}^\circ\) a reduced connected \(\Phi\)-algebraic submodule, and every geometric connected component of \(H_{\mathrm{red}}\) is a torsion translate \(\zeta + H_{\mathrm{red}}^\circ\) with \(\zeta \in \Phi[\mathrm{tors}] := \prod_{i=1}^g \phi_i[\mathrm{tors}]\): indeed, the finite group of geometric connected components \(\pi_0(H_{\mathrm{red}})(\overline{K}) = H(\overline{K}) / H_{\mathrm{red}}^\circ(\overline{K})\) is a finite \(A\)-module, hence annihilated by a nonzero \(a \in A \setminus \{0\}\), and since \(\Phi(a)|_{H_{\mathrm{red}}^\circ} : H_{\mathrm{red}}^\circ \to H_{\mathrm{red}}^\circ\) is a finite endomorphism of a smooth connected algebraic group (hence surjective), for any \(P \in H(\overline{K})\) there exists \(h \in H_{\mathrm{red}}^\circ(\overline{K})\) with \(\Phi(a)(h) = \Phi(a)(P)\), giving \(\zeta := P - h \in \Phi[a] \subset \Phi[\mathrm{tors}]\) with \(P + H_{\mathrm{red}}^\circ = \zeta + H_{\mathrm{red}}^\circ\). Conversely, for any \(\zeta \in \Phi[a]\) (\(a \in A \setminus \{0\}\)) and any proper reduced connected \(\Phi\)-algebraic submodule \(H_0 \subsetneq G\), we have \(\zeta + H_0 \subset H_0 + \Phi[a] \subsetneq G\), which is a proper reduced \(\Phi\)-algebraic subgroup. Let
\[\mathcal{H}_\Phi^{(1)} := \bigcup_{\substack{H \subsetneq G \\ \Phi\text{-alg. subgp}}} H(\overline{K})\]
denote the union of all proper \(\Phi\)-algebraic subgroups of \(G\) (equivalently, all proper \(\Phi\)-torsion cosets \(\zeta + H_0\) with \(\zeta \in \Phi[\mathrm{tors}]\) and \(H_0 \subsetneq G\) a proper reduced connected \(\Phi\)-algebraic submodule).

Our first main result is the general Drinfeld-module analogue of the Bombieri--Masser--Zannier bounded height theorem \cite[Theorem 1]{BombieriMasserZannier1999}, extending the Carlitz-power bounded height result of \cite[Proposition 1]{BrownawellMasser2022} to arbitrary products of Drinfeld \(A\)-modules of generic characteristic (using the classical simultaneous-approximation plus height lower-bound framework, adapted via an \(E_{\infty_E}\)-Auerbach construction that handles arbitrary endomorphism rings, inseparable endomorphism fields, and arbitrary isogeny classes).

\begin{stmt}{Theorem 1.1}[{Bounded Height Theorem for Curves in Arbitrary Products of Drinfeld Modules}]
\textit{Let \(K\) be a global function field of generic \(A\)-characteristic, let \(\Phi = (\phi_1, \dots, \phi_g)\) be an arbitrary finite product of Drinfeld \(A\)-modules over \(\overline{K}\) (with common structure map \(\iota : A \hookrightarrow \overline{K}\)) of arbitrary ranks \(r_1, \dots, r_g \ge 1\) and arbitrary endomorphism rings, and let \(C \subset \mathbb{G}_{a, \overline{K}}^g\) be an irreducible closed algebraic curve. Assume that \(C\) is not contained in any proper translate \(x_0 + H_0\) of a reduced connected \(\Phi\)-algebraic submodule \(H_0 \subsetneq \mathbb{G}_{a, \overline{K}}^g\). Then there exists an effectively computable constant \(B = B(C, \Phi, K) < \infty\) (effective given explicit presentations of \(A\), \(\iota\), and defining equations of \(C\) and \(\Phi\) over an effectively presented finite---possibly inseparable---extension \(K_{\mathrm{def}} / K\), applying \cite[Theorems 6.7--6.8 and 8.4--8.6]{KuhnPink2022} over \(K_{\mathrm{def}}\)---noting \(\operatorname{End}_{\overline{K}}(\phi_i) = \operatorname{End}_{K_{\mathrm{def}}^{\mathrm{sep}}}(\phi_i)\) and \(\operatorname{Hom}_{\overline{K}}(\phi_i, \phi_j) = \operatorname{Hom}_{K_{\mathrm{def}}^{\mathrm{sep}}}(\phi_i, \phi_j)\) in generic characteristic, see Proposition 2.2(1) and \cite[\S{}\S{}2 and 8]{KuhnPink2022}---to compute endomorphism and homomorphism bases over \(\mathbb{F}_p[a_0]\) while retaining the \(K\)-normalized heights, from which an \(\mathbb{F}_q(a_0)\)-basis in Section 3.2 is extracted by finite-dimensional linear algebra) such that}
\[\hat{h}_\Phi(P) \le B \qquad \text{and} \qquad h(P) \le B \qquad \text{for all } P \in C(\overline{K}) \cap \mathcal{H}_\Phi^{(1)}.\]
\end{stmt}

Theorem 1.1 is in fact a special case of the following stronger quantitative \(\varepsilon\)-tube theorem, which provides a function-field counterpart to the quantitative height-tube results in \cite[Theorem 1]{Habegger2008} and \cite{Habegger2009b}.

\begin{stmt}{Theorem 1.2}[{Quantitative \(\varepsilon\)-Tube Bounded Height Theorem}]
\textit{Under the hypotheses of Theorem 1.1, there exist effectively computable constants \(\varepsilon_0 = \varepsilon_0(C, \Phi, K) > 0\) and \(B_0 = B_0(C, \Phi, K) < \infty\) (effective given explicit presentations of \(A\), \(\iota\), and defining equations of \(C\) and \(\Phi\) over an effectively presented finite---possibly inseparable---extension \(K_{\mathrm{def}} / K\), with endomorphism bases and isogenies within each isogeny class computed over \(K_{\mathrm{def}}\) via \cite[Theorems 6.7--6.8 and 8.4--8.6, \S{}\S{}2 and 8]{KuhnPink2022} while retaining \(K\)-normalized heights) such that every point \(P \in C(\overline{K})\) admitting a decomposition}
\[P = P_H + Q \qquad \text{with } P_H \in \mathcal{H}_\Phi^{(1)} \text{ and } \hat{h}_\Phi(Q) \le \varepsilon_0 \max\bigl(1, \hat{h}_\Phi(P)\bigr)\]
\textit{satisfies \(\hat{h}_\Phi(P) \le B_0\).}
\end{stmt}

In positive characteristic, when a product \(\Phi = (\phi_1, \dots, \phi_g)\) has unequal ranks \(r_1, \dots, r_g\) satisfying \(r_i / r_j \in p^{\mathbb{Z}} \setminus \{1\}\), the equal-degree polarization \(S = (\phi_1(t^{c_1}), \dots, \phi_g(t^{c_g}))\) (for a nonconstant \(t \in A\) with \(d_i := \deg_\tau(\phi_i(t)) = r_i \deg(t)\), \(D_{\mathrm{pol}} := \operatorname{lcm}(d_1, \dots, d_g)\), and \(c_i := D_{\mathrm{pol}} / d_i\)) \emph{may} admit additional Frobenius-twisted reduced connected \(S\)-stable algebraic subgroups that are \textbf{not} \(\Phi(A)\)-submodules, depending on the existence of isogenies among the Frobenius-conjugated modules constructed in Section 4.3. For example, the Denis construction in \cite[Proposition 2.12]{Demangos2016} produces mixed subgroups, whereas for \(q = p = 2\), \(A = \mathbb{F}_2[t]\), \(\phi_1(t) = t + \tau\), and \(\phi_2(t) = t + \tau + \tau^2\), the conjugated modules \(U_1 = t^2 + (t + t^2)\tau + \tau^2\) and \(U_2 = t^2 + \tau + \tau^2\) are non-isogenous over \(\overline{\mathbb{F}_2(t)}\): indeed, if \(P = \sum_j P_j \tau^j \neq 0\) satisfies \(U_1 P = P U_2\) and \(m := \min_j v_t(P_j)\) is its coefficientwise Gauss \(t\)-adic valuation (for an extension of \(v_t\)), then the right-hand side \(P U_2\) has Gauss valuation \(m\) (as \(U_2\) is \(t\)-integral with nonzero reduction \(\tau + \tau^2\)), whereas the three summands of \(U_1 P\) have Gauss valuations \(2 + m\), \(1 + 2m\), and \(4m\), which forces \(m = 0\) (if \(m < 0\), the unique minimum is \(4m < m\); if \(m > 0\), all three exceed \(m\)), and reducing modulo \(t\) yields \(\tau^2 \overline{P} = \overline{P}(\tau + \tau^2)\) with \(\overline{P} \neq 0\), whose lowest \(\tau\)-degrees disagree (see also \cite[Definitions 1.11 and 2.6, Theorem 2.7]{Demangos2016} on sub-\(a(T)\)-modules). For equal ranks, \textbf{reduced connected} \(S\)-stable algebraic subgroups coincide with reduced connected \(\Phi(A)\)-submodules, and the geometric point unions coincide (\(\mathcal{H}_S^{(1)} = \mathcal{H}_\Phi^{(1)}\)), as proved in Section 4.3 (whereas an individual finite disconnected \(S\)-stable subgroup, such as \(\mathbb{F}_p \zeta \subset \phi[t]\) when \(q > p\), need not be \(\mathbb{F}_q\)-stable). Let \(\mathcal{H}_S^{(1)}\) be the union of \(H(\overline{K})\) over all proper closed algebraic subgroups \(H \subsetneq \mathbb{G}_{a, \overline{K}}^g\) satisfying \(S(H(\overline{K})) \subset H(\overline{K})\). Using prime-to-\(p\) splitting and Frobenius conjugation, we establish the following variant of Theorems 1.1 and 1.2 for the potentially strictly larger union \(\mathcal{H}_S^{(1)}\) under the correspondingly stronger \(S\)-transversality hypothesis on \(C\).

\begin{stmt}{Corollary 1.3}[{Bounded Height for All \(S\)-Stable Subgroups of Unequal-Rank Polarizations}]
\textit{Let \(\Phi = (\phi_1, \dots, \phi_g)\) be a product of Drinfeld \(A\)-modules over \(\overline{K}\) (sharing \(\iota : A \hookrightarrow \overline{K}\)) of arbitrary ranks \(r_1, \dots, r_g \ge 1\), let \(t \in A \setminus \mathbb{F}_q\), and let \(S = (\phi_1(t^{c_1}), \dots, \phi_g(t^{c_g}))\) be the associated equal-degree polarization. Let \(C \subset \mathbb{G}_{a, \overline{K}}^g\) be an irreducible closed curve not contained in any proper translate of a reduced connected \(S\)-stable algebraic subgroup. Then there exist effectively computable constants \(\varepsilon_S = \varepsilon_S(C, S, K) > 0\) and \(B_S = B_S(C, S, K) < \infty\) (effective given explicit defining data over an effectively presented finite---possibly inseparable---extension \(K_{\mathrm{def}} / K\) as in Theorem 1.2) such that every \(P \in C(\overline{K})\) admitting a decomposition \(P = P_H + Q\) with \(P_H \in \mathcal{H}_S^{(1)}\) and \(\hat{h}_\Phi(Q) \le \varepsilon_S \max(1, \hat{h}_\Phi(P))\) satisfies \(\hat{h}_\Phi(P) \le B_S\).}
\end{stmt}

Because our method never invokes Northcott's finiteness theorem to prove boundedness of heights---instead quotienting out the zero-height submodule \(M_0 := \{y : \hat{h}_\phi(y) = 0\}\) before passing to the completion \(E_{\infty_E}\)---it extends verbatim to function fields of normal projective varieties over any constant field \(k_0 \supset \mathbb{F}_q\) equipped with classical divisorial Weil heights \cite[Chapters 3--4]{Lang1983}; \cite[\S{}1.4.6]{BombieriGubler2006} (where \(\hat{h}_{\Phi, \mathcal{B}, \mathcal{H}}\) may vanish at non-torsion points---for example, when \(k_0 = \mathbb{F}_q(t, u)\), \(K = k_0(z)\), and \(\phi(t) = t + \tau\) is defined over \(k_0\), the element \(u\) is non-torsion yet has divisorial canonical height \(0\)---a phenomenon handled directly by the \(M_0\)-quotient).

\begin{stmt}{Theorem 1.4}[{Bounded Height over Higher-Dimensional Function Fields and Constant-Field Extensions}]
\textit{Let \(k_0\) be an arbitrary field containing \(\mathbb{F}_q\), let \(\mathcal{B}\) be a normal projective geometrically integral variety over \(k_0\) of dimension \(\ge 1\) equipped with an ample line bundle \(\mathcal{H}\), and let \(K := k_0(\mathcal{B})\) be its function field equipped with an injective structure map \(\iota : A \hookrightarrow K\) (generic \(A\)-characteristic; taking \(k_0\) to be the exact finite constant field of a given finitely generated extension \(K / F\) covers every finitely generated field extension of \(F\)). Let \(h_{\mathcal{B}, \mathcal{H}}\) be the associated divisorial Weil height and \(\hat{h}_{\Phi, \mathcal{B}, \mathcal{H}}\) the corresponding canonical Denis height for a product \(\Phi = (\phi_1, \dots, \phi_g)\) of Drinfeld \(A\)-modules over \(\overline{K}\) sharing \(\iota\). For any irreducible closed curve \(C \subset \mathbb{G}_{a, \overline{K}}^g\) not contained in any proper translate of a reduced connected \(\Phi\)-algebraic submodule, there exist constants \(\varepsilon_0 = \varepsilon_0(C, \Phi, \mathcal{B}, \mathcal{H}) > 0\) and \(B_0 = B_0(C, \Phi, \mathcal{B}, \mathcal{H}) < \infty\) such that every point \(P \in C(\overline{K})\) admitting a decomposition \(P = P_H + Q\) with \(P_H \in \mathcal{H}_\Phi^{(1)}\) and \(\hat{h}_{\Phi, \mathcal{B}, \mathcal{H}}(Q) \le \varepsilon_0 \max(1, \hat{h}_{\Phi, \mathcal{B}, \mathcal{H}}(P))\) satisfies \(\hat{h}_{\Phi, \mathcal{B}, \mathcal{H}}(P) \le B_0\) (and \(h_{\mathcal{B}, \mathcal{H}}(P)\) is likewise uniformly bounded).}
\end{stmt}

Returning to global function fields \(K\) over \(A = \mathbb{F}_q[t]\), our architecture also applies to factor-linear subgroups in products of higher-dimensional Anderson abelian \(t\)-modules \cite{Anderson1986}; \cite{Denis1992a}; \cite[Conjecture 2.17]{Demangos2016}. Throughout this paper, we call an abelian \(t\)-module \(\mathcal{T} = (\mathbb{G}_a^d, \Phi)\) over \(\overline{K}\) \textbf{regular} (or \textbf{polarizable}, in the sense of admitting an invertible leading \(\tau\)-matrix at some nonconstant polynomial \(a \in A \setminus \mathbb{F}_q\); in the fixed coordinates this condition is in fact equivalent to \emph{almost strict purity}---having invertible leading \(\tau\)-matrix at some power \(t^N\): indeed, writing \(a(t)\) monic of degree \(n \ge 1\) and \(M := \max_{0 \le j < n} \deg_\tau(\Phi(t)^j)\), dividing \(t^b\) by \(a(t)\) yields \(\deg_\tau(\Phi(t)^b) \le s \lfloor b / n \rfloor + M\) for every \(b \ge 0\), so for \(L = p^h\) large enough that \(\frac{n - 1}{n} s L + M < s L\), every lower term in \(\Phi(a)^L = \Phi(t)^{n L} + \sum_{j = 0}^{n - 1} a_j^L \Phi(t)^{j L}\) has \(\tau\)-degree strictly below \(s L\), forcing \(\Phi(t)^N\) with \(N := n p^h\) to share the invertible leading \(\tau\)-matrix of \(\Phi(a)^L\)---while keeping the freedom to choose \(a\) because \(A_a = \mathbb{F}_q[a]\) determines the permitted factor-linear equations, and remaining distinct from Yu's regularity condition \cite[p. 218]{Yu1997} requiring the geometric \(c\)-torsion to be free over \(A / (c)\) of constant rank for every nonzero \(c \in A\)) if there exists a nonconstant polynomial \(a \in A \setminus \mathbb{F}_q\) such that
\[S := \Phi(a) = \sum_{j=0}^s A_j \tau^j \qquad \text{with } s \ge 1 \text{ and } A_s \in \mathrm{GL}_d(\overline{K}).\]
In this case \(S\) extends to a finite polarized morphism \(S : \mathbb{P}^d_{\overline{K}} \to \mathbb{P}^d_{\overline{K}}\) of algebraic degree \(q^s \ge 2\) (and finite-morphism degree \(q^{sd}\)), and Denis's canonical height \(\hat{h}_S(P) := \lim_{n \to \infty} q^{-ns} h_{\mathbb{P}^d}(S^n(P))\) exists on \(\mathcal{T}(\overline{K}) = \mathbb{G}_a^d(\overline{K})\) and satisfies \(|\hat{h}_S(P) - h_{\mathbb{P}^d}(P)| \le C_S\) \cite[Th\'eor\`eme 1]{Denis1992a}. Set \(A_a := \mathbb{F}_q[a] \subset A\). Given a finite product \(\mathcal{E} = \prod_{\nu=1}^m \mathcal{T}_\nu^{g_\nu}\) of regular abelian \(t\)-modules \(\mathcal{T}_\nu = (\mathbb{G}_a^{d_\nu}, \Phi_\nu)\) with polarizations \(S_\nu = \Phi_\nu(a_\nu)\) of \(\tau\)-degree \(s_\nu \ge 1\), call a closed algebraic subgroup \(H \subsetneq \mathcal{E}\) \textbf{factor-linear} if there exist an index \(\nu \in \{1, \dots, m\}\) and a fixed nonzero tuple \(\mathbf{b} = (b_1, \dots, b_{g_\nu}) \in A_{a_\nu}^{g_\nu} \setminus \{0\}\) such that the homomorphism \(f_{\mathbf{b}}(P_{\nu, 1}, \dots, P_{\nu, g_\nu}) := \sum_{i=1}^{g_\nu} \Phi_\nu(b_i)(P_{\nu, i})\) satisfies \(f_{\mathbf{b}}(\operatorname{pr}_\nu(H(\overline{K}))) \subseteq \mathcal{T}_\nu[\mathrm{tors}]\) (in particular, if \(g_\nu = 1\), this requires \(\operatorname{pr}_\nu(H(\overline{K})) \subseteq \mathcal{T}_\nu[\mathrm{tors}]\)). Note that when \(a_\nu \neq t\), a proper \(\Phi_\nu(A)\)-submodule of \(\mathcal{T}_\nu^{g_\nu}\) need not be factor-linear (for instance, on \((C^{\otimes d})^2\) with \(d \ge 2\) and \(a = t^d\), the graph \(\{(Y, \Phi(t)(Y))\}\) is a reduced connected \(\Phi(A)\)-submodule not cut out by an \(\mathbb{F}_q[t^d]\)-linear relation). Let \(\mathcal{H}_{\mathcal{E}}^{\mathrm{fl}}\) denote the union of \(H(\overline{K})\) over all proper factor-linear subgroups of \(\mathcal{E}\).

\begin{stmt}{Theorem 1.5}[{Bounded Height for Curves Intersecting Factor-Linear Subgroups in Products of Regular Abelian \(t\)-Modules}]
\textit{Let \(\mathcal{E} = \prod_{\nu=1}^m \mathcal{T}_\nu^{g_\nu}\) be a finite product of regular (polarizable) abelian \(t\)-modules over \(\overline{K}\) with canonical product height \(\hat{h}_{\mathcal{E}} := \sum_{\nu=1}^m \sum_{i=1}^{g_\nu} \hat{h}_{S_\nu}(P_{\nu, i})\), and let \(C \subset \mathcal{E}_{\overline{K}}\) be an irreducible closed algebraic curve not contained in any proper translate of a reduced connected factor-linear subgroup of \(\mathcal{E}\). Then there exist effectively computable constants \(\varepsilon_0 = \varepsilon_0(C, \mathcal{E}, K) > 0\) and \(B_0 = B_0(C, \mathcal{E}, K) < \infty\) (effective given explicit defining equations of \(C\), the block decomposition of \(\mathcal{E}\), explicit polynomials \(a_\nu\), and explicit defining matrices of the polarizations \(S_\nu = \Phi_\nu(a_\nu)\) over an effectively presented finite extension of \(K\), requiring no geometric endomorphism-ring computation) such that every \(P \in C(\overline{K})\) admitting a decomposition \(P = P_H + Q\) with \(P_H \in \mathcal{H}_{\mathcal{E}}^{\mathrm{fl}}\) and \(\hat{h}_{\mathcal{E}}(Q) \le \varepsilon_0 \max(1, \hat{h}_{\mathcal{E}}(P))\) satisfies \(\hat{h}_{\mathcal{E}}(P) \le B_0\). In particular, since every Anderson Carlitz tensor power \(C^{\otimes d}\) (\(d \ge 1\)) is regular with \(a = t^d\), \(s = 1\), and lower-unitriangular leading \(\tau\)-matrix \(B_1 \in \mathrm{SL}_d(\mathbb{F}_q[t])\) (\cite[p. 101]{Denis1995}; reproved combinatorially in Proposition 5.2), the factor-linear bounded height theorem applies to arbitrary products \(\prod_{\nu=1}^m (C^{\otimes d_\nu})^{g_\nu}\).}
\end{stmt}

Finally, applying Denis's lower-unitriangular matrix formula for \(\Phi(t^d)\) on \(C^{\otimes d}\) (Proposition 5.2) together with a general torsion-density lemma (Lemma 5.3), we generalize Demangos's example for \(C^{\otimes 2}\) at \(q = 2\) \cite[Proposition 2.5]{Demangos2016} to arbitrary prime characteristic \(p\), arbitrary \(q = p^{f_0}\), and every codimension \(1 \le k \le p - 1\), illustrating why \(S\)-stability (in the sense of sub-\(a(T)\)-modules in \cite[Definitions 1.11 and 2.6, Theorem 2.7, and Conjecture 2.17]{Demangos2016}) rather than \(\Phi(A)\)-stability is required in Manin--Mumford formulations for pure abelian \(t\)-modules (originally posed for \(\Phi(A)\)-submodules in \cite{Denis1992b}).

\begin{stmt}{Theorem 1.6}[{Torsion-Dense Non-\(\Phi(A)\)-Subspaces in Simple Pure Uniformizable \(t\)-Modules}]
\textit{Let \(q = p^{f_0}\) be any power of a prime \(p\), and let \(\mathcal{T} = C^{\otimes p} = (\mathbb{G}_a^p, \Phi)\) be the \(p\)-th Anderson Carlitz tensor power over \(K = \mathbb{F}_q(t)\). Then:}

\begin{enumerate}
\item
  \textit{\(\mathcal{T} = C^{\otimes p}\) is a simple, pure, uniformizable, regular abelian \(t\)-module of dimension \(p\) and rank \(1\): it admits no proper positive-dimensional reduced connected \(\Phi(A)\)-algebraic submodule over \(\overline{K}\) (rank \(1\) and full-rank period lattice via \cite[\S{}1.4 and Corollary 2.5.8]{AndersonThakur1990}, uniformizability via \cite[Theorem 4]{Anderson1986}, abelianness via \cite[Corollary 5.9.38]{Goss1996}, and simplicity proved directly below; compare \cite[Definition 1.10 and Proposition 2.5]{Demangos2016}).}
\item
  \textit{For every integer \(k \in \{1, \dots, p - 1\}\), the proper linear subspace}
  \[H_k := \bigl\{(x_1, \dots, x_p) \in \mathbb{G}_a^p : x_1 = \dots = x_k = 0\bigr\} \subsetneq \mathbb{G}_a^p\]
  \textit{is not invariant under \(\Phi(t)\) (hence is not a \(\Phi(A)\)-submodule), yet is invariant under \(\Phi(t^p)\) and contains a Zariski-dense subset of \(C^{\otimes p}\)-torsion points.}
\end{enumerate}
\end{stmt}

While \cite[Proposition 2.5 and Theorem 2.7]{Demangos2016} already observed that \(C^{\otimes m}\) can possess nontrivial sub-\(T^j\)-modules for suitable \(p\)-powers \(j\) (explicitly exhibiting the \(p = 2, d = 2, k = 1, q = 2\) case), Theorem 1.6 supplies the explicit family \(H_k\) uniformly for every prime \(p\), every finite field \(\mathbb{F}_q\) of characteristic \(p\), and every dimension \(p - k \in \{1, \dots, p - 1\}\), together with a self-contained proof of Zariski density of torsion in every dimension \(\ge 1\) via Lemma 5.3.

\subsection{Overview of the Proof Architecture}

The core engine of the paper (Sections 2--4) rests on a four-step mechanism that replaces the archimedean geometry of numbers in \cite{BombieriMasserZannier1999} by a genuinely non-archimedean local-field geometry adapted to Denis canonical heights:

\begin{enumerate}
\item
  \textbf{Endomorphism Local-Field Norm (Section 2.2):} For a Drinfeld \(A\)-module \(\phi\) of rank \(r\) over \(\overline{K}\) with endomorphism ring \(R = \operatorname{End}_{\overline{K}}(\phi)\) and fraction field \(E = \operatorname{Frac}(R)\) of degree \(e = [E : F] \mid r\), we prove directly from discreteness of the Drinfeld lattice \(\Lambda_\phi \subset \mathbb{C}_\infty\) that \(E\) has a unique place \(\infty_E\) above \(\infty\), and that the normalized absolute value \(|\alpha|_{\infty_E} := |N_{E/F}(\alpha)|_\infty^{1/e}\) satisfies \(\deg_x(\alpha) = |\alpha|_{\infty_E}^r\) and \(\hat{h}_\phi(\alpha(x)) = |\alpha|_{\infty_E}^r \hat{h}_\phi(x)\) for all nonzero \(\alpha \in R \setminus \{0\}\) and \(x \in \overline{K}\). Because \(\hat{h}_\phi\) is subadditive (\(\hat{h}_\phi(x \pm y) \le \hat{h}_\phi(x) + \hat{h}_\phi(y)\)) and \(r \ge 1\), the \(r\)-th root \(\|x\|_\phi := \hat{h}_\phi(x)^{1/r}\) satisfies the triangle inequality \(\|x + y\|_\phi \le \|x\|_\phi + \|y\|_\phi\) and exact \(E\)-homogeneity \(\|\alpha x\|_\phi = |\alpha|_{\infty_E} \|x\|_\phi\).
\item
  \textbf{Non-Archimedean Kernel Quotient and Auerbach-Type Basis (Section 3.1):} Given a point \(P_H = (x_1, \dots, x_g) \in H(\overline{K})\) in a proper \(\phi^g\)-algebraic subgroup \(H\), the \(R\)-module \(M := \sum_{i=1}^g R \cdot x_i\) modulo its zero-height submodule \(M_0 := \{y \in M : \hat{h}_\phi(y) = 0\}\) spans an \(E\)-vector space \(W\) of dimension \(k \le g - 1\). Extending \(\|\cdot\|_\phi\) continuously to the completion \(W_L := W \otimes_E L\) (\(L := E_{\infty_E}\)) may produce a nontrivial nullspace \(M_{\mathrm{null}} := \{v \in W_L : \|v\|_\phi = 0\}\). Quotienting to \(\overline{W}_L := W_L / M_{\mathrm{null}}\) yields a \textbf{strictly definite} norm on an \(L\)-space of dimension \(k' \le k \le g - 1\) whose closed unit ball is compact by local compactness of \(L\). Maximizing \(|\det|_L\) on the compact unit ball establishes the existence of an Auerbach-type basis \((e_1, \dots, e_{k'})\) with explicit uniform coordinate constants \((\rho_L, k')\) completely independent of \(P\) and \(H\) (Theorem 3.1).
\item
  \textbf{Exact-Cancellation Simultaneous Dirichlet Approximation (Section 3.2):} Fixing a free \(\mathbb{F}_q[a_0]\)-lattice \(R_1 = \bigoplus_{\nu=1}^{e \delta_0} \mathbb{F}_q[a_0] \gamma_\nu \subset R\), we apply the pigeonhole principle to the \(\mathbb{F}_q\)-vector space \(\mathcal{B}_D^g \subset R_1^g\) mapped into \(L^{k'}\). The local-field residue degree \(f_L\), ramification index \(e_L\), and base degree \(d_\infty\) cancel identically via \(e = e_L f_L\), producing a nonzero tuple \(\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}\) such that \(\hat{h}_\phi(\sum_{i=1}^g \alpha_i(x_i)) \le C_{\Phi} \, q^{-\frac{r \delta_0}{g - 1} D} \max_i \hat{h}_\phi(x_i)\) (Theorem 3.2). (While a single rank-deficiency relation also admits a direct coordinate-elimination pigeonhole argument, the general Auerbach formulation in Theorem 3.1 handles arbitrary subspace codimension uniformly and without coordinate choice.)
\item
  \textbf{Effective Riemann--Roch Height Lower Bound on Curves (Sections 2.4 and 4):} Since \(C\) is not contained in any proper translate of a connected \(\phi^g\)-algebraic subgroup, each nonzero \(\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}\) defines a nonconstant rational function \(f_{\boldsymbol{\alpha}} = \sum_{i=1}^g \alpha_i(x_i)\) on the normalization \(\widetilde{C}\) of \(\overline{C}\). An elementary Riemann--Roch comparison (Proposition 2.5) yields \(h(f_{\boldsymbol{\alpha}}(P)) \ge \frac{1}{2 \Delta} h_{\mathcal{D}_0}(\tilde{P}) - C(\boldsymbol{\alpha})\) with multiplicative constant \(\frac{1}{2 \Delta}\) independent of \(D\). Choosing \(D\) sufficiently large so that the exponential decay \(q^{-\frac{r \delta_0}{g-1} D}\) beats \(\frac{1}{8 \Delta}\) (and then choosing \(\varepsilon_0 > 0\) relative to that fixed \(D\)) closes the proof of Theorems 1.1 and 1.2 in a single effective inequality.
\end{enumerate}

Section 4.3 proves Corollary 1.3 via prime-to-\(p\) splitting and Frobenius conjugation; Section 4.4 proves Theorem 1.4 over higher-dimensional function fields and records unconditional Northcott finiteness corollaries over global function fields for bounded-degree sets and coordinatewise finite-rank division hulls; Section 5 develops the theory for regular abelian \(t\)-modules and proves Theorems 1.5 and 1.6.

\section{Heights, Endomorphisms, and Subgroups of Drinfeld Products}

Throughout Sections 2--4.3, \(K\) is a global function field of generic \(A\)-characteristic (a finite extension of \(F = \operatorname{Frac}(A)\)), with constant field \(\mathbb{F}_{q_K} \subset K\) of cardinality \(q_K\). In Section 4.4 we explain the minor modifications required for higher-dimensional function fields over arbitrary constant fields \(k_0 \supset \mathbb{F}_q\) equipped with divisorial Weil heights.

\subsection{Weil Heights and Denis Canonical Heights}

Let \(M_K\) be the set of places of \(K\). For each \(v \in M_K\), let \(n_v := [\kappa(v) : \mathbb{F}_{q_K}]\) be the residue degree of \(v\), and normalize the \(v\)-adic absolute value on \(K\) by \(|x|_v := q_K^{-n_v \operatorname{ord}_v(x)}\) for \(x \in K^\times\), so that the product formula \(\prod_{v \in M_K} |x|_v = 1\) holds for all \(x \in K^\times\). For any finite extension \(K' / K\) and any point \(P = [z_0 : \dots : z_d] \in \mathbb{P}^d(K')\), the logarithmic Weil height normalized relative to \(K\) is
\[h_{\mathbb{P}^d}(P) := \frac{1}{[K' : K]} \sum_{w \in M_{K'}} \log_{q_K} \max_{0 \le j \le d} |z_j|_w,\]
where \(|z|_w := q_K^{-n_w \operatorname{ord}_w(z)}\) with \(n_w := [\kappa(w) : \mathbb{F}_{q_K}]\). By the product formula, \(h_{\mathbb{P}^d}(P)\) is independent of the homogeneous representative and of the field \(K' \supset K(P)\). For \(x \in \overline{K}\), we write \(h(x) := h_{\mathbb{P}^1}([1 : x]) = \frac{1}{[K' : K]} \sum_{w \in M_{K'}} \log_{q_K}^+ |x|_w\), where \(\log_{q_K}^+(u) := \max(0, \log_{q_K} u)\); for \(P = (x_1, \dots, x_g) \in \mathbb{G}_a^g(\overline{K})\), we set \(h(P) := \sum_{i=1}^g h(x_i)\).

Let \(\phi : A \to \overline{K}\{\tau\}\) be a Drinfeld \(A\)-module of rank \(r \ge 1\) over \(\overline{K}\) of generic characteristic with structure map \(\iota : A \hookrightarrow \overline{K}\), where \(\tau\) denotes the \(q\)-power Frobenius endomorphism \(\tau(x) = x^q\) satisfying \(\tau c = c^q \tau\) for \(c \in \overline{K}\). For every \(a \in A \setminus \{0\}\), the additive polynomial \(\phi(a) = \sum_{j=0}^{r \deg(a)} c_j(a) \tau^j\) satisfies \(c_0(a) = \iota(a) \neq 0\) and \(c_{r \deg(a)}(a) \neq 0\), where \(\deg(a) := \dim_{\mathbb{F}_q}(A / aA) = d_\infty (-\operatorname{ord}_\infty(a))\), so its degree as a polynomial in \(x\) is
\[\deg_x(\phi(a)) = q^{r \deg(a)} = |a|_\infty^r.\]
Fixing any nonconstant \(a_0 \in A \setminus \mathbb{F}_q\) (with \(\delta_0 := \deg(a_0) \ge 1\), so \(|a_0|_\infty = q^{\delta_0} > 1\)), the Denis canonical height \cite[\S{}1]{Denis1992a}; \cite[Propositions 5--6]{Poonen1995} is defined for every \(x \in \overline{K}\) by
\[\hat{h}_\phi(x) := \lim_{n \to \infty} |a_0|_\infty^{-rn} h\bigl(\phi(a_0^n)(x)\bigr).\]
Passing to a finite extension \(K' / K\) over which \(\phi\) is defined, we record the fundamental properties of \(\hat{h}_\phi\).

\begin{stmt}{Lemma 2.1}[{Denis Canonical Height Properties}]
\textit{Let \(\phi\) be a Drinfeld \(A\)-module of rank \(r \ge 1\) over \(\overline{K}\). Then:}

\begin{enumerate}
\item
  \textit{The limit defining \(\hat{h}_\phi(x)\) exists for all \(x \in \overline{K}\), is independent of the choice of nonconstant \(a_0 \in A \setminus \mathbb{F}_q\), and satisfies \(|\hat{h}_\phi(x) - h(x)| \le C_\phi\) for an effectively computable constant \(C_\phi \ge 0\) depending only on the coefficients of \(\phi(a_0)\).}
\item
  \textit{For all \(x, y \in \overline{K}\),}
  \[\hat{h}_\phi(x \pm y) \le \hat{h}_\phi(x) + \hat{h}_\phi(y) \qquad \text{and} \qquad \hat{h}_\phi(-x) = \hat{h}_\phi(x).\]
\item
  \textit{For every \(x \in \overline{K}\), \(\hat{h}_\phi(x) = 0\) if and only if \(x \in \phi[\mathrm{tors}]\). In particular, \(\hat{h}_\phi(x + \zeta) = \hat{h}_\phi(x)\) for all \(x \in \overline{K}\) and all \(\zeta \in \phi[\mathrm{tors}]\).}
\item
  \textit{If \(\psi\) is another Drinfeld \(A\)-module over \(\overline{K}\) and \(\varphi : \phi \to \psi\) is a nonzero isogeny of \(x\)-degree \(\deg_x(\varphi) = q^{\deg_\tau(\varphi)}\), then}
  \[\hat{h}_\psi(\varphi(x)) = \deg_x(\varphi) \cdot \hat{h}_\phi(x) \qquad \text{for all } x \in \overline{K}.\]
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) Since \(\phi(a_0)\) is a polynomial of degree \(D_\phi := |a_0|_\infty^r \ge 2\) with nonzero leading coefficient, the standard ultrametric triangle-inequality comparison for polynomials over a non-archimedean product-formula field \cite[Proposition 1]{Denis1992a}; \cite[Propositions 5--6]{Poonen1995}; \cite[Chapter 3]{Lang1983} gives an explicit constant \(c_0 \ge 0\) (depending only on the heights of the coefficients of \(\phi(a_0)\)) such that \(|h(\phi(a_0)(y)) - D_\phi h(y)| \le c_0\) for all \(y \in \overline{K}\). Telescoping yields
\[\bigl|D_\phi^{-n} h(\phi(a_0^n)(x)) - D_\phi^{-m} h(\phi(a_0^m)(x))\bigr| \le \frac{c_0}{D_\phi - 1} D_\phi^{-m} \qquad (n \ge m \ge 0),\]
proving uniform convergence with \(|\hat{h}_\phi(x) - h(x)| \le C_\phi := \frac{c_0}{D_\phi - 1}\). For independence of \(a_0\), writing \(\hat{h}_\phi^{(a_0)}\) for the limit constructed with \(a_0\) and letting \(b \in A \setminus \mathbb{F}_q\) be any nonconstant element, applying \(|\hat{h}_\phi^{(a_0)}(y) - h(y)| \le C_\phi\) at \(y = \phi(b^n)(x)\) together with part (4) (proved below for \(\hat{h}_\phi^{(a_0)}\) and \(\varphi = \phi(b^n)\)) yields \(\hat{h}_\phi^{(b)}(x) = \lim_{n \to \infty} |b|_\infty^{-rn} h(\phi(b^n)(x)) = \lim_{n \to \infty} |b|_\infty^{-rn} \hat{h}_\phi^{(a_0)}(\phi(b^n)(x)) = \hat{h}_\phi^{(a_0)}(x)\).

(2) Enlarging the finite extension \(K' / K\) to contain \(x\) and \(y\), because every place \(w \in M_{K'}\) is non-archimedean and \(\phi(a_0^n)\) is additive, we have
\[\begin{aligned} \log_{q_K}^+ \bigl|\phi(a_0^n)(x \pm y)\bigr|_w &\le \max\Bigl(\log_{q_K}^+ \bigl|\phi(a_0^n)(x)\bigr|_w,\; \log_{q_K}^+ \bigl|\phi(a_0^n)(y)\bigr|_w\Bigr) \\ &\le \log_{q_K}^+ \bigl|\phi(a_0^n)(x)\bigr|_w + \log_{q_K}^+ \bigl|\phi(a_0^n)(y)\bigr|_w. \end{aligned}\]
Summing over \(w \in M_{K'}\), dividing by \([K' : K] |a_0|_\infty^{rn}\), and letting \(n \to \infty\) gives \(\hat{h}_\phi(x \pm y) \le \hat{h}_\phi(x) + \hat{h}_\phi(y)\), while \(|-z|_w = |z|_w\) gives \(\hat{h}_\phi(-x) = \hat{h}_\phi(x)\).

(3) If \(x \in \phi[\mathrm{tors}]\), then \(\phi(a)(x) = 0\) for some \(a \in A \setminus \{0\}\); picking \(a_0\) to be a nonconstant multiple of \(a\) gives \(\phi(a_0^n)(x) = 0\) for all \(n \ge 1\), hence \(\hat{h}_\phi(x) = 0\). Conversely, if \(\hat{h}_\phi(x) = 0\), then by (1) all points \(\phi(a_0^n)(x)\) (\(n \ge 0\)) lie in \(K'(x)\) (where \(K' / K\) is a finite extension over which \(\phi\) is defined) and have Weil height \(\le C_\phi\). By Northcott's finiteness property over the global function field \(K'(x)\) (elements of \(K'(x)\) of bounded height have bounded pole-divisor degree, hence lie in finitely many finite-dimensional Riemann--Roch spaces over the finite constant field of \(K'(x)\); more generally, for bounded degree \([K(y):K] \le d\) and bounded height, the minimal polynomial of \(y\) over \(K\) has coefficients of height bounded by \(d h(y)\) via the ultrametric elementary symmetric bounds, leaving finitely many polynomials; compare \cite[\S{}1]{Denis1992a}; \cite[Chapter 3]{Lang1983}), the orbit \(\{\phi(a_0^n)(x) : n \ge 0\}\) is finite, so \(\phi(a_0^{n_1} - a_0^{n_2})(x) = 0\) for some \(n_1 > n_2 \ge 0\), whence \(x \in \phi[\mathrm{tors}]\). Torsion invariance follows from (2): \(\hat{h}_\phi(x + \zeta) \le \hat{h}_\phi(x) + 0\) and \(\hat{h}_\phi(x) = \hat{h}_\phi((x + \zeta) - \zeta) \le \hat{h}_\phi(x + \zeta)\).

(4) Since \(\varphi\) is a polynomial of degree \(d_\varphi := \deg_x(\varphi) \ge 1\) satisfying \(\varphi \circ \phi(a_0^n) = \psi(a_0^n) \circ \varphi\), we have \(|h(\varphi(y)) - d_\varphi h(y)| \le c_\varphi\) for all \(y \in \overline{K}\). Evaluating at \(y = \phi(a_0^n)(x)\), dividing by \(|a_0|_\infty^{rn}\), and letting \(n \to \infty\) gives
\[\hat{h}_\psi(\varphi(x)) = \lim_{n \to \infty} |a_0|_\infty^{-rn} h\bigl(\varphi(\phi(a_0^n)(x))\bigr) = d_\varphi \lim_{n \to \infty} |a_0|_\infty^{-rn} h\bigl(\phi(a_0^n)(x)\bigr) = \deg_x(\varphi) \cdot \hat{h}_\phi(x). \qedhere\]
\end{proof}

\subsection{\texorpdfstring{Endomorphism Rings, Uniqueness of \(\infty_E\), and the Canonical-Height Norm}{Endomorphism Rings, Uniqueness of the Infinite Place, and the Canonical-Height Norm}}

Let \(\phi\) be a Drinfeld \(A\)-module of rank \(r \ge 1\) over \(\overline{K}\) of generic characteristic. Denote by \(R := \operatorname{End}_{\overline{K}}(\phi) \subset \overline{K}\{\tau\}\) the ring of all endomorphisms of \(\phi\) over \(\overline{K}\), and set \(E := R \otimes_A F\). The structural assertions (1)--(2) below are classical \cite{Drinfeld1974}; \cite[\S{}4.7]{Goss1996}; we collect them together with the exact height-homogeneity properties (3)--(4) needed for our local-field Auerbach construction, giving self-contained proofs of each claim from Drinfeld's analytic uniformization.

\begin{stmt}{Proposition 2.2}[{Structure of \(\operatorname{End}_{\overline{K}}(\phi)\) and Exact Height Homogeneity}]
\textit{Let \(\phi\) be a Drinfeld \(A\)-module of rank \(r \ge 1\) over \(\overline{K}\) of generic characteristic, with \(R := \operatorname{End}_{\overline{K}}(\phi)\) and \(E := R \otimes_A F\). Then:}

\begin{enumerate}
\item
  \textit{The derivative map \(d : R \to \overline{K}\) sending \(\sum_{j \ge 0} c_j \tau^j \mapsto c_0\) is an injective ring homomorphism. Consequently, \(R\) is a commutative integral domain, finitely generated as an \(A\)-module of rank \(e := [E : F]\) dividing \(r\), and \(E = \operatorname{Frac}(R)\) is a finite field extension of \(F\) of degree \(e \mid r\).}
\item
  \textit{There is a unique place \(\infty_E\) of \(E\) lying above the place \(\infty\) of \(F\).}
\item
  \textit{Defining the normalized absolute value \(|\alpha|_{\infty_E} := |N_{E/F}(\alpha)|_\infty^{1/e}\) on \(E\) (extended continuously to the completion \(L := E_{\infty_E}\)), every nonzero \(\alpha \in R \setminus \{0\}\) satisfies}
  \[\deg_x(\alpha) = |\alpha|_{\infty_E}^r \qquad \text{and} \qquad \hat{h}_\phi(\alpha(x)) = |\alpha|_{\infty_E}^r \, \hat{h}_\phi(x) \quad \text{for all } x \in \overline{K}.\]
\item
  \textit{Define \(\|x\|_\phi := \hat{h}_\phi(x)^{1/r}\) for \(x \in \overline{K}\). Then for all \(x, y \in \overline{K}\) and \(\alpha \in R\),}
  \[\|x \pm y\|_\phi \le \|x\|_\phi + \|y\|_\phi \qquad \text{and} \qquad \|\alpha(x)\|_\phi = |\alpha|_{\infty_E} \|x\|_\phi.\]
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) Suppose \(\alpha \in R \setminus \{0\}\) satisfies \(d(\alpha) = 0\). Write \(\alpha = \sum_{j = k}^m c_j \tau^j\) with \(k \ge 1\) and \(c_k \neq 0\). Choose any nonconstant \(a \in A \setminus \mathbb{F}_q\). Comparing the coefficients of \(\tau^k\) in the commutation identity \(\alpha \circ \phi(a) = \phi(a) \circ \alpha\) yields
\[c_k \, \iota(a)^{q^k} = \iota(a) \, c_k \implies \iota(a)^{q^k} = \iota(a),\]
which implies \(\iota(a) \in \mathbb{F}_{q^k}\), contradicting the fact that \(\iota(a)\) is transcendental over \(\mathbb{F}_q\) (by generic characteristic, \(\iota : A \hookrightarrow \overline{K}\) is injective and \(a \in A \setminus \mathbb{F}_q\) is transcendental over \(\mathbb{F}_q\)). Thus \(d : R \hookrightarrow \overline{K}\) is injective, so \(R\) is a commutative integral domain.

Let \(K_0 / K\) be a finite (possibly inseparable) extension over which \(\phi\) is defined, so \(\phi(a_0) = \sum_{\ell=0}^D c_\ell \tau^\ell \in K_0\{\tau\}\) with \(D := r \deg(a_0) \ge 1\) and \(c_D \neq 0\) for a nonconstant \(a_0 \in A \setminus \mathbb{F}_q\). For any \(\alpha = \sum_{j=0}^m b_j \tau^j \in R\), comparing the coefficients of \(\tau^{D + j}\) in \(\alpha \circ \phi(a_0) = \phi(a_0) \circ \alpha\) successively from \(j = m\) downward yields \(c_D b_j^{q^D} - c_D^{q^j} b_j = \text{(an expression in } c_\ell \text{ and } b_{j+1}, \dots, b_m)\), a separable polynomial equation in \(b_j\) (its derivative with respect to \(b_j\) is \(-c_D^{q^j} \neq 0\)) over \(K_0(b_{j+1}, \dots, b_m)\). Consequently, every element of \(R\) has coefficients in \(K_0^{\mathrm{sep}} \subset \overline{K_0} = \overline{K}\), i.e., \(\operatorname{End}_{\overline{K}}(\phi) = \operatorname{End}_{K_0^{\mathrm{sep}}}(\phi)\) (and the same downward recursion on \(\varphi \circ \phi_i(a_0) = \phi_j(a_0) \circ \varphi\) gives \(\operatorname{Hom}_{\overline{K}}(\phi_i, \phi_j) = \operatorname{Hom}_{K_{\mathrm{def}}^{\mathrm{sep}}}(\phi_i, \phi_j)\) over a common field of definition \(K_{\mathrm{def}}\); in particular, over a general base field \(K\) as in Section 4.4, every \(\alpha \in R\) is algebraic over \(K_0\), avoiding any circularity before proving finite generation of \(R\)). Fix a place \(v \mid \infty\) of \(K_0\) and embed \(\overline{K_0} \hookrightarrow \mathbb{C}_v := \widehat{\overline{K}}_v\). By Drinfeld's analytic uniformization \cite{Drinfeld1974}; \cite[Theorem 4.6.9]{Goss1996}, \(\phi\) corresponds to a discrete projective \(A\)-lattice \(\Lambda_\phi \subset \mathbb{C}_v\) of rank \(r\), and \(d : R \hookrightarrow \mathbb{C}_v\) identifies \(R\) with the ring of multipliers \(\{\lambda \in \mathbb{C}_v : \lambda \Lambda_\phi \subset \Lambda_\phi\}\). Since \(\Lambda_\phi\) is a finitely generated projective \(A\)-module of rank \(r\), \(\operatorname{End}_A(\Lambda_\phi)\) is a finitely generated \(A\)-module, so \(R \hookrightarrow \operatorname{End}_A(\Lambda_\phi)\) is a finitely generated \(A\)-module and \(E = R \otimes_A F\) is a finite field extension of \(F\) embedded into \(\operatorname{End}_F(\Lambda_\phi \otimes_A F) \cong M_r(F)\). Because \(\Lambda_\phi \otimes_A F\) is an \(E\)-vector space of \(F\)-dimension \(r\), its \(E\)-dimension \(r / e\) is a positive integer, so \(e = [E : F] \mid r\).

(2) Let \(w_1\) be the place of \(E\) above \(\infty\) induced by the embedding \(d : E \hookrightarrow \mathbb{C}_v\). Suppose for contradiction that \(E\) has a second place \(w_2 \neq w_1\) lying above \(\infty\). Let \(\mathcal{O}_E\) be the integral closure of \(A\) in \(E\); then \(R\) is an \(A\)-order of finite index in \(\mathcal{O}_E\), so there is a nonzero \(c \in A \setminus \{0\}\) with \(c \mathcal{O}_E \subset R\). By the Riemann--Roch theorem on the smooth projective curve of \(E\), for any integer \(M \ge 1\) sufficiently large, there exists a nonzero element \(\beta \in \mathcal{O}_E\) having a pole only at \(w_2\) and a zero of order at least \(M\) at \(w_1\). Then \(\alpha := c \beta \in R \setminus \{0\}\) satisfies \(|d(\alpha)|_v = |\alpha|_{w_1} \to 0\) as \(M \to \infty\). Picking any nonzero period \(\lambda_0 \in \Lambda_\phi \setminus \{0\}\), we obtain nonzero lattice elements \(d(\alpha) \lambda_0 \in \Lambda_\phi \setminus \{0\}\) with \(|d(\alpha) \lambda_0|_v \to 0\), contradicting the discreteness of \(\Lambda_\phi\) in \(\mathbb{C}_v\). Thus \(\infty_E = w_1\) is the unique place of \(E\) above \(\infty\).

(3) Let \(\alpha \in R \setminus \{0\}\). Since \(d(\alpha) \neq 0\), the additive polynomial \(\alpha : \mathbb{G}_a \to \mathbb{G}_a\) is separable (its derivative \(d(\alpha)\) is nonzero everywhere), so its degree \(\deg_x(\alpha)\) equals the cardinality of its kernel \(\ker(\alpha) \subset \mathbb{G}_a(\mathbb{C}_v)\). Via the analytic uniformization \(\exp_\phi : \mathbb{C}_v / \Lambda_\phi \xrightarrow{\;\sim\;} \mathbb{G}_a(\mathbb{C}_v)\), we have \(\ker(\alpha) \cong d(\alpha)^{-1} \Lambda_\phi / \Lambda_\phi \cong \Lambda_\phi / d(\alpha) \Lambda_\phi\). Because \(\Lambda_\phi \otimes_A F \cong E^{r/e}\), the determinant of multiplication by \(\alpha\) on the \(r\)-dimensional \(F\)-vector space \(\Lambda_\phi \otimes_A F\) equals \(N_{E/F}(\alpha)^{r/e} \in A\). Since \(\Lambda_\phi\) is a finitely generated projective \(A\)-module of rank \(r\), the structure theorem for finitely generated modules over the Dedekind domain \(A\) yields
\[\deg_x(\alpha) = \#(\Lambda_\phi / d(\alpha) \Lambda_\phi) = \#\bigl(A / N_{E/F}(\alpha)^{r/e} A\bigr) = |N_{E/F}(\alpha)|_\infty^{r/e} = |\alpha|_{\infty_E}^r.\]
Applying Lemma 2.1(4) to the isogeny \(\varphi = \alpha : \phi \to \phi\) then gives \(\hat{h}_\phi(\alpha(x)) = \deg_x(\alpha) \hat{h}_\phi(x) = |\alpha|_{\infty_E}^r \hat{h}_\phi(x)\) for all \(x \in \overline{K}\).

(4) Since \(r \ge 1\), the elementary inequality \((u + v)^{1/r} \le u^{1/r} + v^{1/r}\) holds for all \(u, v \ge 0\) (as \((u^{1/r} + v^{1/r})^r \ge u + v\) by nonnegativity of the intermediate terms, or concavity of \(t \mapsto t^{1/r}\)). Combining this with Lemma 2.1(2) yields
\[\|x \pm y\|_\phi = \hat{h}_\phi(x \pm y)^{1/r} \le \bigl(\hat{h}_\phi(x) + \hat{h}_\phi(y)\bigr)^{1/r} \le \|x\|_\phi + \|y\|_\phi,\]
and taking \(r\)-th roots of (3) gives \(\|\alpha(x)\|_\phi = |\alpha|_{\infty_E} \|x\|_\phi\).
\end{proof}

\begin{rmk}{Remark 2.3}
The absolute value \(|\cdot|_{\infty_E}\) on \(L := E_{\infty_E}\) is non-archimedean (ultrametric) because \(\infty_E\) is a place of the function field \(E\); uniqueness of the place \(\infty_E\) above \(\infty\) gives the norm formula \(|\alpha|_{\infty_E} = |N_{L/F_\infty}(\alpha)|_\infty^{1/e}\), which is the unique extension of \(|\cdot|_\infty\) from \(F_\infty\) to \(L\). Let \(e_L\) and \(f_L\) be the ramification index and residue degree of \(L / F_\infty\), so that \(e_L f_L = [L : F_\infty] = e\) and the residue field \(\kappa_L\) of \(L\) has cardinality \(q^{d_\infty f_L}\). For a uniformizer \(\varpi_L \in L\), we have \(|N_{L/F_\infty}(\varpi_L)|_\infty = q^{-d_\infty f_L}\), hence
\[|\varpi_L|_{\infty_E} = q^{-\frac{d_\infty f_L}{e}} = q^{-\frac{d_\infty}{e_L}} =: \rho_L^{-1}, \qquad \rho_L := q^{\frac{d_\infty}{e_L}} > 1,\]
and the value group is \(|L^\times|_{\infty_E} = \rho_L^{\mathbb{Z}}\).
\end{rmk}

\subsection{\texorpdfstring{Classification of Connected \(\Phi\)-Algebraic Subgroups}{Classification of Connected Phi-Algebraic Subgroups}}

Let \(\Phi = (\phi_1, \dots, \phi_g)\) be a finite product of Drinfeld \(A\)-modules over \(\overline{K}\) sharing the same generic-characteristic structure map \(\iota : A \hookrightarrow \overline{K}\). Partition \(\{1, \dots, g\}\) into \textbf{isogeny classes} \(I_1 \sqcup \dots \sqcup I_s = \{1, \dots, g\}\), where \(i, j\) belong to the same class \(I_\nu\) if and only if there exists a nonzero isogeny \(\phi_i \to \phi_j\) over \(\overline{K}\). (Recall that isogeny is an equivalence relation on Drinfeld \(A\)-modules over \(\overline{K}\): if \(\varphi : \phi_i \to \phi_j\) is a nonzero isogeny, then \(\ker(\varphi) \subset \phi_i[a]\) for some \(a \in A \setminus \{0\}\), so there exists a dual isogeny \(\hat{\varphi} : \phi_j \to \phi_i\) with \(\hat{\varphi} \circ \varphi = \phi_i(a)\); see \cite[\S{}4.7]{Goss1996}.) The classification of reduced connected \(\Phi\)-submodules via endomorphism-linear equations and isogeny-class splitting goes back to \cite{Thiery1995} (for a single power, also recorded in \cite[Theorem 2.9]{Demangos2016}), \cite[Theorems 1.1 and 2.1]{Brownawell1996} (for products of powers of mutually nonisogenous Drinfeld and quasi-periodic modules), \cite{Denis1992b}, \cite{Scanlon2002}, and \cite{Ghioca2005}; we give a short self-contained algebraic proof below with careful attention to inseparability that extends directly to \(S\)-stable subgroups in Section 4.3.

\begin{stmt}{Proposition 2.4}[{Splitting and Presentation of Connected \(\Phi\)-Algebraic Subgroups}]
\textit{Let \(H \subset \mathbb{G}_{a, \overline{K}}^g\) be a reduced connected \(\Phi\)-algebraic subgroup of dimension \(m < g\).}

\begin{enumerate}
\item
  \textit{There exists a surjective homomorphism of \(\Phi\)-modules (an \(\mathbb{F}_q\)-linear polynomial map) \(P = (P_1, \dots, P_g) : \mathbb{G}_{a, \overline{K}}^g \twoheadrightarrow \mathbb{G}_{a, \overline{K}}\) onto a Drinfeld \(A\)-module \(\psi\) over \(\overline{K}\) such that \(H \subset \ker(P)\) and each nonzero component \(P_i : \phi_i \to \psi\) is an isogeny of Drinfeld \(A\)-modules.}
\item
  \textit{The subgroup \(H\) decomposes as a direct product}
  \[H = H_1 \times \dots \times H_s \subset \prod_{\nu=1}^s \mathbb{G}_{a, \overline{K}}^{I_\nu},\]
  \textit{where each \(H_\nu \subset \mathbb{G}_{a, \overline{K}}^{I_\nu}\) is a reduced connected \(\Phi_{I_\nu}\)-algebraic subgroup. In particular, if \(H \subsetneq \mathbb{G}_{a, \overline{K}}^g\), then \(H_\nu \subsetneq \mathbb{G}_{a, \overline{K}}^{I_\nu}\) for at least one isogeny class \(I_\nu\).}
\item
  \textit{If all factors \(\phi_1, \dots, \phi_g\) equal a single Drinfeld \(A\)-module \(\phi\) with \(R := \operatorname{End}_{\overline{K}}(\phi)\) and \(E := \operatorname{Frac}(R)\), then for every point \(P_H = (x_1, \dots, x_g) \in H_1(\overline{K})\) of any proper (not necessarily connected) \(\phi^g\)-algebraic subgroup \(H_1 \subsetneq \mathbb{G}_{a, \overline{K}}^g\), there exists a nonzero tuple \((\alpha_1, \dots, \alpha_g) \in R^g \setminus \{0\}\) such that \(\sum_{i=1}^g \alpha_i(x_i) = 0\). Equivalently, the \(R\)-submodule \(M := \sum_{i=1}^g R \cdot x_i \subset \mathbb{G}_a(\overline{K})\) satisfies \(\dim_E(M \otimes_R E) \le g - 1\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) Since \(H\) is a reduced connected algebraic subgroup of \(\mathbb{G}_{a, \overline{K}}^g\) of dimension \(m < g\) over an algebraically closed field \(\overline{K}\) of characteristic \(p\), the quotient algebraic group \(Q := \mathbb{G}_{a, \overline{K}}^g / H\) is a smooth connected commutative unipotent group of exponent \(p\) and dimension \(g - m \ge 1\), hence isomorphic as an algebraic group to \(\mathbb{G}_{a, \overline{K}}^{g - m}\) \cite[Chapter VII, \S{}2, Proposition 11]{Serre1988}. Because \(H\) is \(\Phi(A)\)-stable, the quotient morphism \(\pi : \mathbb{G}_a^g \twoheadrightarrow Q\) induces a ring homomorphism \(\overline{\Phi} : A \to \operatorname{End}_{\overline{K}}(Q)\) satisfying \(\overline{\Phi}(a) \circ \pi = \pi \circ \Phi(a)\) for all \(a \in A\).

We first construct a reduced connected \(\Phi\)-algebraic subgroup \(H' \subset \mathbb{G}_{a, \overline{K}}^g\) of dimension \(g - 1\) containing \(H\). If \(m = g - 1\), take \(H' := H\). If \(m < g - 1\), there exists a coordinate \(i_0 \in \{1, \dots, g\}\) such that the coordinate axis \(L_{i_0} := \{x_j = 0 \text{ for } j \neq i_0\}\) is not contained in \(H\). Because \(L_{i_0}\) is a connected \(\Phi\)-algebraic subgroup of dimension \(1\) and \(L_{i_0} \cap H\) is a proper closed subgroup of \(L_{i_0}\) (hence finite), the sum \(H_1 := H + L_{i_0} \subset \mathbb{G}_a^g\) is a reduced connected \(\Phi\)-algebraic subgroup of dimension \(m + 1\). Repeating this step \(g - 1 - m\) times produces a reduced connected \(\Phi\)-algebraic subgroup \(H' \subset \mathbb{G}_a^g\) containing \(H\) of dimension \(g - 1\).

Now the quotient \(Q' := \mathbb{G}_a^g / H' \cong \mathbb{G}_a\) has dimension \(1\), with surjective smooth quotient morphism \(P = (P_1, \dots, P_g) : \mathbb{G}_a^g \twoheadrightarrow \mathbb{G}_a\) (so each \(P_i \in \overline{K}\{\tau_p\}\) is an additive polynomial, where \(\tau_p(x) = x^p\), and not all \(dP_i\) vanish) and induced \(A\)-action \(\psi : A \to \overline{K}\{\tau_p\}\) satisfying \(\psi(a) \circ P_i = P_i \circ \phi_i(a)\) for all \(a \in A\) and \(i = 1, \dots, g\). Since \(d\Phi(a) = \iota(a) I_g\) and \(dP \neq 0\), we have \(d\psi(a) = \iota(a)\) for all \(a \in A\). Furthermore, because \(P_i \neq 0\) for at least one \(i\), take any \(i\) with \(P_i \neq 0\) and write \(P_i = \gamma_i \tau_p^{k_i} + \text{higher terms}\) with \(\gamma_i \neq 0\) and \(k_i \ge 0\). Comparing the lowest \(\tau_p\)-terms in \(\psi(a) \circ P_i = P_i \circ \phi_i(a)\) for a nonconstant \(a \in A \setminus \mathbb{F}_q\) yields
\[d\psi(a) \cdot \gamma_i = \gamma_i \cdot \iota(a)^{p^{k_i}} \implies \iota(a) = \iota(a)^{p^{k_i}}.\]
Since \(\iota(a) \notin \overline{\mathbb{F}_q}\) (generic characteristic), this forces \(k_i = 0\) for \textbf{every} \(i\) with \(P_i \neq 0\). Next, for every \(c \in \mathbb{F}_q^\times \subset A\), comparing \(\psi(c) \circ P_i = P_i \circ c\) and noting \(\psi(c)\) has \(\tau_p\)-degree \(0\) (as \(\psi(c)^q = \psi(c)\) in the domain \(\overline{K}\{\tau_p\}\) and \(d\psi(c) = c\), with \(\psi(0) = 0\) automatic) gives \(\psi(c) = c\), whence \(c P_i = P_i c\) so every \(P_i\) lies in \(\overline{K}\{\tau\}\) (i.e., is \(\mathbb{F}_q\)-linear) and \(\psi(A) \subset \overline{K}\{\tau\}\). Since \(\deg_\tau(\psi(a)) = \deg_\tau(\phi_i(a)) = r_i \deg(a) > 0\) for nonconstant \(a \in A\), \(\psi\) is a Drinfeld \(A\)-module of generic characteristic and every nonzero \(P_i : \phi_i \to \psi\) is an isogeny of Drinfeld \(A\)-modules.

(2) By (1), every reduced connected \(\Phi\)-algebraic subgroup \(H' \subset \mathbb{G}_a^g\) of codimension \(1\) is the connected kernel of a morphism \(P = (P_1, \dots, P_g) : \mathbb{G}_a^g \twoheadrightarrow \psi\) whose nonzero components \(P_i : \phi_i \to \psi\) are all isogenies to the same Drinfeld module \(\psi\); hence all indices \(i\) with \(P_i \neq 0\) belong to a single isogeny class \(I_\nu\). Thus \(H'\) is of the form \(H'_\nu \times \mathbb{G}_a^{I_\nu^c}\).

Now let \(H \subset \mathbb{G}_a^g\) be any reduced connected \(\Phi\)-algebraic subgroup of dimension \(m < g\). Choose a subset \(J \subset \{1, \dots, g\}\) of cardinality \(|J| = g - m\) such that the coordinate subspace \(\overline{K}^J = \operatorname{Lie}(\mathbb{G}_a^J)\) is a vector-space complement to \(\operatorname{Lie}(H)\) in \(\overline{K}^g = \operatorname{Lie}(\mathbb{G}_a^g)\), i.e., \(\operatorname{Lie}(H) \oplus \operatorname{Lie}(\mathbb{G}_a^J) = \overline{K}^g\). For each \(j \in J\), put \(H^{(j)} := H + \mathbb{G}_a^{J \setminus \{j\}}\). Because \(\operatorname{Lie}(H) \cap \operatorname{Lie}(\mathbb{G}_a^{J \setminus \{j\}}) = 0\), the subgroup \(H \cap \mathbb{G}_a^{J \setminus \{j\}}\) is finite (in fact \'etale), so \(H^{(j)}\) is a reduced connected (hence smooth) \(\Phi\)-algebraic subgroup of dimension \(m + (g - m - 1) = g - 1\) containing \(H\). By inclusion and equality of dimensions, \(\operatorname{Lie}(H^{(j)}) = \operatorname{Lie}(H) \oplus \operatorname{Lie}(\mathbb{G}_a^{J \setminus \{j\}})\) for every \(j \in J\). Consequently,
\[\operatorname{Lie}\left(\bigcap_{j \in J} H^{(j)}\right) = \bigcap_{j \in J} \bigl(\operatorname{Lie}(H) \oplus \operatorname{Lie}(\mathbb{G}_a^{J \setminus \{j\}})\bigr) = \operatorname{Lie}(H),\]
so \(\dim\bigl(\bigcap_{j \in J} H^{(j)}\bigr) \le \dim \operatorname{Lie}(H) = \dim H\) and hence \(H = \bigl(\bigcap_{j \in J} H^{(j)}\bigr)_{\mathrm{red}}^\circ\). Because each codimension-\(1\) subgroup \(H^{(j)}\) splits across the isogeny classes \(I_1, \dots, I_s\), so does the reduced identity component of their intersection: \(H = \prod_{\nu=1}^s H_\nu\) with \(H_\nu = (H \cap \mathbb{G}_a^{I_\nu})_{\mathrm{red}}^\circ\).

(3) Let \(H_1 \subsetneq \mathbb{G}_a^g\) be any proper \(\phi^g\)-algebraic subgroup, and let \(H_0 := (H_1)_{\mathrm{red}}^\circ \subsetneq \mathbb{G}_a^g\). By (1), there exists a Drinfeld \(A\)-module \(\psi\) and homomorphisms \(P_i : \phi \to \psi\) (not all zero, each nonzero one an isogeny) such that \(H_0 \subset \ker(P)\). Choose any nonzero dual isogeny \(\hat{\varphi} : \psi \to \phi\) (say the dual of a nonzero \(P_{i_1}\)), and set \(\beta_i := \hat{\varphi} \circ P_i \in R = \operatorname{End}_{\overline{K}}(\phi)\) for \(i = 1, \dots, g\). Then \((\beta_1, \dots, \beta_g) \in R^g \setminus \{0\}\) and \(\sum_{i=1}^g \beta_i(y_i) = 0\) for all \((y_1, \dots, y_g) \in H_0(\overline{K})\). Since the finite group of geometric connected components \(\pi_0((H_1)_{\mathrm{red}})(\overline{K}) = H_1(\overline{K}) / H_0(\overline{K})\) is a finite \(A\)-module, there exists a nonzero \(a \in A \setminus \{0\}\) such that \(\phi^g(a)(H_1(\overline{K})) \subset H_0(\overline{K})\). Setting \(\alpha_i := \phi(a) \circ \beta_i \in R\) gives \((\alpha_1, \dots, \alpha_g) \in R^g \setminus \{0\}\) (as \(R\) is an integral domain) satisfying \(\sum_{i=1}^g \alpha_i(x_i) = 0\) for all \((x_1, \dots, x_g) \in H_1(\overline{K})\). Thus \(x_1, \dots, x_g\) are \(E\)-linearly dependent in \(M \otimes_R E\), so \(\dim_E(M \otimes_R E) \le g - 1\).
\end{proof}

\subsection{Effective Weil Height Lower Bound on Curves via Riemann--Roch}

To keep our bounded height constants completely effective and ensure that the multiplicative lower-bound coefficient is independent of the parameter \(D\) in our Dirichlet approximation step, we record an elementary Riemann--Roch height comparison on smooth projective curves over any product-formula field \((K, M_K)\).

\begin{stmt}{Proposition 2.5}[{Effective Height Lower Bound on Smooth Projective Curves}]
\textit{Let \(\widetilde{C}\) be a smooth, projective, geometrically integral curve of genus \(g_C\) over \(\overline{K}\), let \(\mathcal{D}_0\) be an ample divisor on \(\widetilde{C}\) of degree \(\Delta := \deg(\mathcal{D}_0) \ge 1\), and let \(h_{\mathcal{D}_0} : \widetilde{C}(\overline{K}) \to \mathbb{R}\) be a fixed Weil height function associated to \(\mathcal{D}_0\). Then for every nonconstant morphism \(f : \widetilde{C} \to \mathbb{P}^d_{\overline{K}}\) (\(d \ge 1\)), letting \(\deg(f) := \deg(f^* \mathcal{O}_{\mathbb{P}^d}(1)) \ge 1\), there exists a constant \(C(f, \mathcal{D}_0, h_{\mathcal{D}_0}) \ge 0\) such that}
\[h_{\mathbb{P}^d}\bigl(f(\tilde{P})\bigr) \ge \frac{\deg(f)}{2 \Delta} \, h_{\mathcal{D}_0}(\tilde{P}) - C(f, \mathcal{D}_0, h_{\mathcal{D}_0}) \qquad \text{for all } \tilde{P} \in \widetilde{C}(\overline{K}).\]
\textit{Moreover, when \(K\) is an effectively presented global function field and \(\widetilde{C}\), \(\mathcal{D}_0\), \(f\), and \(h_{\mathcal{D}_0}\) are explicitly presented (specifically, \(h_{\mathcal{D}_0} = \frac{1}{r_0} h_{\mathbb{P}^M} \circ \iota_0\) for an explicitly given base-point-free morphism \(\iota_0 : \widetilde{C} \to \mathbb{P}^M\) with \(\iota_0^* \mathcal{O}_{\mathbb{P}^M}(1) \cong \mathcal{O}_{\widetilde{C}}(r_0 \mathcal{D}_0)\), such as the coordinate sum \(h_{\mathcal{D}_0}(\tilde{P}) = \sum_{i=1}^g h_{\mathbb{P}^{d_i}}(P_i)\) used in Sections 4 and 5), the constant \(C(f, \mathcal{D}_0, h_{\mathcal{D}_0})\) is effectively computable from these explicit presentations.}
\end{stmt}

\begin{proof}[Proof]
Set \(d_1 := \deg(f) \ge 1\) and \(\mathcal{D}_1 := f^* H\), where \(H \subset \mathbb{P}^d_{\overline{K}}\) is a hyperplane not containing \(f(\widetilde{C})\), so that \(h_{\mathcal{D}_1}(\tilde{P}) = h_{\mathbb{P}^d}(f(\tilde{P})) + O(1)\) \cite[Theorem 2.3.8 and \S{}2.3.11]{BombieriGubler2006}; \cite[Chapter 4]{Lang1983} (compare \cite[Theorem B.3.2]{HindrySilverman2000} over number fields). Choose positive integers \(m, n \ge 1\) explicitly by
\[m := 2 g_C + 1, \qquad n := \left\lceil \frac{2 m}{d_1} \right\rceil.\]
Consider the divisor \(\mathcal{D}_{\mathrm{RR}} := n \Delta \mathcal{D}_1 - (n d_1 - m) \mathcal{D}_0\) on \(\widetilde{C}\). Its degree is
\[\deg(\mathcal{D}_{\mathrm{RR}}) = n \Delta d_1 - (n d_1 - m) \Delta = m \Delta \ge 2 g_C + 1 > 2 g_C.\]
By the Riemann--Roch theorem on the smooth projective curve \(\widetilde{C}\), any divisor of degree \(\ge 2 g_C\) is base-point-free \cite[Chapter IV, Corollary 3.2]{Hartshorne1977}. Hence the complete linear system \(|\mathcal{D}_{\mathrm{RR}}|\) defines a global morphism \(\varphi_{\mathrm{RR}} : \widetilde{C} \to \mathbb{P}^{N_{\mathrm{RR}}}_{\overline{K}}\) with \(\varphi_{\mathrm{RR}}^* \mathcal{O}_{\mathbb{P}^{N_{\mathrm{RR}}}}(1) \cong \mathcal{O}_{\widetilde{C}}(\mathcal{D}_{\mathrm{RR}})\). Since \(h_{\mathbb{P}^{N_{\mathrm{RR}}}}(\varphi_{\mathrm{RR}}(\tilde{P})) \ge 0\) everywhere, Weil's height machine (additivity and functoriality) gives a constant \(c_{\mathrm{RR}} \ge 0\) such that
\[n \Delta \, h_{\mathbb{P}^d}(f(\tilde{P})) - (n d_1 - m) h_{\mathcal{D}_0}(\tilde{P}) = h_{\mathcal{D}_{\mathrm{RR}}}(\tilde{P}) + O(1) \ge -c_{\mathrm{RR}} \qquad \text{for all } \tilde{P} \in \widetilde{C}(\overline{K}).\]

To justify effectivity when \(\widetilde{C}\), \(f\), \(\mathcal{D}_0\), and \(h_{\mathcal{D}_0} = \frac{1}{r_0} h_{\mathbb{P}^M} \circ \iota_0\) are explicitly presented over an effectively presented global function field \(K\) (passing to a finite extension \(K_1 / K\) of definition), replace the relation above by its \(r_0\)-th multiple so that both \(r_0 n \Delta \mathcal{D}_1\) and \(r_0(n d_1 - m) \mathcal{D}_0\) are pulled back from explicitly given morphisms: the Veronese composition of \(f\) yields a base-point-free presentation \(Z = [Z_0 : \dots : Z_{R_1}]\) of the line bundle \(\mathcal{L} := \mathcal{O}_{\widetilde{C}}(r_0 n \Delta \mathcal{D}_1)\), while the Segre product of \(\varphi_{\mathrm{RR}}^{\otimes r_0}\) (computed explicitly by Riemann--Roch linear algebra) and \(\iota_0^{\otimes (n d_1 - m)}\) yields a second base-point-free presentation \(W = [W_0 : \dots : W_{R_2}]\) of the same line bundle \(\mathcal{L}\). On the projective image of \(\widetilde{C}\) defined by \([Z : W]\) (with \(Z\) and \(W\) normalized in a common trivialization of \(\mathcal{L}\)), the coordinates \(Z_i\) have no common zero, so effective homogeneous ideal membership (e.g., via Gr\"obner bases for the homogeneous ideal of the image curve) produces an explicit integer \(N \ge 1\) and explicit homogeneous polynomials \(G_{ij}(Z, W)\) over \(K_1\) of degree \(N - 1\) satisfying the congruence modulo the homogeneous ideal of the image curve
\[W_j^N = \sum_{i=0}^{R_1} Z_i \, G_{ij}(Z, W) \qquad (0 \le j \le R_2)\]
at every point of the image curve.
For any finite extension \(K' \supset K_1\) containing \(\tilde{P}\) and every non-archimedean place \(w \in M_{K'}\), set \(Z_w := \max_i |Z_i|_w\), \(W_w := \max_j |W_j|_w\), and
\[C_w^+ := \max\Bigl(1,\; \max_{i, j} \|G_{ij}\|_w\Bigr) \ge 1,\]
where \(\|G_{ij}\|_w\) is the maximum \(w\)-adic absolute value of the coefficients of \(G_{ij}\) (so \(\|G_{ij}\|_w \le 1\), hence \(C_w^+ = 1\), at all but finitely many places \(w\)). By the ultrametric inequality, \(W_w^N \le C_w^+ Z_w \max(Z_w, W_w)^{N - 1}\): if \(W_w \ge Z_w\), dividing by \(W_w^{N - 1}\) gives \(W_w \le C_w^+ Z_w\), while if \(W_w < Z_w\), then \(W_w < Z_w \le C_w^+ Z_w\) directly because \(C_w^+ \ge 1\). Thus \(W_w \le C_w^+ Z_w\) holds at every place \(w \in M_{K'}\). Setting the explicit nonnegative constant
\[c_{\mathrm{elim}} := \frac{1}{[K_1 : K]} \sum_{v \in M_{K_1}} \log_{q_K} C_v^+ \ge 0\]
(whose normalized sum over \(M_{K'}\) is independent of \(K' \supset K_1\): for any \(c \in K_1^\times\) and any place \(w \in M_{K'}\) over \(v \in M_{K_1}\), \(\operatorname{ord}_w(c) = e(w/v)\operatorname{ord}_v(c)\) and \(n_w = f(w/v) n_v\) give \(|c|_w = |c|_v^{e(w/v) f(w/v)}\), hence \(\log_{q_K} C_w^+ = e(w/v) f(w/v) \log_{q_K} C_v^+\), and the fundamental identity \(\sum_{w \mid v} e(w/v) f(w/v) = [K' : K_1]\) yields \(\frac{1}{[K' : K]} \sum_{w \in M_{K'}} \log_{q_K} C_w^+ = \frac{1}{[K_1 : K]} \sum_{v \in M_{K_1}} \log_{q_K} C_v^+\)) and summing \(\log_{q_K}\) over \(w \in M_{K'}\) yields
\[r_0 h_{\mathbb{P}^{N_{\mathrm{RR}}}}(\varphi_{\mathrm{RR}}(\tilde{P})) + r_0(n d_1 - m) h_{\mathcal{D}_0}(\tilde{P}) \le r_0 n \Delta \, h_{\mathbb{P}^d}(f(\tilde{P})) + c_{\mathrm{elim}},\]
giving \(c_{\mathrm{RR}} := c_{\mathrm{elim}} / r_0\) explicitly (since \(h_{\mathbb{P}^{N_{\mathrm{RR}}}} \ge 0\), and \(h_{\mathcal{D}_0} = \frac{1}{r_0} h_{\mathbb{P}^M} \circ \iota_0 \ge 0\) gives \(c_0 = 0\)).

In the general (non-effective) case, since \(\mathcal{D}_0\) is ample, \(h_{\mathcal{D}_0}(\tilde{P}) \ge -c_0\) for all \(\tilde{P} \in \widetilde{C}(\overline{K})\) (for a constant \(c_0 \ge 0\) depending only on \(h_{\mathcal{D}_0}\)). By our choice of \(n \ge 2 m / d_1\), we have \(n d_1 - m \ge \frac{1}{2} n d_1 > 0\). Dividing by \(n \Delta\) and using \(\frac{n d_1 - m}{n \Delta} \ge \frac{d_1}{2 \Delta}\) together with \(h_{\mathcal{D}_0}(\tilde{P}) + c_0 \ge 0\) yields
\[\begin{aligned}
h_{\mathbb{P}^d}(f(\tilde{P}))
&\ge \frac{n d_1 - m}{n \Delta} \bigl(h_{\mathcal{D}_0}(\tilde{P}) + c_0\bigr) - \frac{n d_1 - m}{n \Delta} c_0 - \frac{c_{\mathrm{RR}}}{n \Delta} \\
&\ge \frac{d_1}{2 \Delta} h_{\mathcal{D}_0}(\tilde{P}) - \frac{n d_1 - 2 m}{2 n \Delta} c_0 - \frac{c_{\mathrm{RR}}}{n \Delta}
\ge \frac{d_1}{2 \Delta} h_{\mathcal{D}_0}(\tilde{P}) - \frac{d_1 c_0}{2 \Delta} - \frac{c_{\mathrm{RR}}}{n \Delta},
\end{aligned}\]
where the final inequality holds because \(\frac{n d_1 - 2 m}{2 n \Delta} = \frac{d_1}{2 \Delta} - \frac{m}{n \Delta} \le \frac{d_1}{2 \Delta}\) and \(c_0 \ge 0\). Setting \(C(f, \mathcal{D}_0, h_{\mathcal{D}_0}) := \frac{c_{\mathrm{RR}}}{n \Delta} + \frac{d_1 c_0}{2 \Delta}\) completes the proof.
\end{proof}

\section{Non-Archimedean Auerbach Bases and Simultaneous Dirichlet Approximation}

In this section we establish the two core local-field Diophantine lemmas that replace the archimedean geometry of numbers of \cite{BombieriMasserZannier1999} in positive characteristic. Both results hold for any complete locally compact non-archimedean valued field \((L, |\cdot|_L)\) arising as the completion \(L = E_{\infty_E}\) of the endomorphism field \(E\) of a Drinfeld \(A\)-module (and also for \((F_{a, \infty}, |\cdot|_a)\) in Section 5).

\subsection{Continuous Extension, Nullspace Quotient, and Non-Archimedean Auerbach Bases}

Let \((L, |\cdot|_L)\) be a locally compact non-archimedean valued field with ring of integers \(\mathcal{O}_L := \{\lambda \in L : |\lambda|_L \le 1\}\), uniformizer \(\varpi_L \in \mathcal{O}_L\), residue field \(\kappa_L := \mathcal{O}_L / \varpi_L \mathcal{O}_L\) of finite cardinality \(q_L := \#\kappa_L\), and value group \(|L^\times|_L = \rho_L^{\mathbb{Z}}\) where \(\rho_L := |\varpi_L|_L^{-1} > 1\).

Notice carefully that our canonical-height norm \(\|\cdot\|_\phi = \hat{h}_\phi(\cdot)^{1/r}\) satisfies the ordinary (archimedean-style) triangle inequality \(\|u + v\|_\phi \le \|u\|_\phi + \|v\|_\phi\) rather than the ultrametric triangle inequality, while satisfying exact homogeneity \(\|\lambda u\|_\phi = |\lambda|_L \|u\|_\phi\) with respect to the \textbf{non-archimedean} absolute value \(|\cdot|_L\). Furthermore, when a definite norm on a finite-dimensional vector space \(W\) over a dense subfield \(E \subset L\) is extended continuously to \(W_L := W \otimes_E L\), the continuous extension can acquire a nontrivial nullspace \(M_{\mathrm{null}} := \{v \in W_L : \|v\| = 0\}\) (even when \(\|\cdot\|\) is strictly positive on \(W \setminus \{0\}\)). Theorem 3.1 handles this phenomenon cleanly by passing to the quotient \(\overline{W}_L := W_L / M_{\mathrm{null}}\) and constructing a non-archimedean local-field analogue of an Auerbach basis (where exact unit normalization holds up to the value-group generator \(\rho_L\)).

\begin{stmt}{Theorem 3.1}[{Non-Archimedean Kernel Quotient and Auerbach-Type Basis Theorem}]
\textit{Let \(E \subset L\) be a dense subfield of the locally compact non-archimedean field \((L, |\cdot|_L)\), and let \(W\) be a \(k\)-dimensional \(E\)-vector space (\(k \ge 0\)) equipped with a function \(\|\cdot\| : W \to \mathbb{R}_{\ge 0}\) satisfying}
\[\|w_1 + w_2\| \le \|w_1\| + \|w_2\| \qquad \text{and} \qquad \|\lambda w\| = |\lambda|_L \|w\| \qquad \text{for all } w, w_1, w_2 \in W, \; \lambda \in E.\]
\textit{Then:}

\begin{enumerate}
\item
  \textit{The function \(\|\cdot\|\) extends uniquely by continuity to a seminorm \(\|\cdot\| : W_L \to \mathbb{R}_{\ge 0}\) on the \(L\)-vector space \(W_L := W \otimes_E L\) satisfying \(\|v_1 + v_2\| \le \|v_1\| + \|v_2\|\) and \(\|\lambda v\| = |\lambda|_L \|v\|\) for all \(v, v_1, v_2 \in W_L\) and \(\lambda \in L\).}
\item
  \textit{The nullspace \(M_{\mathrm{null}} := \{v \in W_L : \|v\| = 0\}\) is an \(L\)-vector subspace of \(W_L\), and \(\|\cdot\|\) descends to a strictly definite norm \(\|\cdot\|\) on the quotient \(L\)-vector space \(\overline{W}_L := W_L / M_{\mathrm{null}}\) of dimension \(k' := \dim_L(\overline{W}_L) \le k\).}
\item
  \textit{If \(k' \ge 1\), then \(\overline{W}_L\) admits a basis \((e_1, \dots, e_{k'})\) over \(L\) (an \textbf{Auerbach-type basis}) satisfying \(\|e_j\| \le 1\) for every \(j = 1, \dots, k'\) and}
  \[\rho_L^{-1} \max_{1 \le j \le k'} |\lambda_j|_L \le \left\|\sum_{j=1}^{k'} \lambda_j e_j\right\| \le k' \max_{1 \le j \le k'} |\lambda_j|_L \qquad \text{for all } (\lambda_1, \dots, \lambda_{k'}) \in L^{k'}.\]
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) If \(k = 0\), then \(W = W_L = \{0\}\) and homogeneity forces \(\|\cdot\| \equiv 0\), so all conclusions of (1)--(3) hold vacuously (\(k' = 0\)). Assume \(k \ge 1\), choose any \(E\)-basis \(u_1, \dots, u_k\) of \(W\), which is also an \(L\)-basis of \(W_L\), and endow \(W_L\) with the max norm \(|\sum_{j=1}^k c_j u_j|_{\max} := \max_{1 \le j \le k} |c_j|_L\). Set \(C_u := \sum_{j=1}^k \|u_j\| \ge 0\). For all \(w, w' \in W\), the subadditivity and \(E\)-homogeneity of \(\|\cdot\|\) yield
\[\bigl|\|w\| - \|w'\|\bigr| \le \|w - w'\| \le \sum_{j=1}^k |c_j - c_j'|_L \|u_j\| \le C_u \, |w - w'|_{\max}.\]
Thus \(\|\cdot\|\) is uniformly continuous on the dense subset \(W \subset W_L\) and extends uniquely to a continuous function \(\|\cdot\| : W_L \to \mathbb{R}_{\ge 0}\). By continuity and density of \(E \subset L\) and \(W \subset W_L\), subadditivity and \(L\)-homogeneity pass directly to \(W_L\).

(2) For any \(v_1, v_2 \in M_{\mathrm{null}}\) and \(\lambda_1, \lambda_2 \in L\), we have \(0 \le \|\lambda_1 v_1 + \lambda_2 v_2\| \le |\lambda_1|_L \|v_1\| + |\lambda_2|_L \|v_2\| = 0\), so \(M_{\mathrm{null}}\) is an \(L\)-vector subspace of \(W_L\). If \(v - v' \in M_{\mathrm{null}}\), then \(|\|v\| - \|v'\|| \le \|v - v'\| = 0\), so \(\|v + M_{\mathrm{null}}\| := \|v\|\) is well-defined on \(\overline{W}_L = W_L / M_{\mathrm{null}}\), satisfies subadditivity and \(L\)-homogeneity, and vanishes if and only if \(v \in M_{\mathrm{null}}\) (i.e., \(v + M_{\mathrm{null}} = 0\)). Clearly \(k' = \dim_L(\overline{W}_L) = k - \dim_L(M_{\mathrm{null}}) \le k\).

(3) Assume \(k' \ge 1\). Fix an \(L\)-basis \(w_1, \dots, w_{k'}\) of \(\overline{W}_L\) and let \(|v|_{\max} := \max_{1 \le j \le k'} |c_j|_L\) for \(v = \sum_{j=1}^{k'} c_j w_j\). As in (1), \(\|v\| \le (\sum_{j=1}^{k'} \|w_j\|) |v|_{\max}\), so \(\|\cdot\|\) is continuous on \((\overline{W}_L, |\cdot|_{\max})\). Because \(L\) is locally compact, \(\mathcal{O}_L\) is compact and the unit sphere
\[\Sigma := \bigl\{v \in \overline{W}_L : |v|_{\max} = 1\bigr\} = \mathcal{O}_L^{k'} \setminus (\varpi_L \mathcal{O}_L)^{k'}\]
is a closed subset of the compact space \(\mathcal{O}_L^{k'}\), hence compact. Since \(\|\cdot\|\) is continuous and strictly positive on \(\Sigma\), its infimum \(m_0 := \inf_{v \in \Sigma} \|v\|\) is strictly positive (\(m_0 > 0\)). For every nonzero \(v \in \overline{W}_L \setminus \{0\}\), because \(|v|_{\max} \in |L^\times|_L = \rho_L^{\mathbb{Z}}\), there exists \(n \in \mathbb{Z}\) such that \(|\varpi_L^n v|_{\max} = 1\), i.e., \(\varpi_L^n v \in \Sigma\); hence \(\|\varpi_L^n v\| \ge m_0\), which implies
\[\|v\| \ge m_0 \, |v|_{\max} \qquad \text{for all } v \in \overline{W}_L.\]
Consequently, the closed unit ball
\[U_{\le 1} := \bigl\{v \in \overline{W}_L : \|v\| \le 1\bigr\}\]
is closed in \(\overline{W}_L\) and contained in the compact ball \(\{v \in \overline{W}_L : |v|_{\max} \le m_0^{-1}\}\), so \(U_{\le 1}\) is compact.

Identify \(\overline{W}_L \cong L^{k'}\) via the basis \((w_1, \dots, w_{k'})\), and consider the continuous function \(\mathcal{D}_{\det} : U_{\le 1}^{k'} \to \mathbb{R}_{\ge 0}\) defined by \(\mathcal{D}_{\det}(v_1, \dots, v_{k'}) := |\det(v_1, \dots, v_{k'})|_L\). Since \(U_{\le 1}\) contains \(\varpi_L^\ell w_j\) for sufficiently large \(\ell \in \mathbb{Z}_{\ge 1}\), \(\mathcal{D}_{\det}\) is not identically zero on \(U_{\le 1}^{k'}\). By compactness of \(U_{\le 1}^{k'}\), \(\mathcal{D}_{\det}\) attains its strictly positive maximum \(M_{\det} := \max_{U_{\le 1}^{k'}} \mathcal{D}_{\det} > 0\) at some \(k'\)-tuple \((e_1, \dots, e_{k'}) \in U_{\le 1}^{k'}\). Because \(\det(e_1, \dots, e_{k'}) \neq 0\), \((e_1, \dots, e_{k'})\) is an \(L\)-basis of \(\overline{W}_L\) with \(\|e_j\| \le 1\) for all \(j = 1, \dots, k'\).

The upper bound is immediate from subadditivity and \(L\)-homogeneity: for any \(v = \sum_{j=1}^{k'} \lambda_j e_j\),
\[\|v\| \le \sum_{j=1}^{k'} |\lambda_j|_L \|e_j\| \le k' \max_{1 \le j \le k'} |\lambda_j|_L.\]
For the lower bound, let \(v = \sum_{j=1}^{k'} \lambda_j e_j \in \overline{W}_L \setminus \{0\}\) (the case \(v = 0\) being trivial). Since \(\|v\| > 0\) and \(|L^\times|_L = \rho_L^{\mathbb{Z}}\), there is a unique integer \(n \in \mathbb{Z}\) such that
\[\rho_L^{-1} < \|\varpi_L^n v\| = \rho_L^{-n} \|v\| \le 1.\]
In particular, \(\varpi_L^n v \in U_{\le 1}\). By Cramer's rule and the maximality of \(M_{\det} = |\det(e_1, \dots, e_{k'})|_L\) on \(U_{\le 1}^{k'}\), for every \(j \in \{1, \dots, k'\}\) we have
\[|\varpi_L^n \lambda_j|_L = \frac{\bigl|\det(e_1, \dots, e_{j-1}, \varpi_L^n v, e_{j+1}, \dots, e_{k'})\bigr|_L}{\bigl|\det(e_1, \dots, e_{k'})\bigr|_L} \le \frac{M_{\det}}{M_{\det}} = 1.\]
Multiplying by \(\rho_L^n = |\varpi_L^{-n}|_L\) and using \(\rho_L^{-n} \|v\| > \rho_L^{-1}\) yields
\[|\lambda_j|_L \le \rho_L^n < \rho_L \|v\| \qquad \text{for every } j = 1, \dots, k',\]
which rearranges to \(\rho_L^{-1} \max_{1 \le j \le k'} |\lambda_j|_L \le \|v\|\).
\end{proof}

\subsection{\texorpdfstring{Simultaneous Dirichlet Approximation in \(E_{\infty_E}\)-Spaces with Exact Parameter Cancellation}{Simultaneous Dirichlet Approximation with Exact Parameter Cancellation}}

We now combine Theorem 3.1 with the pigeonhole principle over a free \(\mathbb{F}_q[a_0]\)-lattice in \(R = \operatorname{End}_{\overline{K}}(\phi)\) to produce small linear combinations of \(g\) points in a subspace of dimension \(k \le g - 1\).

Let \(E / F\) be a finite field extension of degree \(e = [E : F]\) having a unique place \(\infty_E\) above \(\infty\), with completion \(L := E_{\infty_E}\), normalized absolute value \(|\alpha|_L := |N_{E/F}(\alpha)|_\infty^{1/e}\), ramification index \(e_L\), residue degree \(f_L\) (\(e_L f_L = e\)), and \(\rho_L = q^{d_\infty / e_L}\) as in Remark 2.3. Let \(R \subset E\) be any \(A\)-order (a subring containing \(A\) that is finitely generated as an \(A\)-module of rank \(e\)). Fix a nonconstant element \(a_0 \in A \setminus \mathbb{F}_q\) of degree \(\delta_0 := \deg(a_0) = d_\infty (-\operatorname{ord}_\infty(a_0)) \ge 1\), so \(|a_0|_L = |a_0|_\infty = q^{\delta_0}\).

Because \([F : \mathbb{F}_q(a_0)] = \delta_0\), we have \([E : \mathbb{F}_q(a_0)] = e \delta_0\). Choose an \(\mathbb{F}_q(a_0)\)-basis \(\gamma_1, \dots, \gamma_{e \delta_0}\) of \(E\) lying inside \(R\) (obtainable by multiplying any \(\mathbb{F}_q(a_0)\)-basis of \(E\) by a single nonzero common denominator in \(A \setminus \{0\} \subset R\)), and put
\[B_{\mathrm{ord}} := \max_{1 \le \nu \le e \delta_0} |\gamma_\nu|_L > 0.\]
For each integer \(D \ge 1\), define the finite \(\mathbb{F}_q\)-vector subspace of \(R\):
\[\mathcal{B}_D := \left\{\sum_{\nu=1}^{e \delta_0} P_\nu(a_0) \, \gamma_\nu : P_\nu \in \mathbb{F}_q[a_0], \; \deg_{a_0}(P_\nu) < D\right\} \subset R.\]
Since \(\gamma_1, \dots, \gamma_{e \delta_0}\) are linearly independent over \(\mathbb{F}_q(a_0)\), we have \(\#\mathcal{B}_D = q^{e \delta_0 D}\), and by the ultrametric inequality on \((L, |\cdot|_L)\), every \(\alpha \in \mathcal{B}_D\) satisfies
\[|\alpha|_L \le \max_{1 \le \nu \le e \delta_0} |P_\nu(a_0)|_L |\gamma_\nu|_L \le q^{\delta_0 (D - 1)} B_{\mathrm{ord}} < B_{\mathrm{ord}} \, q^{\delta_0 D}.\]

\begin{stmt}{Theorem 3.2}[{Simultaneous Dirichlet Approximation for Canonical-Height Norms}]
\textit{Let \(W\) be an \(E\)-vector space of dimension \(k \le g - 1\) (\(g \ge 2\)) equipped with a function \(\|\cdot\| : W \to \mathbb{R}_{\ge 0}\) satisfying the hypotheses of Theorem 3.1, and let \(x_1, \dots, x_g \in W\) be arbitrary vectors with \(M := \max_{1 \le i \le g} \|x_i\|\). Then for every integer \(D \ge 1\), there exists a nonzero tuple \(\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_g) \in \mathcal{B}_D^g \setminus \{0\}\) such that}
\[\left\|\sum_{i=1}^g \alpha_i x_i\right\| \le (g - 1) \rho_L^3 B_{\mathrm{ord}} \, q^{-\frac{\delta_0}{g - 1} D} \, M.\]
\end{stmt}

\begin{proof}[Proof]
If \(k = 0\) or \(M = 0\), then \(\|x_i\| = 0\) for all \(i = 1, \dots, g\), so any \(\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}\) gives \(\|\sum_{i=1}^g \alpha_i x_i\| = 0\) and the inequality holds trivially. Assume \(k \ge 1\) and \(M > 0\).

By Theorem 3.1, extend \(\|\cdot\|\) continuously to \(W_L := W \otimes_E L\) and pass to the quotient \(\overline{W}_L := W_L / M_{\mathrm{null}}\) of dimension \(k' \le k \le g - 1\). If \(k' = 0\), then every image \(\bar{x}_i = 0\) in \(\overline{W}_L\), so \(\|x_i\| = 0\) for all \(i\), contradicting \(M > 0\). Hence \(1 \le k' \le g - 1\).

Let \((e_1, \dots, e_{k'})\) be an Auerbach-type basis of \(\overline{W}_L\) given by Theorem 3.1(3), and expand the image \(\bar{x}_i \in \overline{W}_L\) of each \(x_i\) (\(i = 1, \dots, g\)) in this basis:
\[\bar{x}_i = \sum_{j=1}^{k'} \lambda_{i, j} e_j \qquad (\lambda_{i, j} \in L).\]
By Theorem 3.1(3), \(|\lambda_{i, j}|_L \le \rho_L \|\bar{x}_i\| = \rho_L \|x_i\| \le \rho_L M\) for all \(1 \le i \le g\) and \(1 \le j \le k'\).

For every tuple \(\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_g) \in \mathcal{B}_D^g\), define the vector
\[\mathbf{u}(\boldsymbol{\alpha}) := \left(\sum_{i=1}^g \alpha_i \lambda_{i, 1},\; \dots,\; \sum_{i=1}^g \alpha_i \lambda_{i, k'}\right) \in L^{k'}.\]
Because \(|\cdot|_L\) is ultrametric, each coordinate \(u_j(\boldsymbol{\alpha}) = \sum_{i=1}^g \alpha_i \lambda_{i, j}\) satisfies
\[|u_j(\boldsymbol{\alpha})|_L \le \max_{1 \le i \le g} |\alpha_i|_L |\lambda_{i, j}|_L \le B_{\mathrm{ord}} \, q^{\delta_0 D} \, \rho_L M.\]
Choose the unique integer \(m_0 \in \mathbb{Z}\) such that
\[\rho_L^{m_0 - 1} < B_{\mathrm{ord}} \, q^{\delta_0 D} \, \rho_L M \le \rho_L^{m_0}.\]
Then \(\mathbf{u}(\boldsymbol{\alpha}) \in (\varpi_L^{-m_0} \mathcal{O}_L)^{k'}\) for every \(\boldsymbol{\alpha} \in \mathcal{B}_D^g\).

Now set
\[N_{\mathrm{box}} := \left\lceil \frac{g e \delta_0 D}{d_\infty f_L k'} \right\rceil - 1 \in \mathbb{Z}_{\ge 0},\]
which is the largest integer satisfying \(d_\infty f_L N_{\mathrm{box}} k' < g e \delta_0 D\) and always satisfies \(N_{\mathrm{box}} \ge 0\) and \(N_{\mathrm{box}} \ge \frac{g e \delta_0 D}{d_\infty f_L k'} - 1\). Partition the compact abelian group \((\varpi_L^{-m_0} \mathcal{O}_L)^{k'}\) into cosets of the open subgroup \((\varpi_L^{N_{\mathrm{box}} - m_0} \mathcal{O}_L)^{k'}\). The number of cosets is
\[\bigl[\varpi_L^{-m_0} \mathcal{O}_L : \varpi_L^{N_{\mathrm{box}} - m_0} \mathcal{O}_L\bigr]^{k'} = \bigl(\#\kappa_L\bigr)^{N_{\mathrm{box}} k'} = q^{d_\infty f_L N_{\mathrm{box}} k'} < q^{g e \delta_0 D} = \#(\mathcal{B}_D^g).\]
By the pigeonhole principle, there exist two distinct tuples \(\boldsymbol{\alpha}', \boldsymbol{\alpha}'' \in \mathcal{B}_D^g\) whose images \(\mathbf{u}(\boldsymbol{\alpha}')\) and \(\mathbf{u}(\boldsymbol{\alpha}'')\) lie in the same coset of \((\varpi_L^{N_{\mathrm{box}} - m_0} \mathcal{O}_L)^{k'}\). Put \(\boldsymbol{\alpha} := \boldsymbol{\alpha}' - \boldsymbol{\alpha}''\). Because \(\mathcal{B}_D\) is an \(\mathbb{F}_q\)-vector space, \(\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}\), and by linearity \(\mathbf{u}(\boldsymbol{\alpha}) = \mathbf{u}(\boldsymbol{\alpha}') - \mathbf{u}(\boldsymbol{\alpha}'') \in (\varpi_L^{N_{\mathrm{box}} - m_0} \mathcal{O}_L)^{k'}\). Thus for every \(j \in \{1, \dots, k'\}\),
\[|u_j(\boldsymbol{\alpha})|_L \le |\varpi_L^{N_{\mathrm{box}} - m_0}|_L = \rho_L^{-N_{\mathrm{box}}} \rho_L^{m_0} < \rho_L^{-N_{\mathrm{box}} + 1} \cdot B_{\mathrm{ord}} \, q^{\delta_0 D} \, \rho_L M = \rho_L^2 B_{\mathrm{ord}} \, q^{\delta_0 D - \frac{d_\infty}{e_L} N_{\mathrm{box}}} M,\]
where we substituted \(\rho_L = q^{d_\infty / e_L}\). Substituting \(N_{\mathrm{box}} \ge \frac{g e \delta_0 D}{d_\infty f_L k'} - 1\) and using the \textbf{exact cancellation} \(e = e_L f_L\), we obtain
\[\delta_0 D - \frac{d_\infty}{e_L} N_{\mathrm{box}} \le \delta_0 D - \frac{d_\infty}{e_L} \cdot \frac{g e \delta_0 D}{d_\infty f_L k'} + \frac{d_\infty}{e_L} = \left(1 - \frac{g}{k'}\right) \delta_0 D + \frac{d_\infty}{e_L} = -\frac{g - k'}{k'} \delta_0 D + \frac{d_\infty}{e_L}.\]
Since \(1 \le k' \le g - 1\), we have \(\frac{g - k'}{k'} \ge \frac{1}{g - 1}\), while \(q^{d_\infty / e_L} = \rho_L\). Hence
\[|u_j(\boldsymbol{\alpha})|_L \le \rho_L^3 B_{\mathrm{ord}} \, q^{-\frac{\delta_0}{g - 1} D} M \qquad \text{for every } j = 1, \dots, k'.\]
Finally, because \(\sum_{i=1}^g \alpha_i \bar{x}_i = \sum_{j=1}^{k'} u_j(\boldsymbol{\alpha}) e_j\) in \(\overline{W}_L\), the upper bound in Theorem 3.1(3) gives
\[\left\|\sum_{i=1}^g \alpha_i x_i\right\| = \left\|\sum_{i=1}^g \alpha_i \bar{x}_i\right\| \le k' \max_{1 \le j \le k'} |u_j(\boldsymbol{\alpha})|_L \le (g - 1) \rho_L^3 B_{\mathrm{ord}} \, q^{-\frac{\delta_0}{g - 1} D} M. \qedhere\]
\end{proof}

\section{Proof of the Bounded Height Theorems for Products of Drinfeld Modules}

We now assemble the tools of Sections 2 and 3 to prove Theorems 1.1 and 1.2, Corollary 1.3, and Theorem 1.4.

\subsection{\texorpdfstring{Reduction to a Single Isogeny Class and Equal Factors \(\phi^g\)}{Reduction to a Single Isogeny Class and Equal Factors}}

We first establish Theorems 1.1 and 1.2 when \(\Phi = \phi^g\) consists of \(g\) identical copies of a single Drinfeld \(A\)-module \(\phi\) of rank \(r \ge 1\) over \(\overline{K}\), and then deduce the general product case.

\begin{stmt}{Proposition 4.1}[{Single-Factor Power \(\Phi = \phi^g\)}]
\textit{Let \(\phi\) be a Drinfeld \(A\)-module of rank \(r \ge 1\) over \(\overline{K}\), and let \(C \subset \mathbb{G}_{a, \overline{K}}^g\) be an irreducible closed algebraic curve not contained in any proper translate of a reduced connected \(\phi^g\)-algebraic subgroup. Then there exist effectively computable constants \(\varepsilon_0 = \varepsilon_0(C, \phi, K) > 0\) and \(B_0 = B_0(C, \phi, K) < \infty\) (effective under the \(K_{\mathrm{def}} / K\) presentation convention of Theorem 1.1) such that every point \(P \in C(\overline{K})\) admitting a decomposition}
\[P = P_H + Q \qquad \text{with } P_H \in \mathcal{H}_{\phi^g}^{(1)} \text{ and } \hat{h}_{\phi^g}(Q) \le \varepsilon_0 \max\bigl(1, \hat{h}_{\phi^g}(P)\bigr)\]
\textit{satisfies \(\hat{h}_{\phi^g}(P) \le B_0\).}
\end{stmt}

\begin{proof}[Proof]
First note the degenerate case \(g = 1\): then \(C = \mathbb{G}_{a, \overline{K}}\), and every proper \(\phi\)-algebraic subgroup \(H \subsetneq \mathbb{G}_a\) has \(H(\overline{K}) \subset \phi[\mathrm{tors}]\) (since \(H_{\mathrm{red}}^\circ = \{0\}\)). Thus \(P_H \in \phi[\mathrm{tors}]\) has \(\hat{h}_\phi(P_H) = 0\), so by Lemma 2.1(3), \(\hat{h}_\phi(P) = \hat{h}_\phi(P_H + Q) = \hat{h}_\phi(Q) \le \varepsilon_0 \max(1, \hat{h}_\phi(P))\). Taking \(\varepsilon_0 := 1/2\) yields \(\hat{h}_\phi(P) \le 1/2\), proving the case \(g = 1\) with \(B_0 = 1/2\).

Assume henceforth that \(g \ge 2\). Let \(R := \operatorname{End}_{\overline{K}}(\phi)\) and \(E := \operatorname{Frac}(R)\), with degree \(e = [E : F] \mid r\), unique infinite place \(\infty_E\), completion \(L = E_{\infty_E}\), and constants \(\rho_L, \delta_0, B_{\mathrm{ord}}\) as in Section 3.2. Let \(\overline{C} \subset (\mathbb{P}^1_{\overline{K}})^g\) be the Zariski closure of \(C\), let \(\nu : \widetilde{C} \to \overline{C}\) be the normalization of \(\overline{C}\), and define the ample divisor
\[\mathcal{D}_0 := \sum_{i=1}^g \nu^* \operatorname{pr}_i^*(\infty)\]
on the smooth projective curve \(\widetilde{C}\), of degree \(\Delta := \deg(\mathcal{D}_0) = \sum_{i=1}^g \deg(x_i|_{\widetilde{C}}) \ge 1\). For any point \(\tilde{P} \in \widetilde{C}(\overline{K})\) mapping to \(P = (x_1, \dots, x_g) \in C(\overline{K})\), we fix the Weil height function \(h_{\mathcal{D}_0}(\tilde{P}) := \sum_{i=1}^g h(x_i)\) (which equals \(h(P)\) on \(C(\overline{K})\), hence satisfies \(h_{\mathcal{D}_0}(\tilde{P}) \ge 0\) everywhere on \(\nu^{-1}(C)\) and differs from the product canonical height by \(|h_{\mathcal{D}_0}(\tilde{P}) - \hat{h}_{\phi^g}(P)| \le g C_\phi\) via Lemma 2.1(1)).

Choose an explicit positive integer \(D \ge 1\) large enough that
\[\bigl((g - 1) \rho_L^3 B_{\mathrm{ord}}\bigr)^r \, q^{-\frac{r \delta_0}{g - 1} D} \le \frac{1}{8 \Delta}.\]
Because \(\frac{r \delta_0}{g - 1} > 0\), such an integer \(D\) is explicitly computable from \((g, r, \delta_0, \rho_L, B_{\mathrm{ord}}, \Delta)\). Once \(D\) is fixed, choose the explicit constant
\[\varepsilon_0 := \min\left(\frac{1}{2},\; \frac{1}{8 \Delta g \, \bigl(B_{\mathrm{ord}} q^{\delta_0 D}\bigr)^r}\right) > 0.\]

Now let \(\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_g) \in \mathcal{B}_D^g \setminus \{0\}\) be any nonzero tuple in the finite set \(\mathcal{B}_D^g \setminus \{0\}\), and define the morphism of \(\phi\)-modules
\[f_{\boldsymbol{\alpha}} : \mathbb{G}_{a, \overline{K}}^g \longrightarrow \mathbb{G}_{a, \overline{K}}, \qquad f_{\boldsymbol{\alpha}}(x_1, \dots, x_g) := \sum_{i=1}^g \alpha_i(x_i).\]
We claim that the restriction \(f_{\boldsymbol{\alpha}}|_C : C \to \mathbb{G}_a\) is \textbf{nonconstant}. Indeed, since \(\boldsymbol{\alpha} \neq 0\), some \(\alpha_{i_0} \in R \setminus \{0\}\) is a finite surjective endomorphism of \(\mathbb{G}_a\), so \(f_{\boldsymbol{\alpha}}\) is a surjective homomorphism of \(\phi\)-modules whose kernel \(K_{\boldsymbol{\alpha}} := \ker(f_{\boldsymbol{\alpha}})\) is a proper \(\phi^g\)-algebraic subgroup of dimension \(g - 1\). If \(f_{\boldsymbol{\alpha}}|_C\) were constant with value \(c_0 \in \overline{K}\), then \(C \subset f_{\boldsymbol{\alpha}}^{-1}(c_0)\), which is a finite union of translates of the connected \(\phi^g\)-algebraic subgroup \((K_{\boldsymbol{\alpha}})_{\mathrm{red}}^\circ \subsetneq \mathbb{G}_a^g\); by irreducibility of \(C\), \(C\) would lie in one such proper translate, contradicting our hypothesis on \(C\).

Therefore \(f_{\boldsymbol{\alpha}}\) extends to a nonconstant morphism \(\tilde{f}_{\boldsymbol{\alpha}} : \widetilde{C} \to \mathbb{P}^1_{\overline{K}}\) of degree \(\deg(\tilde{f}_{\boldsymbol{\alpha}}) \ge 1\). Applying the effective version of Proposition 2.5 to each \(\tilde{f}_{\boldsymbol{\alpha}}\) (\(\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}\)) and the explicit coordinate-sum height \(h_{\mathcal{D}_0}(\tilde{P}) = \sum_{i=1}^g h(x_i)\) (presented via the Segre embedding of \((\mathbb{P}^1)^g\) restricted to \(\widetilde{C}\)), and taking the maximum over the finite set \(\mathcal{B}_D^g \setminus \{0\}\), we obtain an effectively computable constant
\[C_{\max}(D) := \max_{\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}} C(\tilde{f}_{\boldsymbol{\alpha}}, \mathcal{D}_0, h_{\mathcal{D}_0}) < \infty\]
such that for \textbf{every} \(\boldsymbol{\alpha} \in \mathcal{B}_D^g \setminus \{0\}\) and \textbf{every} \(\tilde{P} \in \nu^{-1}(C)(\overline{K})\) lying over \(P \in C(\overline{K})\),
\[\hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(P)\bigr) \ge h\bigl(f_{\boldsymbol{\alpha}}(P)\bigr) - C_\phi \ge \frac{1}{2 \Delta} \, h_{\mathcal{D}_0}(\tilde{P}) - C_{\max}(D) - C_\phi. \tag{4.1}\]

Now let \(P \in C(\overline{K})\) admit a decomposition \(P = P_H + Q\) with \(P_H = (y_1, \dots, y_g) \in H(\overline{K})\) for some proper \(\phi^g\)-algebraic subgroup \(H \subsetneq \mathbb{G}_a^g\), and with \(\hat{h}_{\phi^g}(Q) \le \varepsilon_0 \max(1, \hat{h}_{\phi^g}(P))\). Write \(Q = (z_1, \dots, z_g)\). Consider the \(R\)-submodule
\[M := \sum_{i=1}^g R \cdot y_i \subset \mathbb{G}_a(\overline{K}), \qquad M_0 := \{y \in M : \hat{h}_\phi(y) = 0\}.\]
By Lemma 2.1(2) and Proposition 2.2(3), \(M_0\) is an \(R\)-submodule of \(M\) (over the global function field \(K\), \(M_0 = M \cap \phi[\mathrm{tors}]\), though we only use that \(M_0\) is an \(R\)-submodule with \(\hat{h}_\phi(\alpha(y)) = 0 \iff \hat{h}_\phi(y) = 0\) for \(\alpha \in R \setminus \{0\}\), so that \(M / M_0\) is \(R\)-torsion-free; this phrasing directly serves Theorem 1.4 as well). Put \(W := (M / M_0) \otimes_R E\). By Proposition 2.4(3), \(\dim_E(M \otimes_R E) \le g - 1\), hence
\[k := \dim_E(W) \le \dim_E(M \otimes_R E) \le g - 1.\]
By Proposition 2.2(4), the canonical-height norm \(\|\cdot\|_\phi = \hat{h}_\phi(\cdot)^{1/r}\) descends to \(M / M_0\) (since \(|\|u + m_0\|_\phi - \|u\|_\phi| \le \|m_0\|_\phi = 0\)) and extends uniquely to \(W\) by \(\|\frac{1}{\alpha} \bar{y}\|_\phi := |\alpha|_L^{-1} \|\bar{y}\|_\phi\) for \(\alpha \in R \setminus \{0\}\), satisfying the hypotheses of Theorem 3.1.

Applying Theorem 3.2 to the images \(\bar{y}_1, \dots, \bar{y}_g \in W\) (with \(M_H := \max_{1 \le i \le g} \|\bar{y}_i\|_\phi = \max_{1 \le i \le g} \hat{h}_\phi(y_i)^{1/r}\)), we obtain a nonzero tuple \(\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_g) \in \mathcal{B}_D^g \setminus \{0\}\) such that
\[\hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(P_H)\bigr) = \left\|\sum_{i=1}^g \alpha_i \bar{y}_i\right\|_\phi^r \le \bigl((g - 1) \rho_L^3 B_{\mathrm{ord}}\bigr)^r \, q^{-\frac{r \delta_0}{g - 1} D} \, \max_{1 \le i \le g} \hat{h}_\phi(y_i) \le \frac{1}{8 \Delta} \, \hat{h}_{\phi^g}(P_H). \tag{4.2}\]
Note that since \(P_H = P - Q\), Lemma 2.1(2) gives
\[\hat{h}_{\phi^g}(P_H) \le \hat{h}_{\phi^g}(P) + \hat{h}_{\phi^g}(Q) \le \hat{h}_{\phi^g}(P) + \varepsilon_0 \max\bigl(1, \hat{h}_{\phi^g}(P)\bigr). \tag{4.3}\]
On the other hand, for the perturbation \(Q = (z_1, \dots, z_g)\), Lemma 2.1(2), Proposition 2.2(3), and \(|\alpha_i|_L < B_{\mathrm{ord}} q^{\delta_0 D}\) give
\[\hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(Q)\bigr) \le \sum_{i=1}^g \hat{h}_\phi(\alpha_i(z_i)) = \sum_{i=1}^g |\alpha_i|_L^r \, \hat{h}_\phi(z_i) \le \bigl(B_{\mathrm{ord}} q^{\delta_0 D}\bigr)^r \, \hat{h}_{\phi^g}(Q).\]
By our choice of \(\varepsilon_0\), this yields
\[\hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(Q)\bigr) \le \frac{1}{8 \Delta g} \max\bigl(1, \hat{h}_{\phi^g}(P)\bigr) \le \frac{1}{8 \Delta} \max\bigl(1, \hat{h}_{\phi^g}(P)\bigr). \tag{4.4}\]
If \(\hat{h}_{\phi^g}(P) \le 1\), there is nothing to prove (taking \(B_0 \ge 1\)). Assume \(\hat{h}_{\phi^g}(P) > 1\). Combining (4.2), (4.3), (4.4), and \(\varepsilon_0 \le 1/2\) via \(f_{\boldsymbol{\alpha}}(P) = f_{\boldsymbol{\alpha}}(P_H) + f_{\boldsymbol{\alpha}}(Q)\) and Lemma 2.1(2) yields
\[\hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(P)\bigr) \le \hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(P_H)\bigr) + \hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(Q)\bigr) \le \frac{1 + \varepsilon_0}{8 \Delta} \hat{h}_{\phi^g}(P) + \frac{1}{8 \Delta} \hat{h}_{\phi^g}(P) \le \frac{5}{16 \Delta} \hat{h}_{\phi^g}(P). \tag{4.5}\]
Finally, pick a lift \(\tilde{P} \in \nu^{-1}(P) \subset \widetilde{C}(\overline{K})\). Using \(h_{\mathcal{D}_0}(\tilde{P}) = h(P) \ge \hat{h}_{\phi^g}(P) - g C_\phi\) in (4.1) and comparing with (4.5), we obtain
\[\frac{1}{2 \Delta} \hat{h}_{\phi^g}(P) - \frac{g C_\phi}{2 \Delta} - C_{\max}(D) - C_\phi \le \hat{h}_\phi\bigl(f_{\boldsymbol{\alpha}}(P)\bigr) \le \frac{5}{16 \Delta} \hat{h}_{\phi^g}(P).\]
Subtracting \(\frac{5}{16 \Delta} \hat{h}_{\phi^g}(P)\) from both sides gives \(\frac{3}{16 \Delta} \hat{h}_{\phi^g}(P) \le C_{\max}(D) + \bigl(1 + \frac{g}{2 \Delta}\bigr) C_\phi\), whence
\[\hat{h}_{\phi^g}(P) \le \max\left(1,\; \frac{16 \Delta}{3} \left(C_{\max}(D) + \left(1 + \frac{g}{2 \Delta}\right) C_\phi\right)\right) =: B_0. \qedhere\]
\end{proof}

\subsection{\texorpdfstring{Proof of Theorems 1.1 and 1.2 for Arbitrary Products \(\Phi = (\phi_1, \dots, \phi_g)\)}{Proof of Theorems 1.1 and 1.2 for Arbitrary Products}}

\begin{proof}[Proof of Theorems 1.1 and 1.2]
Let \(I_1 \sqcup \dots \sqcup I_s = \{1, \dots, g\}\) be the partition of \(\{1, \dots, g\}\) into isogeny classes of the Drinfeld \(A\)-modules \(\phi_1, \dots, \phi_g\) over \(\overline{K}\) (which coincides with the isogeny partition over \(K_{\mathrm{def}}^{\mathrm{sep}}\) by Proposition 2.2(1), and is effectively computable over \(K_{\mathrm{def}}\) together with explicit nonzero isogenies via \cite[Theorems 8.4--8.6]{KuhnPink2022}). For each \(\nu \in \{1, \dots, s\}\), fix a representative Drinfeld module \(\psi_\nu\) in the class \(I_\nu\) and nonzero isogenies \(\varphi_i : \phi_i \to \psi_\nu\) for all \(i \in I_\nu\), and define the finite surjective isogeny
\[\varphi_\nu : \mathbb{G}_{a, \overline{K}}^{I_\nu} \longrightarrow \mathbb{G}_{a, \overline{K}}^{I_\nu}, \qquad (x_i)_{i \in I_\nu} \longmapsto \bigl(\varphi_i(x_i)\bigr)_{i \in I_\nu}.\]
Let \(d_{\nu, \min} := \min_{i \in I_\nu} \deg_x(\varphi_i) \ge 1\) and \(d_{\nu, \max} := \max_{i \in I_\nu} \deg_x(\varphi_i) \ge 1\). By Lemma 2.1(4), for every \(x \in \mathbb{G}_a^{I_\nu}(\overline{K})\),
\[d_{\nu, \min} \, \hat{h}_{\Phi_{I_\nu}}(x) \le \hat{h}_{\psi_\nu^{|I_\nu|}}\bigl(\varphi_\nu(x)\bigr) \le d_{\nu, \max} \, \hat{h}_{\Phi_{I_\nu}}(x). \tag{4.6}\]

Let \(\pi_\nu : \mathbb{G}_a^g \twoheadrightarrow \mathbb{G}_a^{I_\nu}\) be the coordinate projection, and set \(C_\nu := \overline{(\varphi_\nu \circ \pi_\nu)(C)} \subset \mathbb{G}_{a, \overline{K}}^{I_\nu}\). We verify that for every \(\nu \in \{1, \dots, s\}\), \(C_\nu\) is an irreducible closed \textbf{curve} (not a point) and is \textbf{not} contained in any proper translate of a connected \(\psi_\nu^{|I_\nu|}\)-algebraic subgroup of \(\mathbb{G}_a^{I_\nu}\):

\begin{itemize}
\tightlist
\item
  If \(C_\nu\) were a point, or contained in a proper translate \(y_0 + H_\nu' \subset \mathbb{G}_a^{I_\nu}\) of a connected \(\psi_\nu^{|I_\nu|}\)-algebraic subgroup \(H_\nu' \subsetneq \mathbb{G}_a^{I_\nu}\) (including \(H_\nu' = \{0\}\) when \(C_\nu\) is a point), then \(C \subset (\varphi_\nu \circ \pi_\nu)^{-1}(y_0 + H_\nu')\). Because \(\varphi_\nu \circ \pi_\nu\) is a surjective homomorphism of \(\Phi\)-modules, the preimage \((\varphi_\nu \circ \pi_\nu)^{-1}(y_0 + H_\nu')\) is a finite union of translates of the connected \(\Phi\)-algebraic subgroup
  \[H_0 := \bigl(\varphi_\nu^{-1}(H_\nu')\bigr)_{\mathrm{red}}^\circ \times \mathbb{G}_a^{I_\nu^c} \subsetneq \mathbb{G}_a^g,\]
  which is proper since \(\dim(\varphi_\nu^{-1}(H_\nu')) = \dim H_\nu' < |I_\nu|\). By irreducibility of \(C\), \(C\) would lie in a proper translate of \(H_0\), contradicting our hypothesis on \(C\).
\end{itemize}

Thus each curve \(C_\nu \subset \mathbb{G}_a^{I_\nu}\) satisfies the hypotheses of Proposition 4.1 for \(\psi_\nu^{|I_\nu|}\), yielding explicit constants \(\varepsilon_\nu > 0\) and \(B_\nu < \infty\).

Next, let \(\nu_{\mathrm{norm}} : \widetilde{C} \to \overline{C}\) be the normalization of \(\overline{C} \subset (\mathbb{P}^1)^g\) with ample divisor \(\mathcal{D}_0 = \sum_{i=1}^g \nu_{\mathrm{norm}}^* \operatorname{pr}_i^*(\infty)\) of degree \(\Delta = \deg(\mathcal{D}_0)\) and \(h_{\mathcal{D}_0}(\tilde{P}) = h(P)\). For each \(\nu \in \{1, \dots, s\}\), the composite morphism \(\varphi_\nu \circ \pi_\nu : C \to C_\nu \subset \mathbb{G}_a^{I_\nu}\) is nonconstant (as \(C_\nu\) is a curve), so some coordinate \(\varphi_{i_\nu}(x_{i_\nu})\) (\(i_\nu \in I_\nu\)) defines a nonconstant morphism \(\widetilde{C} \to \mathbb{P}^1\). Applying Proposition 2.5 to each \(\varphi_{i_\nu} \circ x_{i_\nu}\) and comparing Weil and Denis heights via Lemma 2.1(1) gives explicit constants \(c_1 > 0\) and \(c_2 \ge 0\) (depending only on \(C\) and \(\Phi\)) such that for \textbf{every} \(\nu \in \{1, \dots, s\}\) and \textbf{every} \(P \in C(\overline{K})\),
\[\hat{h}_{\psi_\nu^{|I_\nu|}}\bigl(\varphi_\nu(\pi_\nu(P))\bigr) \ge c_1 \, \hat{h}_\Phi(P) - c_2. \tag{4.7}\]
Set
\[\varepsilon_0 := \min_{1 \le \nu \le s} \frac{\varepsilon_\nu \, \min(1, c_1)}{2 d_{\nu, \max}} > 0.\]
Now suppose \(P \in C(\overline{K})\) satisfies \(P = P_H + Q\) with \(P_H \in H(\overline{K})\) for some proper \(\Phi\)-algebraic subgroup \(H \subsetneq \mathbb{G}_a^g\) and \(\hat{h}_\Phi(Q) \le \varepsilon_0 \max(1, \hat{h}_\Phi(P))\). Let \(H^\circ := H_{\mathrm{red}}^\circ \subsetneq \mathbb{G}_a^g\). By Proposition 2.4(2), \(H^\circ = \prod_{\nu=1}^s H_\nu\) across the isogeny classes, and since \(H^\circ \subsetneq \mathbb{G}_a^g\), there exists an index \(\nu \in \{1, \dots, s\}\) such that \(H_\nu \subsetneq \mathbb{G}_a^{I_\nu}\). Because the finite group of geometric connected components \(\pi_0(H_{\mathrm{red}})(\overline{K}) = H(\overline{K}) / H^\circ(\overline{K})\) is annihilated by some nonzero \(a \in A \setminus \{0\}\), the reduced image \(\varphi_\nu(\pi_\nu(H_{\mathrm{red}})) \subset \mathbb{G}_a^{I_\nu}\) is a \(\psi_\nu^{|I_\nu|}\)-algebraic subgroup whose identity component is \(\varphi_\nu(H_\nu) \subsetneq \mathbb{G}_a^{I_\nu}\), hence a proper \(\psi_\nu^{|I_\nu|}\)-algebraic subgroup of \(\mathbb{G}_a^{I_\nu}\).

Consider the projected point \(P' := \varphi_\nu(\pi_\nu(P)) \in C_\nu(\overline{K})\), with decomposition \(P' = P_H' + Q'\) where \(P_H' := \varphi_\nu(\pi_\nu(P_H)) \in \mathcal{H}_{\psi_\nu^{|I_\nu|}}^{(1)}\) and \(Q' := \varphi_\nu(\pi_\nu(Q))\). If \(\hat{h}_\Phi(P) \le \max(1, 2 c_2 / c_1)\), then \(\hat{h}_\Phi(P)\) is already bounded. Otherwise \(\hat{h}_\Phi(P) > \max(1, 2 c_2 / c_1)\), so (4.7) yields \(\hat{h}_{\psi_\nu^{|I_\nu|}}(P') \ge \frac{c_1}{2} \hat{h}_\Phi(P)\), and (4.6) gives
\[\begin{aligned} \hat{h}_{\psi_\nu^{|I_\nu|}}(Q') &\le d_{\nu, \max} \, \hat{h}_{\Phi_{I_\nu}}(\pi_\nu(Q)) \le d_{\nu, \max} \, \hat{h}_\Phi(Q) \le d_{\nu, \max} \varepsilon_0 \, \hat{h}_\Phi(P) \\ &\le \varepsilon_\nu \cdot \frac{c_1}{2} \hat{h}_\Phi(P) \le \varepsilon_\nu \max\bigl(1, \hat{h}_{\psi_\nu^{|I_\nu|}}(P')\bigr). \end{aligned}\]
Proposition 4.1 applied to \(P' \in C_\nu(\overline{K})\) now forces \(\hat{h}_{\psi_\nu^{|I_\nu|}}(P') \le B_\nu\), whence (4.7) yields
\[\hat{h}_\Phi(P) \le \max\left(1,\; \frac{2 c_2}{c_1},\; \max_{1 \le \nu \le s} \frac{B_\nu + c_2}{c_1}\right) =: B_0.\]
This proves Theorem 1.2; setting \(Q = 0\) and applying \(|h(P) - \hat{h}_\Phi(P)| \le \sum_{i=1}^g C_{\phi_i}\) (Lemma 2.1(1)) gives Theorem 1.1.
\end{proof}

\subsection{\texorpdfstring{Proof of Corollary 1.3 (\(S\)-Stable Subgroups of Unequal-Rank Polarizations)}{Proof of Corollary 1.3 (S-Stable Subgroups of Unequal-Rank Polarizations)}}

\begin{proof}[Proof of Corollary 1.3]
Fix a nonconstant element \(t \in A \setminus \mathbb{F}_q\) with \(d_t := \deg(t) \ge 1\). For each \(i \in \{1, \dots, g\}\), put \(d_i := \deg_\tau(\phi_i(t)) = r_i d_t\), \(D_{\mathrm{pol}} := \operatorname{lcm}(d_1, \dots, d_g)\), \(c_i := D_{\mathrm{pol}} / d_i \ge 1\), and \(S_i := \phi_i(t^{c_i})\), so that \(S = (S_1, \dots, S_g)\) is the equal-degree polarization with \(\deg_\tau(S_i) = D_{\mathrm{pol}}\) and \(dS_i = \iota(t)^{c_i}\) for every \(i = 1, \dots, g\).

Write each integer \(c_i = p^{e_i} m_i\) with \(e_i \in \mathbb{Z}_{\ge 0}\) and \(p \nmid m_i\), and partition \(\{1, \dots, g\} = \mathcal{C}_1 \sqcup \dots \sqcup \mathcal{C}_w\) into equivalence classes according to the prime-to-\(p\) part \(m_i\) (equivalently, \(i, j\) lie in the same class \(\mathcal{C}_\alpha\) if and only if \(r_i / r_j \in p^{\mathbb{Z}}\)).

\textbf{Step 1 (Prime-to-\(p\) splitting of reduced connected \(S\)-stable subgroups).} Let \(H \subsetneq \mathbb{G}_{a, \overline{K}}^g\) be any reduced connected \(S\)-stable algebraic subgroup. Exactly as in the proof of Proposition 2.4(1)--(2) (choosing a coordinate complement \(J\) of \(\operatorname{Lie}(H)\) and forming \(H^{(j)} := H + \mathbb{G}_a^{J \setminus \{j\}}\), each coordinate axis being \(S\)-stable), \(H\) is the reduced identity component of an intersection of reduced connected \(S\)-stable subgroups \(H'\) of codimension \(1\). For any such \(H'\) of codimension \(1\), the smooth quotient morphism \(P = (P_1, \dots, P_g) : \mathbb{G}_a^g \twoheadrightarrow \mathbb{G}_a^g / H' \cong \mathbb{G}_a\) consists of additive polynomials \(P_i \in \overline{K}\{\tau_p\}\) (not all having \(dP_i = 0\)) and induces an additive polynomial \(\eta \in \overline{K}\{\tau_p\}\) satisfying
\[\eta \circ P_i = P_i \circ S_i \qquad \text{for all } i = 1, \dots, g.\]
Because \(P\) is smooth (\(dP \neq 0\)), some component \(P_{i_0}\) has \(dP_{i_0} \neq 0\) (i.e., \(k_{i_0} = 0\)), which gives \(d\eta = \iota(t)^{c_{i_0}} \neq 0\); in particular, for every index \(i\) with \(P_i \neq 0\), writing its lowest \(\tau_p\)-term as \(\gamma_i \tau_p^{k_i}\) (\(\gamma_i \neq 0\), \(k_i \ge 0\)) and comparing the lowest \(\tau_p\)-terms of \(\eta \circ P_i = P_i \circ S_i\) gives
\[d\eta \cdot \gamma_i = \gamma_i \cdot (dS_i)^{p^{k_i}} = \gamma_i \cdot \iota(t)^{c_i p^{k_i}} \implies d\eta = \iota(t)^{c_i p^{k_i}}.\]
Because \(\iota(t)\) is transcendental over \(\mathbb{F}_q\), if both \(P_i \neq 0\) and \(P_j \neq 0\), then \(\iota(t)^{c_i p^{k_i}} = \iota(t)^{c_j p^{k_j}}\) forces \(c_i p^{k_i} = c_j p^{k_j}\), so \(m_i = m_j\) (identical prime-to-\(p\) parts). Thus all nonzero components \(P_i\) lie in a single class \(\mathcal{C}_\alpha\). Consequently, every reduced connected \(S\)-stable algebraic subgroup \(H \subset \mathbb{G}_a^g\) splits as a direct product
\[H = \prod_{\alpha=1}^w H_\alpha \subset \prod_{\alpha=1}^w \mathbb{G}_{a, \overline{K}}^{\mathcal{C}_\alpha},\]
where each \(H_\alpha\) is a reduced connected \(S_{\mathcal{C}_\alpha}\)-stable subgroup.

\textbf{Step 2 (Frobenius conjugation and automatic \(\mathbb{F}_q\)-linearity on each class).} For each class \(\mathcal{C}_\alpha\) (with common prime-to-\(p\) part \(m_\alpha\)), set \(e_{\alpha, \max} := \max_{i \in \mathcal{C}_\alpha} e_i\) and define the purely inseparable bijective morphism of algebraic groups
\[\sigma_\alpha : \mathbb{G}_{a, \overline{K}}^{\mathcal{C}_\alpha} \longrightarrow \mathbb{G}_{a, \overline{K}}^{\mathcal{C}_\alpha}, \qquad (x_i)_{i \in \mathcal{C}_\alpha} \longmapsto \bigl(x_i^{p^{e_{\alpha, \max} - e_i}}\bigr)_{i \in \mathcal{C}_\alpha}.\]
For each \(i \in \mathcal{C}_\alpha\), let \(\psi_i(u_\alpha) := S_i^{(e_{\alpha, \max} - e_i)} \in \overline{K}\{\tau\}\) be the additive polynomial obtained by raising every coefficient of \(S_i = \phi_i(t^{c_i})\) to the \(p^{e_{\alpha, \max} - e_i}\)-th power. Then \(\sigma_{\alpha, i} \circ S_i = \psi_i(u_\alpha) \circ \sigma_{\alpha, i}\), and the derivative of \(\psi_i(u_\alpha)\) is
\[d\psi_i(u_\alpha) = (dS_i)^{p^{e_{\alpha, \max} - e_i}} = \iota(t)^{c_i p^{e_{\alpha, \max} - e_i}} = \iota(t)^{p^{e_{\alpha, \max}} m_\alpha} =: \iota_\alpha(u_\alpha),\]
which is \textbf{identical} for all \(i \in \mathcal{C}_\alpha\), while \(\deg_\tau(\psi_i(u_\alpha)) = D_{\mathrm{pol}} \ge 1\) for all \(i \in \mathcal{C}_\alpha\). Since \(\iota_\alpha(u_\alpha) = \iota(t)^{p^{e_{\alpha, \max}} m_\alpha}\) is transcendental over \(\mathbb{F}_q\), each \(\psi_i\) defines a Drinfeld \(\mathbb{F}_q[u_\alpha]\)-module of generic characteristic and rank \(D_{\mathrm{pol}}\) over \(\overline{K}\), and \(\Psi_\alpha := (\psi_i)_{i \in \mathcal{C}_\alpha}\) is a product of Drinfeld \(\mathbb{F}_q[u_\alpha]\)-modules.

We verify carefully that for any reduced connected \(S_{\mathcal{C}_\alpha}\)-stable subgroup \(H_\alpha \subsetneq \mathbb{G}_a^{\mathcal{C}_\alpha}\), its image \(\widetilde{H}_\alpha := \sigma_\alpha(H_\alpha)\) (equipped with its reduced structure) is automatically \textbf{\(\mathbb{F}_q\)-stable}, hence a reduced connected \(\Psi_\alpha(\mathbb{F}_q[u_\alpha])\)-algebraic subgroup of \(\mathbb{G}_a^{\mathcal{C}_\alpha}\). As in Step 1, \(\widetilde{H}_\alpha\) is the reduced identity component of an intersection of reduced connected \(\Psi_\alpha(u_\alpha)\)-stable subgroups \(H' \subsetneq \mathbb{G}_a^{\mathcal{C}_\alpha}\) of codimension \(1\), so it suffices to prove that every codimension-\(1\) reduced connected \(\Psi_\alpha(u_\alpha)\)-stable subgroup \(H'\) is \(\mathbb{F}_q\)-stable. Let \(P = (P_i)_{i \in \mathcal{C}_\alpha} : \mathbb{G}_a^{\mathcal{C}_\alpha} \twoheadrightarrow \mathbb{G}_a^{\mathcal{C}_\alpha} / H' \cong \mathbb{G}_a\) be the smooth quotient morphism, with induced \(\eta \in \overline{K}\{\tau_p\}\) satisfying \(\eta \circ P_i = P_i \circ \psi_i(u_\alpha)\) for all \(i \in \mathcal{C}_\alpha\). Since \(P\) is smooth (\(dP \neq 0\)), some \(P_{i_0}\) has \(k_{i_0} = 0\), so \(d\eta = \iota_\alpha(u_\alpha)\), which forces \(k_i = 0\) for every nonzero \(P_i\) (as \(\iota_\alpha(u_\alpha)\) is transcendental over \(\mathbb{F}_q\)). Pick an index \(i_1 \in \mathcal{C}_\alpha\) with \(P_{i_1} \neq 0\). Viewing \(\psi_{i_1}\) and \(\eta\) as Drinfeld \(\mathbb{F}_p[u_\alpha]\)-modules (since \(\overline{K}\{\tau\} \subset \overline{K}\{\tau_p\}\)), the finite group \(\ker(P_{i_1})\) is annihilated by some nonzero polynomial \(b(u_\alpha) \in \mathbb{F}_p[u_\alpha] \setminus \{0\}\), yielding a dual \(\mathbb{F}_p[u_\alpha]\)-isogeny \(\hat{P}_{i_1} \in \overline{K}\{\tau_p\}\) with \(\hat{P}_{i_1} \circ P_{i_1} = \psi_{i_1}(b(u_\alpha))\) and \(\psi_{i_1}(u_\alpha) \circ \hat{P}_{i_1} = \hat{P}_{i_1} \circ \eta\). For every \(i \in \mathcal{C}_\alpha\), set \(Q_i := \hat{P}_{i_1} \circ P_i \in \overline{K}\{\tau_p\}\), which satisfies
\[\psi_{i_1}(u_\alpha) \circ Q_i = Q_i \circ \psi_i(u_\alpha).\]
Decompose \(Q_i = \sum_{r = 0}^{f_0 - 1} Q_{i, r}\) according to \(\tau_p\)-degree modulo \(f_0\) (where \(q = p^{f_0}\), so \(\tau = \tau_p^{f_0}\)). Because both \(\psi_{i_1}(u_\alpha)\) and \(\psi_i(u_\alpha)\) lie in \(\overline{K}\{\tau\}\) (containing only powers of \(\tau_p^{f_0}\)), comparing \(\tau_p\)-degrees modulo \(f_0\) shows that each \(Q_{i, r}\) individually satisfies \(\psi_{i_1}(u_\alpha) \circ Q_{i, r} = Q_{i, r} \circ \psi_i(u_\alpha)\). If \(Q_{i, r} \neq 0\) for some \(r \in \{1, \dots, f_0 - 1\}\), its lowest \(\tau_p\)-term \(\gamma \tau_p^k\) has \(k \equiv r \pmod{f_0}\), hence \(k \ge 1\), and comparing lowest \(\tau_p\)-terms yields \(\iota_\alpha(u_\alpha) \gamma = \gamma \iota_\alpha(u_\alpha)^{p^k}\), impossible since \(\iota_\alpha(u_\alpha)\) is transcendental over \(\mathbb{F}_q\). Therefore \(Q_{i, r} = 0\) for all \(r \neq 0\), so every \(Q_i \in \overline{K}\{\tau\}\) is \textbf{\(\mathbb{F}_q\)-linear}. Thus \(Q = (Q_i)_{i \in \mathcal{C}_\alpha} : \mathbb{G}_a^{\mathcal{C}_\alpha} \twoheadrightarrow \mathbb{G}_a\) is a surjective morphism of \(\Psi_\alpha(\mathbb{F}_q[u_\alpha])\)-modules whose kernel has reduced identity component precisely \(H'\). Consequently \(H'\) is \(\mathbb{F}_q\)-stable, proving that \(\widetilde{H}_\alpha = \sigma_\alpha(H_\alpha)\) is a reduced connected \(\Psi_\alpha\)-algebraic subgroup.

In the equal-rank case (\(r_1 = \dots = r_g\), so \(c_i = 1\), \(e_i = 0\), \(\sigma_\alpha = \mathrm{id}\), and \(\psi_i(u_\alpha) = \phi_i(t)\)), the same argument proves full \(A\)-linearity of every \(Q_i\): for any \(a \in A\), the difference \(D_a := \phi_{i_1}(a) \circ Q_i - Q_i \circ \phi_i(a) \in \overline{K}\{\tau\}\) commutes with \(\phi(t)\) (i.e., \(\phi_{i_1}(t) \circ D_a = D_a \circ \phi_i(t)\)) and satisfies \(dD_a = \iota(a) dQ_i - dQ_i \iota(a) = 0\) by the common structure map \(\iota\); if \(D_a \neq 0\), its lowest \(\tau\)-term \(\gamma \tau^k\) has \(k \ge 1\) and gives \(\iota(t) \gamma = \gamma \iota(t)^{q^k}\), contradicting generic characteristic. Hence \(D_a = 0\) for all \(a \in A\), so \(H'\) and therefore every reduced connected \(S\)-stable subgroup is a reduced connected \(\Phi(A)\)-submodule. For any disconnected \(S\)-stable subgroup \(H \subsetneq \mathbb{G}_a^g\) in the equal-rank case, the finite-component argument immediately below yields a nonzero \(a = t^{n_1} - t^{n_2} \in A \setminus \{0\}\) with \(\Phi(a)(H(\overline{K})) \subset H^\circ(\overline{K})\), so \(H(\overline{K}) \subset \Phi(a)^{-1}(H^\circ)(\overline{K}) \subset \mathcal{H}_\Phi^{(1)}\), proving \(\mathcal{H}_S^{(1)} = \mathcal{H}_\Phi^{(1)}\).

Now let \(H \subsetneq \mathbb{G}_a^g\) be any proper (possibly disconnected or nonreduced) \(S\)-stable algebraic subgroup, with reduced identity component \(H^\circ := H_{\mathrm{red}}^\circ = \prod_{\alpha=1}^w H_\alpha\) satisfying \(H_\alpha \subsetneq \mathbb{G}_a^{\mathcal{C}_\alpha}\) for some \(\alpha\). Because \(S\) induces an endomorphism of the finite group \(\pi_0(H_{\mathrm{red}})(\overline{K}) = H(\overline{K}) / H^\circ(\overline{K})\), there exist integers \(n_1 > n_2 \ge 0\) such that \((S^{n_1} - S^{n_2})(H(\overline{K})) \subset H^\circ(\overline{K})\). Pushing forward along \(\sigma_\alpha \circ \operatorname{pr}_{\mathcal{C}_\alpha}\), every point of \(\sigma_\alpha(\operatorname{pr}_{\mathcal{C}_\alpha}(H(\overline{K})))\) is mapped into \(\widetilde{H}_\alpha(\overline{K})\) by \(\Psi_\alpha(u_\alpha^{n_1} - u_\alpha^{n_2})\). Since \(u_\alpha^{n_1} - u_\alpha^{n_2} \in \mathbb{F}_q[u_\alpha] \setminus \{0\}\), the \(\mathbb{F}_q\)-linear span \(\widetilde{H}_\alpha^+ := \sum_{c \in \mathbb{F}_q} c \cdot \sigma_\alpha(\operatorname{pr}_{\mathcal{C}_\alpha}(H_{\mathrm{red}})) \subset \mathbb{G}_a^{\mathcal{C}_\alpha}\) is contained in \(\Psi_\alpha(u_\alpha^{n_1} - u_\alpha^{n_2})^{-1}(\widetilde{H}_\alpha)\), hence is a \textbf{proper \(\Psi_\alpha\)-algebraic subgroup} of \(\mathbb{G}_a^{\mathcal{C}_\alpha}\) whose \(\overline{K}\)-points contain \(\sigma_\alpha(\operatorname{pr}_{\mathcal{C}_\alpha}(H(\overline{K})))\).

Moreover, for every \(i \in \mathcal{C}_\alpha\) and every \(x \in \overline{K}\), computing \(\hat{h}_{\phi_i}\) with the choice \(a_0 := t^{c_i}\) (valid by independence of \(a_0\) in Lemma 2.1(1)) and using \(h(y^{p^k}) = p^k h(y)\) for all \(y \in \overline{K}\) gives
\[\begin{aligned}
\hat{h}_{\psi_i}\bigl(x^{p^{e_{\alpha, \max} - e_i}}\bigr)
&= \lim_{n \to \infty} q^{-n D_{\mathrm{pol}}} h\bigl(\psi_i(u_\alpha^n)(x^{p^{e_{\alpha, \max} - e_i}})\bigr) \\
&= \lim_{n \to \infty} q^{-n D_{\mathrm{pol}}} h\bigl((S_i^n(x))^{p^{e_{\alpha, \max} - e_i}}\bigr)
= p^{e_{\alpha, \max} - e_i} \, \hat{h}_{\phi_i}(x).
\end{aligned} \tag{4.8}\]
Finally, because \(\sigma_\alpha\) is a bijection on \(\overline{K}\)-points intertwining \(S_{\mathcal{C}_\alpha}\) and \(\Psi_\alpha(u_\alpha)\), the Zariski closure \(C_\alpha := \overline{\sigma_\alpha(\operatorname{pr}_{\mathcal{C}_\alpha}(C))} \subset \mathbb{G}_a^{\mathcal{C}_\alpha}\) is an irreducible closed curve (not a point) that cannot lie in any proper translate of a reduced connected \(\Psi_\alpha\)-algebraic subgroup (otherwise its preimage in \(\mathbb{G}_a^g\) would trap \(C\) inside a proper translate of a reduced connected \(S\)-stable subgroup). Applying Theorem 1.2 to each \(C_\alpha \subset \mathbb{G}_a^{\mathcal{C}_\alpha}\) (with \(\Psi_\alpha\), both explicitly presented over the same field of definition \(K_{\mathrm{def}}\)) produces explicit constants \(\varepsilon_\alpha > 0\) and \(B_\alpha < \infty\). Since each composite coordinate map \(\sigma_{\alpha, i} \circ x_i\) on \(\widetilde{C}\) is nonconstant for at least one \(i \in \mathcal{C}_\alpha\), Proposition 2.5 and Lemma 2.1(1) supply explicit constants \(c_{1, S} > 0\) and \(c_{2, S} \ge 0\) such that \(\hat{h}_{\Psi_\alpha}(\sigma_\alpha(\operatorname{pr}_{\mathcal{C}_\alpha}(P))) \ge c_{1, S} \, \hat{h}_\Phi(P) - c_{2, S}\) for every \(\alpha \in \{1, \dots, w\}\) and \(P \in C(\overline{K})\). Setting \(p_{\max} := \max_{1 \le \alpha \le w} p^{e_{\alpha, \max}}\) and
\[\varepsilon_S := \min_{1 \le \alpha \le w} \frac{\varepsilon_\alpha \, \min(1, c_{1, S})}{2 p_{\max}} > 0,\]
for any \(P = P_H + Q \in C(\overline{K})\) with \(P_H \in H(\overline{K})\) and \(\hat{h}_\Phi(Q) \le \varepsilon_S \max(1, \hat{h}_\Phi(P))\) satisfying \(\hat{h}_\Phi(P) > \max(1, 2 c_{2, S} / c_{1, S})\), choosing \(\alpha\) with \(H_\alpha \subsetneq \mathbb{G}_a^{\mathcal{C}_\alpha}\) and writing \(P' := \sigma_\alpha(\operatorname{pr}_{\mathcal{C}_\alpha}(P)) = P_H' + Q'\) (with \(P_H' \in \widetilde{H}_\alpha^+(\overline{K})\)) gives \(\hat{h}_{\Psi_\alpha}(P') \ge \frac{c_{1, S}}{2} \hat{h}_\Phi(P)\) and by (4.8)
\[\hat{h}_{\Psi_\alpha}(Q') \le p_{\max} \hat{h}_\Phi(Q) \le p_{\max} \varepsilon_S \hat{h}_\Phi(P) \le \varepsilon_\alpha \cdot \frac{c_{1, S}}{2} \hat{h}_\Phi(P) \le \varepsilon_\alpha \max\bigl(1, \hat{h}_{\Psi_\alpha}(P')\bigr),\]
forcing \(\hat{h}_{\Psi_\alpha}(P') \le B_\alpha\) and hence \(\hat{h}_\Phi(P) \le \max(1, 2 c_{2, S} / c_{1, S}, \max_\alpha (B_\alpha + c_{2, S}) / c_{1, S}) =: B_S\).
\end{proof}

\subsection{Proof of Theorem 1.4 and Northcott Finiteness Corollaries}

\begin{proof}[Proof of Theorem 1.4]
Let \(k_0 \supset \mathbb{F}_q\) be an arbitrary constant field, let \(\mathcal{B}\) be a normal projective geometrically integral variety over \(k_0\) of dimension \(\ge 1\) equipped with an ample line bundle \(\mathcal{H}\), and let \(K := k_0(\mathcal{B})\) with generic \(A\)-characteristic \(\iota : A \hookrightarrow K\). Let \(M_K\) be the set of divisorial valuations corresponding to codimension-\(1\) irreducible subvarieties \(Y \subset \mathcal{B}\), with weights \(n_Y := \deg_{\mathcal{H}}(Y) = c_1(\mathcal{H})^{\dim \mathcal{B} - 1} \cdot Y \in \mathbb{Z}_{\ge 1}\) and absolute values \(|x|_Y := q^{-n_Y \operatorname{ord}_Y(x)}\) for \(x \in K^\times\). By the projection formula for principal divisors on the normal projective variety \(\mathcal{B}\), the product formula \(\prod_{Y \in M_K} |x|_Y = 1\) holds for every \(x \in K^\times\), and the places extend compatibly to finite extensions of \(K\) \cite[Chapter 3]{Lang1983}; \cite[Proposition 1.4.7, Example 1.4.13, and \S{}1.4.6]{BombieriGubler2006}.

Because \((K, M_K)\) is a non-archimedean product-formula field:

\begin{enumerate}
\item
  The divisorial Weil height \(h_{\mathcal{B}, \mathcal{H}}\) satisfies all axioms of Weil's height machine on smooth projective curves \(\widetilde{C} / \overline{K}\) \cite[Theorem 2.3.8 and \S{}2.3.11]{BombieriGubler2006}; \cite[Chapter 4]{Lang1983}, so Proposition 2.5 holds verbatim for \(h_{\mathcal{B}, \mathcal{H}}\) (with constants depending on \((f, \mathcal{D}_0, h_{\mathcal{D}_0}, \mathcal{B}, \mathcal{H})\)).
\item
  Lemma 2.1(1), (2), and (4) hold verbatim for \(\hat{h}_{\phi, \mathcal{B}, \mathcal{H}}\) (since every place \(Y \in M_K\) is non-archimedean; Northcott's theorem was used only in Lemma 2.1(3) to identify \(\{x : \hat{h}_\phi(x) = 0\}\) with \(\phi[\mathrm{tors}]\), whereas the inclusion \(\phi[\mathrm{tors}] \subset \{x : \hat{h}_{\phi, \mathcal{B}, \mathcal{H}}(x) = 0\}\) holds unconditionally without Northcott).
\item
  Proposition 2.2 and Proposition 2.4 depend purely on the algebraic structure of Drinfeld \(A\)-modules of generic characteristic over \(\overline{K}\): as noted in the proof of Proposition 2.2(1), for a finitely generated extension \(K_0 / F\) over which \(\phi\) is defined, solving the commutation equations with \(\phi(a_0)\) from the leading term down shows that every element of \(R = \operatorname{End}_{\overline{K}}(\phi)\) has coefficients in \(\overline{K_0}\). Choosing a finite transcendence basis \(T = \{u_1, \dots, u_s\}\) of \(K_0 / F\), because \(F_\infty\) has uncountable transcendence degree over the countable field \(F\), there is an \(F\)-embedding \(F(T) \hookrightarrow F_\infty\), which extends (since \(\overline{K_0}\) is algebraic over \(F(T)\)) to an \(F\)-embedding \(\overline{K_0} \hookrightarrow \overline{F_\infty} \hookrightarrow \mathbb{C}_\infty\) (valid for inseparable algebraic extensions as well). The lattice argument in Proposition 2.2(1)--(3) therefore applies without change (and without assuming finite generation of \(R\) in advance).
\item
  In the proof of Proposition 4.1, we \textbf{explicitly} formed \(W := (M / M_0) \otimes_R E\) where \(M_0 := \{y \in M : \hat{h}_{\phi, \mathcal{B}, \mathcal{H}}(y) = 0\}\). Because \(\hat{h}_{\phi, \mathcal{B}, \mathcal{H}}\) is subadditive and satisfies \(\hat{h}_{\phi, \mathcal{B}, \mathcal{H}}(\alpha(y)) = |\alpha|_{\infty_E}^r \hat{h}_{\phi, \mathcal{B}, \mathcal{H}}(y)\), \(M_0\) is an \(R\)-submodule of \(M\) containing \(M \cap \phi[\mathrm{tors}]\), the quotient \(M / M_0\) is \(R\)-torsion-free, and \(\dim_E(W) \le \dim_E(M \otimes_R E) \le g - 1\).
\end{enumerate}

Every step of Sections 3 and 4.1--4.2 therefore carries over without modification, proving Theorem 1.4.
\end{proof}

We record two immediate Diophantine finiteness consequences over global function fields via Northcott's theorem.

\begin{stmt}{Corollary 4.2}[{Bounded-Degree Finiteness and Coordinatewise Finite-Rank Division Hull Boundedness}]
\textit{Let \(K\) be a global function field of generic \(A\)-characteristic, and let \(C \subset \mathbb{G}_{a, \overline{K}}^g\) and \(\Phi = (\phi_1, \dots, \phi_g)\) satisfy the hypotheses of Theorem 1.1 (with constants \(\varepsilon_0, B_0\) from Theorem 1.2).}

\begin{enumerate}
\item
  \textit{For every integer \(d \ge 1\), the set of points of degree at most \(d\) over \(K\) lying in the \(\varepsilon_0\)-tube around all proper \(\Phi\)-algebraic subgroups,}
  \[\bigl\{P \in C(\overline{K}) : [K(P) : K] \le d,\; \exists\, P_H \in \mathcal{H}_\Phi^{(1)} \text{ with } \hat{h}_\Phi(P - P_H) \le \varepsilon_0 \max(1, \hat{h}_\Phi(P))\bigr\},\]
  \textit{is \textbf{finite}.}
\item
  \textit{Suppose there exists an isogeny class \(I_\nu\) (with representative \(\psi_\nu\), isogeny \(\varphi_\nu : \mathbb{G}_a^{I_\nu} \to \mathbb{G}_a^{I_\nu}\), \(R_\nu := \operatorname{End}_{\overline{K}}(\psi_\nu)\), and \(E_\nu := \operatorname{Frac}(R_\nu)\)) and an \(R_\nu\)-submodule \(\Gamma_1 \subset \psi_\nu(\overline{K})\) satisfying \(\dim_{E_\nu}(\Gamma_1 \otimes_{R_\nu} E_\nu) < |I_\nu|\) (for example, when \(\Phi = \phi^g\), any finitely generated \(R\)-submodule \(\Gamma_1 \subset \phi(\overline{K})\) of \(R\)-rank \(< g\)). Let \(\overline{\Gamma}_1 := \{y \in \psi_\nu(\overline{K}) : \exists\, a \in A \setminus \{0\},\; \psi_\nu(a)(y) \in \Gamma_1\}\) be its division hull, and set \(\overline{\Gamma}_{\mathrm{coord}} := \{x \in \mathbb{G}_a^g(\overline{K}) : \varphi_\nu(\pi_\nu(x)) \in \overline{\Gamma}_1^{|I_\nu|}\}\). Then every point \(P \in C(\overline{K})\) admitting \(P_0 \in \overline{\Gamma}_{\mathrm{coord}}\) with \(\hat{h}_\Phi(P - P_0) \le \varepsilon_0 \max(1, \hat{h}_\Phi(P))\) satisfies \(\hat{h}_\Phi(P) \le B_0\), and for every \(d \ge 1\) the set \(\{P \in C(\overline{K}) \cap \overline{\Gamma}_{\mathrm{coord}} : [K(P) : K] \le d\}\) is finite.}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) By Theorem 1.2 and Lemma 2.1(1), every such point \(P \in C(\overline{K})\) has Weil height \(h(P) \le B_0 + \sum_{i=1}^g C_{\phi_i}\) and degree \([K(P) : K] \le d\). By Northcott's finiteness property over the global function field \(K\) (proved directly in Lemma 2.1(3) via pole-divisor degree and minimal-polynomial coefficient heights), there are only finitely many such points.

(2) For any \(P_0 \in \overline{\Gamma}_{\mathrm{coord}}\), write \(\varphi_\nu(\pi_\nu(P_0)) = (y_i)_{i \in I_\nu} \in \overline{\Gamma}_1^{|I_\nu|}\). Choose a nonzero \(a \in A \setminus \{0\}\) such that \(\psi_\nu(a)(y_i) \in \Gamma_1\) for all \(i \in I_\nu\). Because \(\dim_{E_\nu}(\Gamma_1 \otimes_{R_\nu} E_\nu) < |I_\nu|\), the \(|I_\nu|\) elements \(\{\psi_\nu(a)(y_i) : i \in I_\nu\}\) are \(E_\nu\)-linearly dependent in \(\Gamma_1 \otimes_{R_\nu} E_\nu\); clearing denominators produces a nonzero tuple \((\beta_i)_{i \in I_\nu} \in R_\nu^{|I_\nu|} \setminus \{0\}\) such that \(\zeta_0 := \sum_{i \in I_\nu} \beta_i(\psi_\nu(a)(y_i))\) is a single \(R_\nu\)-torsion element of \(\Gamma_1\); because \(R_\nu\) is a finite \(A\)-order, any nonzero annihilator \(\gamma \in R_\nu \setminus \{0\}\) of \(\zeta_0\) satisfies an integral-dependence equation over \(A\) with nonzero constant term \(a' \in A \setminus \{0\}\) (so \(\psi_\nu(a')(\zeta_0) = 0\)), and setting \(\alpha_i := \psi_\nu(a') \circ \beta_i \in R_\nu\) yields a nonzero tuple with \(\sum_{i \in I_\nu} \alpha_i(\psi_\nu(a)(y_i)) = 0\). Hence \(\varphi_\nu(\pi_\nu(P_0))\) lies in the proper \(\psi_\nu^{|I_\nu|}\)-algebraic subgroup \(\ker(\sum_{i \in I_\nu} \alpha_i \circ \psi_\nu(a)) \subsetneq \mathbb{G}_a^{I_\nu}\), so \(P_0\) lies in its proper \(\Phi\)-algebraic preimage in \(\mathbb{G}_a^g\), i.e., \(P_0 \in \mathcal{H}_\Phi^{(1)}\). Both assertions therefore follow directly from Theorem 1.2 and (1).
\end{proof}

\section{\texorpdfstring{Regular Abelian \(t\)-Modules and Carlitz Tensor Powers}{Regular Abelian t-Modules and Carlitz Tensor Powers}}

In this section we take \(A = \mathbb{F}_q[t]\) with \(F = \mathbb{F}_q(t)\) and a global function field \(K\) of generic \(A\)-characteristic (with structure map \(\iota : A \hookrightarrow K\), writing \(t\) for \(\iota(t) \in K\)). We prove Theorems 1.5 and 1.6.

\subsection{\texorpdfstring{Regular Abelian \(t\)-Modules and Denis Canonical Heights}{Regular Abelian t-Modules and Denis Canonical Heights}}

Following \cite{Anderson1986} and \cite{Denis1992a}, an \textbf{abelian \(t\)-module} of dimension \(d \ge 1\) over \(\overline{K}\) is a pair \(\mathcal{T} = (\mathbb{G}_{a, \overline{K}}^d, \Phi)\) consisting of the additive group \(\mathbb{G}_a^d\) and an \(\mathbb{F}_q\)-algebra homomorphism \(\Phi : A \to \operatorname{End}_{\mathbb{F}_q}(\mathbb{G}_{a, \overline{K}}^d) = M_d(\overline{K})\{\tau\}\) such that:

\begin{enumerate}
\item
  the differential \(d\Phi(t) \in M_d(\overline{K})\) has the form \(d\Phi(t) = t I_d + N\) with \(N \in M_d(\overline{K})\) nilpotent (\(N^d = 0\)), and
\item
  the associated \(t\)-motive \(M(\mathcal{T}) := \operatorname{Hom}_{\mathbb{F}_q}(\mathbb{G}_{a, \overline{K}}^d, \mathbb{G}_{a, \overline{K}})\) (with \(t\)-action \(t \cdot m := m \circ \Phi(t)\) and \(\tau\)-action \(\tau \cdot m := \tau \circ m\)) is finitely generated as a \(\overline{K}[t]\)-module.
\end{enumerate}

We say that \(\mathcal{T} = (\mathbb{G}_a^d, \Phi)\) is \textbf{regular} (or \textbf{polarizable}, in the sense of the present paper, with polarization \(S = \Phi(a)\)) if there exists a nonconstant polynomial \(a \in A \setminus \mathbb{F}_q\) such that
\[S := \Phi(a) = \sum_{j=0}^s A_j \tau^j \qquad \text{with } s \ge 1 \text{ and } A_s \in \mathrm{GL}_d(\overline{K}).\]
Let \(A_a := \mathbb{F}_q[a] \subset A\) and \(F_a := \mathbb{F}_q(a) \subset F\), equipped with the \(a\)-adic infinite absolute value \(|b|_a := q^{\deg_a(b)}\) for \(b \in A_a \setminus \{0\}\) and locally compact completion \(L_a := F_{a, \infty} = \mathbb{F}_q((a^{-1}))\) (so \(\rho_{L_a} = q\), \(e_{L_a} = f_{L_a} = 1\), \(d_{\infty, a} = 1\)).

\begin{stmt}{Lemma 5.1}[{Polarized Extension and Canonical-Height Norm on Regular \(t\)-Modules}]
\textit{Let \(\mathcal{T} = (\mathbb{G}_a^d, \Phi)\) be a regular abelian \(t\)-module over \(\overline{K}\) with polarization \(S = \Phi(a) = \sum_{j=0}^s A_j \tau^j\) (\(s \ge 1\), \(A_s \in \mathrm{GL}_d(\overline{K})\)). Then:}

\begin{enumerate}
\item
  \textit{For every nonzero polynomial \(b(a) \in A_a \setminus \{0\}\) of \(a\)-degree \(m := \deg_a(b) \ge 0\), the additive polynomial map \(\Phi(b(a)) : \mathbb{G}_a^d \to \mathbb{G}_a^d\) has \(\tau\)-degree \(m s\) with invertible leading \(\tau\)-matrix in \(\mathrm{GL}_d(\overline{K})\), and hence extends to a finite morphism \(\Phi(b(a)) : \mathbb{P}^d_{\overline{K}} \to \mathbb{P}^d_{\overline{K}}\) satisfying \(\Phi(b(a))^* \mathcal{O}_{\mathbb{P}^d}(1) \cong \mathcal{O}_{\mathbb{P}^d}(q^{ms})\) (of algebraic degree \(q^{ms}\) and finite-morphism degree \(q^{msd}\), which is a polarized endomorphism of algebraic degree \(q^{ms} \ge 2\) whenever \(m \ge 1\), and a degree-\(1\) scalar automorphism when \(m = 0\)).}
\item
  \textit{The canonical Denis height \(\hat{h}_S(P) := \lim_{n \to \infty} q^{-ns} h_{\mathbb{P}^d}(S^n(P))\) exists for all \(P \in \mathcal{T}(\overline{K})\) and satisfies:}

  \begin{itemize}
  \tightlist
  \item
    \textit{\(|\hat{h}_S(P) - h_{\mathbb{P}^d}(P)| \le C_S\) for an effectively computable constant \(C_S \ge 0\);}
  \item
    \textit{\(\hat{h}_S(P \pm Q) \le \hat{h}_S(P) + \hat{h}_S(Q)\) and \(\hat{h}_S(-P) = \hat{h}_S(P)\) for all \(P, Q \in \mathcal{T}(\overline{K})\);}
  \item
    \textit{\(\hat{h}_S(P) = 0\) if and only if \(P \in \mathcal{T}[\mathrm{tors}] := \{P \in \mathcal{T}(\overline{K}) : \exists\, c \in A \setminus \{0\},\; \Phi(c)(P) = 0\}\);}
  \item
    \textit{\(\hat{h}_S(\Phi(b(a))(P)) = q^{s \deg_a(b)} \hat{h}_S(P) = |b|_a^s \hat{h}_S(P)\) for all \(b \in A_a \setminus \{0\}\) and \(P \in \mathcal{T}(\overline{K})\).}
  \end{itemize}
\item
  \textit{The \(s\)-th root \(\|P\|_S := \hat{h}_S(P)^{1/s}\) satisfies \(\|P \pm Q\|_S \le \|P\|_S + \|Q\|_S\) and \(\|\Phi(b(a))(P)\|_S = |b|_a \|P\|_S\) for all \(P, Q \in \mathcal{T}(\overline{K})\) and \(b \in A_a\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) Write \(S = \sum_{j=0}^s A_j \tau^j\) with \(A_s \in \mathrm{GL}_d(\overline{K})\). For any \(k \ge 1\), the leading \(\tau\)-term of \(S^k\) is
\[B_{k, ks} \, \tau^{ks}, \qquad B_{k, ks} := A_s A_s^{(s)} \cdots A_s^{((k-1)s)} \in \mathrm{GL}_d(\overline{K}),\]
where \(A_s^{(m)}\) denotes raising every entry of \(A_s\) to the \(q^m\)-th power (which preserves \(\det \neq 0\)). For \(b(a) = \sum_{k=0}^m c_k a^k \in \mathbb{F}_q[a]\) with \(c_m \in \mathbb{F}_q^\times\), we have \(\Phi(b(a)) = \sum_{k=0}^m c_k S^k\), whose \(\tau\)-degree is \(m s\) and whose leading \(\tau\)-coefficient is \(c_m B_{m, ms} \in \mathrm{GL}_d(\overline{K})\) (with \(B_{0, 0} := I_d\)). In homogeneous coordinates \([x_0 : \mathbf{x}] \in \mathbb{P}^d\) (with \(\mathbf{x} = (x_1, \dots, x_d)^T\) and affine chart \(x_0 = 1\)), \(\Phi(b(a))\) extends as
\[[x_0 : \mathbf{x}] \longmapsto \left[x_0^{q^{ms}} : \sum_{j=0}^{ms} x_0^{q^{ms} - q^j} C_j \mathbf{x}^{(j)}\right],\]
where \(C_{ms} = c_m B_{m, ms} \in \mathrm{GL}_d(\overline{K})\). Along the hyperplane at infinity \(\{x_0 = 0\}\), this maps \([0 : \mathbf{x}] \mapsto [0 : C_{ms} \mathbf{x}^{(ms)}]\), which vanishes if and only if \(\mathbf{x} = 0\). Hence the extension is a global finite morphism \(\mathbb{P}^d \to \mathbb{P}^d\) pulling back \(\mathcal{O}_{\mathbb{P}^d}(1)\) to \(\mathcal{O}_{\mathbb{P}^d}(q^{ms})\).

(2) By (1), \(S : \mathbb{P}^d \to \mathbb{P}^d\) is a morphism of algebraic degree \(q^s \ge 2\) (finite-morphism degree \(q^{sd}\)), so Weil's height machine on \(\mathbb{P}^d\) (effectively, via the ultrametric triangle inequality for the upper bound and effective homogeneous elimination on the non-vanishing homogeneous coordinates of \(S\) as in Proposition 2.5 for the lower bound) gives an explicit constant \(c_S \ge 0\) with \(|h_{\mathbb{P}^d}(S(Q)) - q^s h_{\mathbb{P}^d}(Q)| \le c_S\) for all \(Q \in \mathbb{P}^d(\overline{K})\); exactly as in Lemma 2.1(1) (compare \cite[Th\'eor\`eme 1]{Denis1992a}), telescoping gives existence of \(\hat{h}_S(P)\) and \(|\hat{h}_S(P) - h_{\mathbb{P}^d}(P)| \le C_S := c_S / (q^s - 1)\). For the torsion characterization, if \(\Phi(c)(P) = 0\) for some \(c \in A \setminus \{0\}\), then because \(A = \mathbb{F}_q[t]\) is integral over \(A_a = \mathbb{F}_q[a]\), \(c\) divides a nonzero polynomial \(b(a) \in A_a \setminus \{0\}\), so \(\Phi(b(a))(P) = 0\); by homogeneity (proved next), \(|b|_a^s \hat{h}_S(P) = 0\) and hence \(\hat{h}_S(P) = 0\). Conversely, if \(\hat{h}_S(P) = 0\), then all \(S^n(P)\) lie in \(\mathbb{P}^d(K'(P))\) (where \(K'/K\) is a finite field of definition of \(\mathcal{T}\)) with height \(\le C_S\), so Northcott's theorem gives \(S^{n_1}(P) = S^{n_2}(P)\) for some \(n_1 > n_2\), i.e., \(\Phi(a^{n_1} - a^{n_2})(P) = 0\), hence \(P \in \mathcal{T}[\mathrm{tors}]\). For subadditivity, letting \(K'' / K\) be a finite extension containing the defining coefficients of \(\mathcal{T}\) as well as \(P\) and \(Q\), at every non-archimedean place \(w \in M_{K''}\), the max norm \(\|\mathbf{x}\|_w := \max_{1 \le i \le d} |x_i|_w\) satisfies \(\log_{q_K}^+ \|S^n(P \pm Q)\|_w \le \max(\log_{q_K}^+ \|S^n(P)\|_w, \log_{q_K}^+ \|S^n(Q)\|_w) \le \log_{q_K}^+ \|S^n(P)\|_w + \log_{q_K}^+ \|S^n(Q)\|_w\); summing over \(w\) and letting \(n \to \infty\) gives \(\hat{h}_S(P \pm Q) \le \hat{h}_S(P) + \hat{h}_S(Q)\). For homogeneity, by (1) and Weil's height machine on \(\mathbb{P}^d\), \(|h_{\mathbb{P}^d}(\Phi(b(a))(Q)) - q^{ms} h_{\mathbb{P}^d}(Q)| \le c_b\) for all \(Q \in \mathcal{T}(\overline{K})\). Substituting \(Q = S^n(P)\), using \(\Phi(b(a)) \circ S^n = S^n \circ \Phi(b(a))\), dividing by \(q^{ns}\), and letting \(n \to \infty\) gives \(\hat{h}_S(\Phi(b(a))(P)) = q^{ms} \hat{h}_S(P) = |b|_a^s \hat{h}_S(P)\).

(3) Immediate from (2) and \((u + v)^{1/s} \le u^{1/s} + v^{1/s}\) for \(u, v \ge 0\) and \(s \ge 1\).
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem 1.5 (Bounded Height for Regular Abelian \(t\)-Modules)}{Proof of Theorem 1.5 (Bounded Height for Regular Abelian t-Modules)}}

\begin{proof}[Proof of Theorem 1.5 (Bounded Height Statement)]
Let \(\mathcal{E} = \prod_{\nu=1}^m \mathcal{T}_\nu^{g_\nu}\) be a finite product of regular abelian \(t\)-modules \(\mathcal{T}_\nu = (\mathbb{G}_a^{d_\nu}, \Phi_\nu)\) with polarizations \(S_\nu = \Phi_\nu(a_\nu)\) of \(\tau\)-degree \(s_\nu \ge 1\), and let \(C \subset \mathcal{E}_{\overline{K}}\) be an irreducible closed curve not contained in any proper translate of a connected factor-linear subgroup of \(\mathcal{E}\).

Consider first a single block \(\mathcal{E} = \mathcal{T}^g\) where \(\mathcal{T} = (\mathbb{G}_a^d, \Phi)\) is regular with \(S = \Phi(a)\) of \(\tau\)-degree \(s \ge 1\). Let \(\overline{C} \subset (\mathbb{P}^d_{\overline{K}})^g\) be the Zariski closure of \(C\), let \(\nu : \widetilde{C} \to \overline{C}\) be its normalization, and set \(\mathcal{D}_0 := \sum_{i=1}^g \nu^* \operatorname{pr}_i^* H_i\) (where \(H_i \subset \mathbb{P}^d\) is the hyperplane at infinity \(\{x_{i, 0} = 0\}\)), an ample divisor on \(\widetilde{C}\) of degree \(\Delta := \deg(\mathcal{D}_0) \ge 1\) with Weil height \(h_{\mathcal{D}_0}(\tilde{P}) := \sum_{i=1}^g h_{\mathbb{P}^d}(P_i)\) on \(\nu^{-1}(C)\) satisfying \(|h_{\mathcal{D}_0}(\tilde{P}) - \hat{h}_{\mathcal{T}^g}(P)| \le g C_S\) by Lemma 5.1(2).

If \(g = 1\), then any proper factor-linear subgroup has \(P_H \in \mathcal{T}[\mathrm{tors}]\), so \(\hat{h}_S(P) = \hat{h}_S(Q) \le \varepsilon_0 \max(1, \hat{h}_S(P))\); taking \(\varepsilon_0 = 1/2\) gives \(\hat{h}_S(P) \le 1/2\).

Assume \(g \ge 2\). Apply Section 3.2 and Theorem 3.2 with \((A, F, a_0)\) replaced by \((A_a, F_a, a)\) and \(R = A_a = \mathbb{F}_q[a] \subset F_a = \mathbb{F}_q(a) \subset L_a = \mathbb{F}_q((a^{-1}))\) (so \(e = e_{L_a} = f_{L_a} = d_{\infty, a} = \delta_0 = 1\), \(\rho_{L_a} = q\), \(B_{\mathrm{ord}} = 1\), and \(\mathcal{B}_D = \{b \in \mathbb{F}_q[a] : \deg_a(b) < D\}\) of cardinality \(q^D\)). Choose an explicit integer \(D \ge 1\) such that
\[\bigl((g - 1) q^3\bigr)^s \, q^{-\frac{s}{g - 1} D} \le \frac{1}{8 \Delta},\]
and then set
\[\varepsilon_0 := \min\left(\frac{1}{2},\; \frac{1}{8 \Delta g \, q^{s D}}\right) > 0.\]
For each nonzero tuple \(\mathbf{b} = (b_1, \dots, b_g) \in \mathcal{B}_D^g \setminus \{0\}\), consider the morphism of \(A_a\)-modules
\[f_{\mathbf{b}} : \mathcal{T}^g \longrightarrow \mathcal{T} = \mathbb{G}_a^d, \qquad (P_1, \dots, P_g) \longmapsto \sum_{i=1}^g \Phi(b_i)(P_i).\]
Because \(b_{i_0} \neq 0\) for some \(i_0\), Lemma 5.1(1) shows that \(\Phi(b_{i_0}) : \mathcal{T} \to \mathcal{T}\) is finite surjective, so \(f_{\mathbf{b}}\) is surjective and \(\ker(f_{\mathbf{b}})\) is a proper factor-linear subgroup of \(\mathcal{T}^g\). Since \(C\) is not contained in any proper translate of a reduced connected factor-linear subgroup, \(f_{\mathbf{b}}|_C : C \to \mathcal{T} \subset \mathbb{P}^d\) is nonconstant and extends to a nonconstant morphism \(\tilde{f}_{\mathbf{b}} : \widetilde{C} \to \mathbb{P}^d_{\overline{K}}\) of degree \(\deg(\tilde{f}_{\mathbf{b}}) \ge 1\). The effective version of Proposition 2.5 (stated and proved for morphisms to \(\mathbb{P}^d\) of arbitrary dimension \(d \ge 1\), applied to the explicit coordinate-sum height \(h_{\mathcal{D}_0}\) presented via the Segre embedding of \((\mathbb{P}^d)^g\)) yields an effectively computable constant \(C_{\max}(D) := \max_{\mathbf{b} \in \mathcal{B}_D^g \setminus \{0\}} C(\tilde{f}_{\mathbf{b}}, \mathcal{D}_0, h_{\mathcal{D}_0})\) such that
\[\hat{h}_S\bigl(f_{\mathbf{b}}(P)\bigr) \ge h_{\mathbb{P}^d}\bigl(f_{\mathbf{b}}(P)\bigr) - C_S \ge \frac{1}{2 \Delta} h_{\mathcal{D}_0}(\tilde{P}) - C_{\max}(D) - C_S \qquad \text{for all } \mathbf{b} \in \mathcal{B}_D^g \setminus \{0\}.\]
Now let \(P = P_H + Q \in C(\overline{K})\) with \(P_H = (Y_1, \dots, Y_g) \in H(\overline{K})\) for a proper factor-linear subgroup \(H \subsetneq \mathcal{T}^g\) and \(\hat{h}_{\mathcal{T}^g}(Q) \le \varepsilon_0 \max(1, \hat{h}_{\mathcal{T}^g}(P))\). By definition of a factor-linear subgroup, the \(A_a\)-submodule \(M := \sum_{i=1}^g \Phi(A_a)(Y_i) \subset \mathcal{T}(\overline{K})\) satisfies \(\dim_{F_a}(M \otimes_{A_a} F_a) \le g - 1\). Putting \(M_0 := \{Y \in M : \hat{h}_S(Y) = 0\}\) and \(W := (M / M_0) \otimes_{A_a} F_a\), we have \(k := \dim_{F_a}(W) \le g - 1\), and Lemma 5.1(3) shows that \(\|\cdot\|_S = \hat{h}_S(\cdot)^{1/s}\) satisfies all hypotheses of Theorems 3.1 and 3.2 over \((L_a, |\cdot|_a)\). Theorem 3.2 produces \(\mathbf{b} \in \mathcal{B}_D^g \setminus \{0\}\) such that
\[\hat{h}_S\bigl(f_{\mathbf{b}}(P_H)\bigr) \le \bigl((g - 1) q^3\bigr)^s \, q^{-\frac{s}{g - 1} D} \, \max_{1 \le i \le g} \hat{h}_S(Y_i) \le \frac{1}{8 \Delta} \hat{h}_{\mathcal{T}^g}(P_H).\]
Combining this with \(\hat{h}_S(f_{\mathbf{b}}(Q)) \le q^{s D} \hat{h}_{\mathcal{T}^g}(Q) \le \frac{1}{8 \Delta} \max(1, \hat{h}_{\mathcal{T}^g}(P))\) and the lower bound above exactly as in Proposition 4.1 yields \(\hat{h}_{\mathcal{T}^g}(P) \le B_0(C, \mathcal{T})\).

Finally, for a general product \(\mathcal{E} = \prod_{\nu=1}^m \mathcal{T}_\nu^{g_\nu}\), every proper factor-linear subgroup \(H \subsetneq \mathcal{E}\) projects into a proper factor-linear subgroup of \(\mathcal{T}_\nu^{g_\nu}\) for some \(\nu \in \{1, \dots, m\}\), while the Zariski closure \(C_\nu := \overline{\operatorname{pr}_\nu(C)} \subset \mathcal{T}_\nu^{g_\nu}\) is an irreducible closed curve (not a point) not contained in any proper translate of a reduced connected factor-linear subgroup of \(\mathcal{T}_\nu^{g_\nu}\). Applying the single-block bound to each \(C_\nu\) yields explicit constants \(\varepsilon_\nu > 0\) and \(B_\nu < \infty\). On the normalization \(\widetilde{C}\) of \(\overline{C} \subset \prod_{\nu=1}^m (\mathbb{P}^{d_\nu})^{g_\nu}\) with ample divisor \(\mathcal{D}_0 := \sum_{\nu=1}^m \sum_{i=1}^{g_\nu} \nu_{\mathrm{norm}}^* \operatorname{pr}_{\nu, i}^* H_{\nu, i}\) and explicit coordinate-sum height \(h_{\mathcal{D}_0}(\tilde{P}) = \sum_{\nu, i} h_{\mathbb{P}^{d_\nu}}(P_{\nu, i})\), each block projection \(\operatorname{pr}_\nu : C \to C_\nu\) has at least one nonconstant coordinate morphism \(\widetilde{C} \to \mathbb{P}^{d_\nu}\), so Proposition 2.5 and Lemma 5.1(2) give explicit constants \(c_{1, \mathcal{E}} > 0\) and \(c_{2, \mathcal{E}} \ge 0\) such that \(\hat{h}_{\mathcal{T}_\nu^{g_\nu}}(\operatorname{pr}_\nu(P)) \ge c_{1, \mathcal{E}} \hat{h}_{\mathcal{E}}(P) - c_{2, \mathcal{E}}\) for every \(\nu\) and \(P \in C(\overline{K})\). Setting \(\varepsilon_0 := \min_{1 \le \nu \le m} \frac{\varepsilon_\nu \min(1, c_{1, \mathcal{E}})}{2} > 0\), any \(P = P_H + Q \in C(\overline{K})\) with \(P_H \in H(\overline{K})\), \(\hat{h}_{\mathcal{E}}(Q) \le \varepsilon_0 \max(1, \hat{h}_{\mathcal{E}}(P))\), and \(\hat{h}_{\mathcal{E}}(P) > \max(1, 2 c_{2, \mathcal{E}} / c_{1, \mathcal{E}})\) projects on the block \(\nu\) witnessing \(H\) to \(P' = P_H' + Q'\) with \(\hat{h}_{\mathcal{T}_\nu^{g_\nu}}(P') \ge \frac{c_{1, \mathcal{E}}}{2} \hat{h}_{\mathcal{E}}(P)\) and \(\hat{h}_{\mathcal{T}_\nu^{g_\nu}}(Q') \le \hat{h}_{\mathcal{E}}(Q) \le \varepsilon_\nu \max(1, \hat{h}_{\mathcal{T}_\nu^{g_\nu}}(P'))\), forcing \(\hat{h}_{\mathcal{T}_\nu^{g_\nu}}(P') \le B_\nu\) and \(\hat{h}_{\mathcal{E}}(P) \le \max(1, 2 c_{2, \mathcal{E}} / c_{1, \mathcal{E}}, \max_\nu (B_\nu + c_{2, \mathcal{E}}) / c_{1, \mathcal{E}}) =: B_0\). (The regularity of \(C^{\otimes d}\) is proved in Proposition 5.2 below.)
\end{proof}

\subsection{\texorpdfstring{Exact Regularity of Carlitz Tensor Powers \(C^{\otimes d}\)}{Exact Regularity of Carlitz Tensor Powers}}

Recall from \cite[\S{}1.4 and Corollary 2.5.8]{AndersonThakur1990} (and \cite[Theorem 4]{Anderson1986} for uniformizability) that for every integer \(d \ge 1\), the \(d\)-th \textbf{Carlitz tensor power} \(C^{\otimes d} = (\mathbb{G}_a^d, \Phi)\) over \(K = \mathbb{F}_q(t)\) is the \(d\)-dimensional pure uniformizable abelian \(t\)-module of rank \(1\) defined by
\[\Phi(t) := (t I_d + N) + U_{d, 1} \tau \in M_d(\mathbb{F}_q[t])\{\tau\},\]
where \(N := \sum_{i=1}^{d-1} U_{i, i+1}\) is the standard upper-triangular nilpotent Jordan block (\(N^d = 0\)) and \(U_{i, j}\) denotes the \(d \times d\) matrix unit with \(1\) in position \((i, j)\) and \(0\) elsewhere. Note that for \(d \ge 2\), \(\Phi(t)\) itself has singular leading \(\tau\)-matrix \(U_{d, 1}\) of rank \(1\), so \(\Phi(t)\) does not extend to a morphism on \(\mathbb{P}^d\). Laurent Denis \cite[p. 101]{Denis1995} (citing \cite{Denis1992a}) recorded for arbitrary \(d \ge 1\) that \(\Phi(t^d) = A_0 + A_1 \tau\) with \(A_1\) lower unitriangular (and \cite[proof of Proposition 2.5 and Proposition 2.14]{Demangos2016} independently computed \(\Phi(t^2)\) on \(C^{\otimes 2}\) at \(q = 2\)). For completeness and direct use in Theorem 1.6, we give a short self-contained combinatorial proof of Denis's matrix formula.

\begin{stmt}{Proposition 5.2}[{Denis's Lower-Unitriangular \(\tau\)-Matrix Formula for \(\Phi(t^d)\) on \(C^{\otimes d}\); \cite[p. 101]{Denis1995}}]
\textit{For every integer \(d \ge 1\), the action of \(t^d\) on \(C^{\otimes d}\) has the exact form}
\[\Phi(t^d) = (t I_d + N)^d + B_1 \tau,\]
\textit{where the \(\tau\)-coefficient matrix \(B_1 \in M_d(\mathbb{F}_q[t])\) is \textbf{lower unitriangular} (specifically, \((B_1)_{i, k} = 0\) for all \(k > i\) and \((B_1)_{i, i} = 1\) for all \(1 \le i \le d\); hence \(B_1 \in \mathrm{SL}_d(\mathbb{F}_q[t])\)). In particular, \(C^{\otimes d}\) is a regular abelian \(t\)-module with polarization \(S = \Phi(t^d)\) of \(\tau\)-degree \(s = 1\).}
\end{stmt}

\begin{proof}[Proof]
Set \(T_m := t^{q^m} I_d + N\) for each integer \(m \ge 0\), so that \(\tau^m (t I_d + N) = T_m \tau^m\) and \(\Phi(t) = T_0 + U_{d, 1} \tau\). Expanding \(\Phi(t^d) = (T_0 + U_{d, 1} \tau)^d\) as a sum of \(2^d\) words of length \(d\) in the two letters \(T_0\) and \(U_{d, 1} \tau\), we first observe that for every integer \(a \ge 0\),
\[(N^a)_{i, j} = \delta_{j - i, a} \qquad (1 \le i, j \le d),\]
and therefore
\[U_{d, 1} N^a U_{d, 1} = (N^a)_{1, d} \, U_{d, 1} = \delta_{d - 1, a} \, U_{d, 1}.\]
In particular, \(U_{d, 1} N^a U_{d, 1} = 0\) whenever \(0 \le a \le d - 2\).

Now consider any word in the expansion of \((T_0 + U_{d, 1} \tau)^d\) that contains \textbf{two or more} occurrences of \(U_{d, 1} \tau\). Between two consecutive occurrences of \(U_{d, 1} \tau\), there are \(\ell \le d - 2\) occurrences of \(T_0\). Moving all \(\tau\)'s to the right turns the subword between these two occurrences into \(U_{d, 1} (T_m)^\ell U_{d, 1}\) (for some \(m \ge 1\)). Since \((T_m)^\ell = (t^{q^m} I_d + N)^\ell\) is a linear combination of \(N^a\) with \(0 \le a \le \ell \le d - 2\), every term in \(U_{d, 1} (T_m)^\ell U_{d, 1}\) vanishes identically. Consequently, all words with \(\ge 2\) occurrences of \(U_{d, 1} \tau\) are zero, and we obtain the exact identity
\[\Phi(t^d) = T_0^d + B_1 \tau, \qquad B_1 := \sum_{j=0}^{d-1} T_0^j \, U_{d, 1} \, T_1^{d - 1 - j}.\]

To compute the entries of \(B_1\), expand
\[T_0^j = \sum_{a=0}^j \binom{j}{a} t^{j - a} N^a \qquad \text{and} \qquad T_1^{d - 1 - j} = \sum_{b=0}^{d - 1 - j} \binom{d - 1 - j}{b} t^{q(d - 1 - j - b)} N^b.\]
For any \(a, b \ge 0\) and \(1 \le i, k \le d\), the \((i, k)\)-entry of \(N^a U_{d, 1} N^b\) is
\[\bigl(N^a U_{d, 1} N^b\bigr)_{i, k} = (N^a)_{i, d} \, (N^b)_{1, k} = \delta_{d - i, a} \, \delta_{k - 1, b}.\]
In every term of the sum defining \(B_1\), the indices satisfy \(0 \le a \le j\) and \(0 \le b \le d - 1 - j\), so \(a + b \le d - 1\). Substituting \(a = d - i\) and \(b = k - 1\) gives
\[(d - i) + (k - 1) \le d - 1 \Longleftrightarrow k \le i.\]
Thus \((B_1)_{i, k} = 0\) for all \(k > i\), proving that \(B_1\) is lower triangular. On the diagonal \(k = i\), we need \(a = d - i\) and \(b = i - 1\) (so \(a + b = d - 1\)). Since \(a \le j\) and \(b \le d - 1 - j\), this forces the \textbf{unique} index \(j = d - i\), giving \(j - a = 0\), \(d - 1 - j - b = 0\), and \(\binom{d - i}{d - i} \binom{i - 1}{i - 1} = 1\). Hence \((B_1)_{i, i} = 1\) for all \(1 \le i \le d\), and \(B_1 \in \mathrm{SL}_d(\mathbb{F}_q[t])\).
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem 1.6 (Simplicity of \(C^{\otimes p}\) and Zariski-Dense Torsion in \(H_k\))}{Proof of Theorem 1.6 (Simplicity and Zariski-Dense Torsion)}}

To prove Zariski-density of torsion points inside the subspaces \(H_k \subset C^{\otimes p}\), we first record a short general geometric lemma for polarized additive endomorphisms.

\begin{stmt}{Lemma 5.3}[{Zariski Density of Preimages of \(0\) for Polarized \'Etale Additive Morphisms}]
\textit{Let \(S : \mathbb{G}_{a, \overline{K}}^m \to \mathbb{G}_{a, \overline{K}}^m\) (\(m \ge 1\)) be an additive polynomial morphism of the form \(S(\mathbf{x}) = \sum_{j=0}^s C_j \mathbf{x}^{(j)}\) with \(s \ge 1\), \(C_0 \in \mathrm{GL}_m(\overline{K})\), and \(C_s \in \mathrm{GL}_m(\overline{K})\). Then the torsion union \(\bigcup_{n \ge 0} \ker(S^n) \subset \mathbb{G}_{a, \overline{K}}^m\) is Zariski-dense in \(\mathbb{G}_{a, \overline{K}}^m\).}
\end{stmt}

\begin{proof}[Proof]
Because \(C_s \in \mathrm{GL}_m(\overline{K})\), \(S\) extends (as in Lemma 5.1(1)) to a finite surjective morphism \(S : \mathbb{P}^m_{\overline{K}} \to \mathbb{P}^m_{\overline{K}}\) satisfying \(S^* \mathcal{O}_{\mathbb{P}^m}(1) \cong \mathcal{O}_{\mathbb{P}^m}(q^s)\) and \(S^{-1}(\mathbb{G}_a^m) = \mathbb{G}_a^m\) (so set-theoretically \(S^{-1}(H_\infty)_{\mathrm{red}} = H_\infty\) for the hyperplane at infinity \(H_\infty := \mathbb{P}^m \setminus \mathbb{G}_a^m\), while scheme-theoretically \(S^* H_\infty = q^s H_\infty\)). Since \(S : \mathbb{P}^m_{\overline{K}} \to \mathbb{P}^m_{\overline{K}}\) is a finite surjective morphism between smooth (hence regular) varieties of equal dimension, \(S\) is flat by miracle flatness \cite[Theorem 23.1]{Matsumura1986}, and therefore open in the Zariski topology. Because the Jacobian matrix of \(S\) at every point of \(\mathbb{G}_a^m\) equals the constant invertible matrix \(C_0 \in \mathrm{GL}_m(\overline{K})\), the restriction \(S|_{\mathbb{G}_a^m} : \mathbb{G}_a^m \to \mathbb{G}_a^m\) is finite \'etale.

Let \(Z \subset \mathbb{P}^m_{\overline{K}}\) be the Zariski closure of \(T := \bigcup_{n \ge 0} \ker(S^n) \subset \mathbb{G}_a^m(\overline{K})\), equipped with its reduced induced subscheme structure. Since \(0 \in T\), \(Z\) is nonempty; let \(\ell := \dim Z \in \{0, \dots, m\}\), and let \(Z_{\mathrm{top}} \subset Z\) be the union of all irreducible components of \(Z\) of top dimension \(\ell\). Because \(S\) is continuous and open and \(S^{-1}(T) = T\), we have \(S^{-1}(Z) = S^{-1}(\overline{T}) = \overline{S^{-1}(T)} = \overline{T} = Z\) set-theoretically. Because \(S\) is finite and flat (hence equidimensional of relative dimension \(0\)), every irreducible component of \(S^{-1}(Z_{\mathrm{top}})\) has dimension \(\ell\) and lies in \(S^{-1}(Z) = Z\), hence is an irreducible component of \(Z_{\mathrm{top}}\); conversely, for every irreducible component \(Y\) of \(Z_{\mathrm{top}}\), \(S(Y) \subset S(S^{-1}(Z)) = Z\) is an irreducible closed subset of dimension \(\ell\), hence a component of \(Z_{\mathrm{top}}\), so \(Y \subset S^{-1}(Z_{\mathrm{top}})\). Therefore \(S^{-1}(Z_{\mathrm{top}}) = Z_{\mathrm{top}}\) set-theoretically. Since every irreducible component of \(Z_{\mathrm{top}}\) meets \(\mathbb{G}_a^m\) densely (as \(Z = \overline{T}\) with \(T \subset \mathbb{G}_a^m\)) and \(S^{-1}(H_\infty)_{\mathrm{red}} = H_\infty\), no irreducible component of \(S^{-1}(Z_{\mathrm{top}})\) is contained in \(H_\infty\). On the open subset \(\mathbb{G}_a^m\), \(S|_{\mathbb{G}_a^m}\) is finite \'etale, so the flat pullback \(S^*(Z_{\mathrm{top}} \cap \mathbb{G}_a^m)\) is reduced and equals \(Z_{\mathrm{top}} \cap \mathbb{G}_a^m\). Since every component of \(S^*(Z_{\mathrm{top}})\) meets \(\mathbb{G}_a^m\) densely, we obtain the exact equality of algebraic \(\ell\)-cycles \(S^* [Z_{\mathrm{top}}] = [Z_{\mathrm{top}}]\), and hence the same equality in the Chow group \(A_\ell(\mathbb{P}^m_{\overline{K}})\):
\[S^* [Z_{\mathrm{top}}] = [Z_{\mathrm{top}}] \qquad \text{in } A_\ell(\mathbb{P}^m_{\overline{K}}).\]
On the other hand, on \(\mathbb{P}^m_{\overline{K}}\), \(S^* \mathcal{O}_{\mathbb{P}^m}(1) \cong \mathcal{O}_{\mathbb{P}^m}(q^s)\) implies that \(S\) has finite-morphism degree \(\deg_{\mathrm{fin}}(S) = q^{sm}\) and \(S^*\) acts on Chow classes of codimension \(m - \ell\) (with degree \(\deg([W]) := [W] \cdot H^\ell\)) by multiplication by \(q^{s(m - \ell)}\): indeed, by the projection formula,
\[\begin{gathered} S_* (H^\ell) = \frac{\deg_{\mathrm{fin}}(S)}{q^{s \ell}} H^\ell = q^{s(m - \ell)} H^\ell \\ \implies \deg\bigl(S^* [Z_{\mathrm{top}}]\bigr) = S^* [Z_{\mathrm{top}}] \cdot H^\ell = [Z_{\mathrm{top}}] \cdot S_* (H^\ell) = q^{s(m - \ell)} \deg([Z_{\mathrm{top}}]). \end{gathered}\]
Since \(\deg([Z_{\mathrm{top}}]) \ge 1\) and \(S^*[Z_{\mathrm{top}}] = [Z_{\mathrm{top}}]\) in \(A_\ell(\mathbb{P}^m_{\overline{K}})\), we get \(q^{s(m - \ell)} = 1\), forcing \(\ell = m\) and hence \(Z = \mathbb{P}^m_{\overline{K}}\). Thus \(T\) is Zariski-dense in \(\mathbb{G}_a^m\).
\end{proof}

\begin{proof}[Proof of Theorem 1.6]
Let \(q = p^{f_0}\) and \(\mathcal{T} = C^{\otimes p} = (\mathbb{G}_a^p, \Phi)\) over \(K = \mathbb{F}_q(t)\).

(1) Dimension \(p\), rank \(1\), and the full-rank period lattice of \(C^{\otimes p}\) are established in \cite[\S{}1.4 and Corollary 2.5.8]{AndersonThakur1990} (yielding uniformizability by \cite[Theorem 4]{Anderson1986}; abelianness of tensor products is recorded in \cite[Corollary 5.9.38]{Goss1996}), purity of weight \(p\) follows from \cite[\S{}1.9]{Anderson1986} (and is visible directly from \(\tau x_1 = (t_{\mathrm{op}} - t)^p x_1\) below), and regularity is proved in Proposition 5.2. For simplicity of \(C^{\otimes d}\) (\(d \ge 1\)) with respect to reduced connected \(\Phi(A)\)-algebraic submodules over \(\overline{K}\) (compare \cite[Definition 1.10 and Proposition 2.5]{Demangos2016}), we give a short self-contained \(t\)-motive proof.

Recall the \(t\)-motive \(M := M(C^{\otimes d}) = \operatorname{Hom}_{\mathbb{F}_q}(\mathbb{G}_{a, \overline{K}}^d, \mathbb{G}_{a, \overline{K}}) = \bigoplus_{i=1}^d \overline{K}\{\tau\} x_i\), which is free of rank \(d\) over \(\overline{K}\{\tau\}\). Denote by \(t_{\mathrm{op}}\) the action of \(t \in A\) on \(M\) (via right composition with \(\Phi(t)\)), to distinguish it from the scalar \(t \in \overline{K}\). By the definition \(\Phi(t) = (t I_d + N) + U_{d, 1} \tau\), the coordinate functionals \(x_1, \dots, x_d \in M\) satisfy
\[t_{\mathrm{op}} \cdot x_i = x_i \circ \Phi(t) = t x_i + x_{i + 1} \quad (1 \le i \le d - 1), \qquad t_{\mathrm{op}} \cdot x_d = x_d \circ \Phi(t) = t x_d + \tau x_1.\]
Hence \(x_{i + 1} = (t_{\mathrm{op}} - t)^i \cdot x_1\) for \(0 \le i \le d - 1\) and \(\tau x_1 = (t_{\mathrm{op}} - t)^d \cdot x_1\). Because left composition with \(\tau\) commutes with right composition with \(\Phi(t)\) (i.e., \(\tau \cdot (t_{\mathrm{op}} \cdot m) = t_{\mathrm{op}} \cdot (\tau \cdot m)\)), any \(f(t_{\mathrm{op}}) \cdot x_1 \in \overline{K}[t_{\mathrm{op}}] \cdot x_1\) satisfies \(\tau \cdot (f(t_{\mathrm{op}}) \cdot x_1) = f^{(1)}(t_{\mathrm{op}}) \cdot \tau x_1 = f^{(1)}(t_{\mathrm{op}})(t_{\mathrm{op}} - t)^d \cdot x_1 \in \overline{K}[t_{\mathrm{op}}] \cdot x_1\), so \(\overline{K}[t_{\mathrm{op}}] \cdot x_1\) is \(\overline{K}\{\tau\}\)-stable and contains \(x_1, \dots, x_d\). Therefore \(M = \overline{K}[t_{\mathrm{op}}] \cdot x_1\) is generated by \(x_1\) as a \(\overline{K}[t_{\mathrm{op}}]\)-module; since \(M\) is infinite-dimensional over \(\overline{K}\), it is free of rank \(1\) over the principal ideal domain \(\overline{K}[t_{\mathrm{op}}]\).

Now suppose for contradiction that \(V \subsetneq C^{\otimes d}\) is a proper positive-dimensional reduced connected \(\Phi(A)\)-algebraic submodule of dimension \(m \in \{1, \dots, d - 1\}\), and let \(I_V := \{m' \in M : m'|_V = 0\} \subset M\) be the subset of \(\mathbb{F}_q\)-linear additive polynomials vanishing on \(V\). Because \(V \subsetneq \mathbb{G}_a^d\) is a proper closed algebraic subgroup, choose a nonzero polynomial \(P(\mathbf{X}) \in \overline{K}[X_1, \dots, X_d]\) of minimal total degree vanishing on \(V\) (note \(P(0) = 0\) since \(0 \in V\)). For every \(\mathbf{y} \in V(\overline{K})\), the polynomial \(P(\mathbf{X} + \mathbf{y}) - P(\mathbf{X})\) vanishes on \(V\) and has strictly smaller total degree than \(P\) (the highest homogeneous part cancels), so by minimality \(P(\mathbf{X} + \mathbf{y}) = P(\mathbf{X})\) identically; since \(P(0) = 0\), evaluating at \(\mathbf{X} = 0\) shows \(P(\mathbf{y}) = 0\), and applying minimality to the coefficients of \(P(\mathbf{X} + \mathbf{Y}) - P(\mathbf{X}) - P(\mathbf{Y})\) as a polynomial in \(\mathbf{Y}\) (which vanish for all \(\mathbf{X} \in V\) and have total degree strictly smaller than \(\deg P\)) forces \(P(\mathbf{X} + \mathbf{Y}) = P(\mathbf{X}) + P(\mathbf{Y})\), so \(P\) is an additive polynomial. Since \(\mathbb{F}_q \subset A\) acts on \(C^{\otimes d}\) by scalar multiplication \(\Phi(c) = c I_d\) (\(c \in \mathbb{F}_q\)), \(V\) is stable under scalar \(\mathbb{F}_q\)-multiplication. Decomposing \(P(\mathbf{x}) = \sum_{r = 0}^{f_0 - 1} P_r(\mathbf{x})\) according to \(p\)-power exponents \(k \equiv r \pmod{f_0}\) (where \(q = p^{f_0}\)) and evaluating \(P(c \mathbf{x}) = \sum_{r = 0}^{f_0 - 1} c^{p^r} P_r(\mathbf{x}) = 0\) over all \(c \in \mathbb{F}_q^\times\) (whose characters \(c \mapsto c^{p^r}\) are distinct for \(0 \le r \le f_0 - 1\)) forces every \(P_r = \tau_p^r \circ Q_r\) to vanish on \(V\); because \(V\) is reduced and \(P \neq 0\), some nonzero \(\mathbb{F}_q\)-linear polynomial \(Q_r \in M\) vanishes on \(V\), proving \(I_V \neq 0\).

Since \(V\) is \(\Phi(t)\)-stable, \(I_V\) is a nonzero \(\overline{K}[t_{\mathrm{op}}]\)-submodule of the free rank-\(1\) module \(M = \overline{K}[t_{\mathrm{op}}] \cdot x_1\) over the PID \(\overline{K}[t_{\mathrm{op}}]\), so \(I_V = f(t_{\mathrm{op}}) M\) for some nonzero polynomial \(f(t_{\mathrm{op}}) \in \overline{K}[t_{\mathrm{op}}] \setminus \{0\}\), and hence \(M / I_V \cong \overline{K}[t_{\mathrm{op}}] / (f(t_{\mathrm{op}}))\) is \textbf{finite-dimensional as a \(\overline{K}\)-vector space} (of dimension \(\deg(f) < \infty\)). On the other hand, because \(\dim V = m \ge 1\), some coordinate function \(x_i|_V \in \mathcal{O}(V)\) is nonconstant on \(V\), so its powers \(x_i|_V, x_i^q|_V, x_i^{q^2}|_V, \dots\) are linearly independent over \(\overline{K}\) in \(\mathcal{O}(V)\) (any nontrivial \(\overline{K}\)-linear relation would trap the nonconstant coordinate \(x_i|_V\) inside the finite root set of a nonzero one-variable polynomial). Since restriction \(M \to \mathcal{O}(V)\) factors injectively through \(M / I_V\) and sends \(\tau^n x_i \mapsto x_i^{q^n}|_V\), this contradicts \(\dim_{\overline{K}}(M / I_V) < \infty\). Hence \(C^{\otimes d}\) has no proper positive-dimensional reduced connected \(\Phi(A)\)-submodule.

(2) Now specialize to \(d = p = \operatorname{char}(\mathbb{F}_q)\). Since \(N^p = 0\) and \(\binom{p}{j} \equiv 0 \pmod{p}\) for all \(1 \le j \le p - 1\), we have
\[(t I_p + N)^p = t^p I_p + N^p = t^p I_p.\]
By Proposition 5.2, the action of \(t^p\) on \(C^{\otimes p}\) is therefore
\[\Phi(t^p) = t^p I_p + B_1 \tau,\]
where \(B_1 \in \mathrm{SL}_p(\mathbb{F}_q[t])\) is \textbf{lower unitriangular} (\((B_1)_{i, j} = 0\) for all \(j > i\) and \((B_1)_{i, i} = 1\)).

Fix any \(k \in \{1, \dots, p - 1\}\) and consider the proper linear subspace \(H_k := \{(x_1, \dots, x_p) \in \mathbb{G}_a^p : x_1 = \dots = x_k = 0\} \cong \mathbb{G}_a^{p - k}\).

\begin{itemize}
\item
  \textbf{Non-invariance under \(\Phi(t)\):} Taking the vector \(e_{k + 1} = (0, \dots, 0, 1, 0, \dots, 0)^T \in H_k\) (with \(1\) in position \(k + 1 \le p\)), we have \(\Phi(t)(e_{k + 1}) = (t I_p + N) e_{k + 1} + U_{p, 1} e_{k + 1}^{(1)} = t e_{k + 1} + e_k\). Since its \(k\)-th coordinate equals \(1 \neq 0\), \(\Phi(t)(e_{k + 1}) \notin H_k\), so \(H_k\) is not \(\Phi(t)\)-stable and hence not a \(\Phi(A)\)-submodule.
\item
  \textbf{Invariance under \(\Phi(t^p)\) and Zariski-dense torsion:} For any \(\mathbf{x} = (0, \dots, 0, x_{k+1}, \dots, x_p)^T \in H_k\), the first \(k\) coordinates of \(t^p I_p \mathbf{x}\) vanish, and because \(B_1\) is lower triangular, for every \(i \in \{1, \dots, k\}\) we have
  \[\bigl(B_1 \mathbf{x}^{(1)}\bigr)_i = \sum_{j=1}^i (B_1)_{i, j} x_j^q = 0.\]
  Thus \(\Phi(t^p)(H_k) \subset H_k\). Writing \(\widetilde{B}_1 \in \mathrm{SL}_{p - k}(\mathbb{F}_q[t])\) for the lower-right \((p - k) \times (p - k)\) block of \(B_1\) (which is again lower unitriangular, hence invertible), the restriction \(S_k := \Phi(t^p)|_{H_k} : H_k \to H_k\) is given on \(H_k \cong \mathbb{G}_a^{p - k}\) by
  \[S_k(\mathbf{y}) = t^p I_{p - k} \mathbf{y} + \widetilde{B}_1 \mathbf{y}^{(1)},\]
  with \(C_0 = t^p I_{p - k} \in \mathrm{GL}_{p - k}(K)\) and \(C_1 = \widetilde{B}_1 \in \mathrm{GL}_{p - k}(K)\). By Lemma 5.3, \(\bigcup_{n \ge 0} \ker(S_k^n)\) is Zariski-dense in \(H_k\). Because every point of \(\ker(S_k^n)\) lies in \(\ker(\Phi(t^{p n})) \subset C^{\otimes p}[\mathrm{tors}]\), the subspace \(H_k\) contains a Zariski-dense subset of \(C^{\otimes p}\)-torsion points. \qedhere
\end{itemize}
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}